%% file: main.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{microtype,float,xurl}
\usepackage{amsmath,amssymb,booktabs,xcolor}
\usepackage[hidelinks]{hyperref}
\definecolor{ink}{HTML}{134960}
\newcommand{\soft}{\widetilde O}
\usepackage{amsthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\hypersetup{pdftitle={Arithmetic Bounds for Linear Programming via Complementary Transfer Operators},pdfauthor={Shuyan Ge and Rujun Jiang},linkcolor=ink,citecolor=ink}
\newtheorem{proposition}[theorem]{Proposition}
\begin{document}
\title{Arithmetic Bounds for Linear Programming\\via Complementary Transfer Operators\thanks{Source files and verification programs are available at \url{https://github.com/ChangGeHundredfold/strongly-polynomial-lp-bounds}.}}
\author{Shuyan Ge\\{\small\href{mailto:syge24@m.fudan.edu.cn}{\nolinkurl{syge24@m.fudan.edu.cn}}} \and Rujun Jiang\\{\small\href{mailto:rjjiang@fudan.edu.cn}{\nolinkurl{rjjiang@fudan.edu.cn}}}}
\date{}
\maketitle
\begin{abstract}
We study how the cost of maintaining a price history affects the
number of arithmetic operations needed for linear programming.
For a linear program with $m$ explicit real inequalities and $n$
free variables, put $M=m+1$. We obtain a deterministic bound of
\[
       \widetilde O\bigl(nM^{1.373}+M^{28.70257390}\bigr)
\]
in the exact arithmetic model with a fixed number of sequential
tapes. The three possible
outputs are an optimal primal--dual pair, a feasible point with an
improving ray, and a Farkas witness. The analysis includes the lengths
of intermediate rationals on rational inputs.

A single price must serve two opposite signs. We keep a separate
state for each sign and bound their joint evolution by testing two
orders of a pair of positive operators. This gives a finite
calculation for arbitrary history lengths. A second ingredient
separates the distribution used to choose prices from the independent
draws used to estimate progress. For signed rank weights we select
a smaller table that controls changes of winners along the search,
then evaluate the resulting update on the full table.

We combine the two estimates in a twenty-stage recursion. Exact
rational calculations locate the threshold for this schedule between
$28.70257389$ and $28.70257390$. We first analyze an indexed
implementation. To obtain the tape bound we disclose selected
old cuts at packet boundaries, charge the change of prior at
enclosing calls and batch the adaptive label and assignment
operations. The numerical certificates verify the finite inequalities
used in the analysis.
\end{abstract}
\clearpage
\section{Introduction}\label{s1}
A bound on the number of arithmetic operations for linear programming
must account for two different kinds of dependence on the input.
The dimensions determine the size of the systems that the algorithm
solves. The numerical values can affect how long a search continues.
A strongly polynomial algorithm separates these two effects. Its
operation count is polynomial in the dimensions, and its intermediate
rationals have polynomial encoding length on rational inputs.

The price search developed in \cite{openai2026,hm} gives a useful
way to study this separation. Each query assigns signs to coordinates.
The signs need only satisfy a consistency condition at maximizing
coordinates of a hidden demand vector. Many demand vectors can fit
the same sequence of answers. The analysis must compare the progress
earned by a correct hypothesis with the total weight available to
all hypotheses, even if a later query changes the numerical encoding.

We ask how to choose the depth and cost of this recursion when
the search must pay for sequential data access. Two costs compete.
Larger auxiliary tuples improve the available progress estimates but
increase the work at one probe. Cheaper probes permit a wider tree
near its leaves, where even a single additional power of the dimension
can dominate the running time. Our choice uses auxiliary sizes from
24 down to 5 and at most six actual draws.

The main difficulty in converting progress into a depth bound is
that a price favorable to one sign can be unfavorable to the other.
For example, suppose two states give bounds $(10,1)$ for one sign
and $(1,10)$ for the other. A calculation that identifies the two
states sees a largest product of ten. Independently maximizing the
two factors gives a hundred. A valid calculation must specify which
pairs of states are allowed and how the two histories are related.
We retain both indices and exploit the fact that the underlying
binary decisions are complementary.

\paragraph{Scope.}
Hajiaghayi and Mittal \cite{hm} obtain an explicit bound in a
sequential model. We separate the indexed construction of
Theorem~\ref{th:main} from the fixed-tape construction of
Theorem~\ref{th:sequential}. Appendix~\ref{tapes} explains why
the direct archive estimate for the entire history exceeds the
available budget on some rows.

\paragraph{Organization.}
We state the result and describe the main arguments in
Sections~\ref{s2}--\ref{s4}. Sections~\ref{s5}--\ref{s8} formulate
the price problem and the progress inequalities.
Sections~\ref{s9}--\ref{s10} implement the updates.
Section~\ref{s11} derives the growth rates. Sections~\ref{s12}--\ref{s14}
supply the labels, recover the LP outputs and assemble the proof.
Section~\ref{s15} describes the finite checks.
\section{Main results and computational model}\label{s2}
\subsection{Input and charged operations}
Consider the explicit real linear program
\[
       \max\{c^\top x: Ax\le b\},\qquad
       A\in\mathbb R^{m\times n},\quad b\in\mathbb R^m,\quad
       c\in\mathbb R^n .
\]
A scalar register permits addition, subtraction, multiplication,
division by a nonzero scalar, comparison and copying at unit cost.
An algorithm may build rational constants from zero and one.
An addressed read or write transfers one scalar. We charge for
manipulating the address and all discrete control at bit cost.
Addresses use $O(\log(m+n+2))$ bits and, after the reduction,
$O(\log(N+2))$ bits on the reduced data. Here $N$ denotes the
dimension parameter of a signature search. There is no unit-cost
floor, extraction of a digit, logarithm or exponential.
The notation $\soft$ suppresses powers of logarithms of dimensions.
For a rational $a/b$ in lowest terms, $b>0$, we count the binary
lengths of $a$ and $b$.

\subsection{General linear programming}
\begin{theorem}[Linear programming with indexed access]\label{th:main}
For $m,n\ge1$ put $M=m+1$. In the indexed model the deterministic
algorithm of Section~\ref{sec:application} uses
\[
              \soft\!\left(nM^{1.373}+M^{28.70257390}\right)
\]
operations and returns one of the following outputs.
\begin{enumerate}
\item An optimal pair $x,y$ with $Ax\le b$, $y\ge0$,
$A^\top y=c$ and $c^\top x=b^\top y$.
\item A point $x$ and direction $d$ with $Ax\le b$, $Ad\le0$
and $c^\top d>0$.
\item A vector $y\ge0$ with $A^\top y=0$ and $b^\top y<0$.
\end{enumerate}
On rational inputs the intermediate rational heights are polynomial
in the input length.
\end{theorem}

The first term is the cost of reducing a wide input. Direct outer
products replace it by $O(nM^2)$. The second term includes
$\soft(N^4)$ trials and all interrupted prefixes. The proof uses
no success assumption for a shorter schedule. The last decimal
place comes from the grid test in Proposition~\ref{prop:growth}.
It has no optimality interpretation outside the specified schedule.

\subsection{Comparison model}
In the sequential model of \cite{hm}, moving the head of a tape
past a record is charged even if the record is not used. The same
field operations are available. For reference, their Theorem 2.2
gives $O(M^{33.15}+(m+n+2)^9)$ in that model. We separate costs of
sorting, batched lookup and adaptive access in Appendix~\ref{tapes}.
We make no claim about arbitrary unreduced numerator--denominator
implementations of the indexed algorithm.

\begin{theorem}[Explicit strongly polynomial linear programming]\label{th:sequential}
For $m,n\ge1$ and $M=m+1$, there is a deterministic algorithm
on a fixed number of sequential tapes in the LP arithmetic model
of \cite{hm} that solves every explicit real linear program above
in
\[
             \soft\!\left(nM^{1.373}+M^{28.70257390}\right)
\]
operations. It returns one of the three certificates in
Theorem~\ref{th:main}. On rational input all intermediate
rationals have polynomial binary length in the input length.
\end{theorem}

The algorithm is specified in Section~\ref{sec:execution} and
the proof is in Section~\ref{sec:runproof}. Moving past one scalar
record costs one operation. The number of physical tapes is
independent of $m,n$. The algorithm changes the pricing prior
at designated calls. Its proof does not rely on a general
simulation of indexed memory or on early termination.
\section{Our approach and techniques}\label{s3}
\subsection{Two records for a single price}
Consider one coordinate along a fixed root-to-leaf path. If the
coordinate is positive, quotes at most $y$ contribute to its public
high record at price $y$. For the opposite sign the useful quotes
are those at least $y$. Between successive quote values these records
are complements. At a quote value the two records can both include
the tied positions. Monotonicity lets us use this overlap.

The proof assigns a score to each word $w$. Its numerator measures
the growth forced on a violating slot. Its denominator bounds a
weighted integral over choices of ranks along the path. The price is
the first quote at which the score of the increasing record catches
the score of its complement. A lower bound on the product of the
scores then controls both signs. We can choose the price before we
know which slot will witness failure.

For a single word, backward integration gives a vector $v(w)$ of
upper bounds indexed by the incoming state. Instead of maximizing the
two vectors separately at every step, we propagate
$v(w)v(\bar w)^\top$. A low step on one side is a high step on
the other. Applying the row operator first and applying the column
operator first agree on this outer product. On a general positive
upper bound either order is valid. Taking the smaller result entry
by entry gives the operator in Section~\ref{s11}. The distinction
matters because a high step chooses how to allocate a limited mass
among the next states.

\subsection{From observed signs to a gain}
The oracle reports one feedback vector. To analyze it, couple all
coordinate signs by one uniform random variable. On failure a
prefix of slots is protected, and on success every active slot is
protected. The prefix length depends on the entire child list.
We keep that dependence when choosing the rank measure. In
particular the error at a selected child must be integrated against
the same measure that pays the intercept in the progress inequality.

A sign estimate applies to an ordered sample of independent draws
from a fixed slot law. Its mark records whether a draw was high
on the preceding step. Conditioning on an arbitrary ordered mark
pattern would change the distribution of ranks. Instead we bound
the loss in expectation over the joint law. Completing inactive
positions with fair signs lets us compare two fees even on tuples
where the actual activation fee vanishes.

\subsection{Computing prices with signed weights}
Write $q$ for the number of real draws and $k$ for the size of an
auxiliary tuple. The search maintains a joint distribution on
auxiliary rows. Its marginals need not be independent. A common
set of bins associates each true tuple with a row that can serve
as a comparator throughout a sequence of unsuccessful rounds.

Negative rank coefficients obstruct the direct use of a convex
winner objective. We expand a rank score into the winners of
subsets. To control the change in direction across two prices,
we group by the winner at each endpoint. A small table approximates
these joint events uniformly in both prices. It therefore remains
valid when later prices depend on earlier evaluations. We use it to
find a trajectory and evaluate the corresponding one-sided bounds
on the complete table. The two computations have different error
requirements.

At the final stage $q=4$ and $k=5$. A full scan of all tuples with
a candidate pivot at every ascent step would cost a sixth power.
We first shift ground comparisons by the pivot quote. Aggregation
then removes the pivot from the ascent key. Only the selected test
returns to the original cells. This order of operations is essential
to the fifth-power count.

\subsection{History and changes of encoding}
A descriptor names slots and possibly a pivot. Its integer guesses
are independent axes, even though the guesses of a true descriptor
are additive. Keeping the larger space allows a product of gaps
around a supported point. The mass of that product controls the
loss when the LP encoding changes.

Within a block, the indexed algorithm starts a virtual distribution from
the gaps of all earlier cuts. Recent tests subdivide only a
polylogarithmic number of cells per descriptor. At the end of
an epoch the algorithm coarsens the cuts used to carry weights
to the next encoding. Coarsening at that point changes no earlier
price. The price of this choice is a large archive of raw cuts.
The sequential algorithm instead reveals selected medians of old
cuts in batches. The proof bounds the number of still hidden
comparisons that matter to a fixed expert and pays for them at
the enclosing exit. Appendix~\ref{tapes} gives the access costs.

\subsection{Sharing work across label queries}
One query may request many cofactor lists, and the next list can
depend on the answers already given. The query price stays fixed.
We preprocess its coordinates together along a chain of sublattices.
At each drop in rank we record the digits required to compare two
coordinates. A determinant estimate bounds the sum of the digit
lengths across drops. A failed comparison augments the common list
of ratio proxies and interrupts the trial. The analysis charges
an interruption once for the whole search, independently of the
number of output positions.

\subsection{Balancing depth and work}
Suppose a row has per-probe exponent $P_i$ and cumulative width
$X_i$, so that the number of probes through this row is of order
$N^{X_i}$ per trial. With a quartic trial budget its cost has
exponent $4+X_i+P_i$. Choosing $X_i=t-4-P_i-2\nu$ leaves the same
reserve $2\nu$ at every row. Reducing $P_i$ by one permits one
more unit of width. This explains the descending order of the
auxiliary sizes. If $V_i$ is the growth rate per unit of width,
the terminal error estimate takes the form
\[
  O\left(N^{-8000(\sum_i(X_i-X_{i-1})V_i-1)}\right).
\]
Only strict positivity of the expression in parentheses is needed.
The calculated margin is small, so the asymptotic result gives
little guidance about practical input sizes.
\section{Related work}\label{s4}
\paragraph{Linear programming.}
Khachiyan's ellipsoid analysis \cite{khachiyan} gives a polynomial
bound in the encoded input size. Tardos \cite{tardos} separated
the dependence on the constraint matrix from the numerical sizes
of the objective and right-hand side. For a different structural
restriction, Dadush, Koh, Natura, Olver and V\'egh \cite{dadush}
treat matrices with at most two nonzero entries per row or column.
Our input is an explicit dense matrix. We use the strict
complementarity theorem of Goldman and Tucker \cite{gt} when
recovering an optimal primal--dual pair.

\paragraph{The price search.}
We follow the reduction and learning framework of \cite{openai2026,hm}.
Our direct comparison is with Version 2 of Hajiaghayi and Mittal
\cite{hm}. We use their conventions for oriented lists and their
compatibility result for scaled bases. We give the reduction in
Section~\ref{s13} to make the output requirements explicit. The
changes concern the comparison center, the shared computation of
labels, retention on long runs of equal decisions, the signed
pricing computation and the joint estimate for complementary words.
We do not extend the fixed-point results of \cite{hm}.

\paragraph{Numerical compression and learning.}
The work of Frank and Tardos \cite{ft} concerns preservation of
signs of bounded integer combinations. Here ratios of minors
become available as the search proceeds. The comparison box must
continue to preserve earlier tests when a new ratio is added.
We use the reduction inequalities of Lenstra, Lenstra and Lov\'asz
\cite{lll} in controlling the rank drops. The auxiliary learner
uses multiplicative updates of the type surveyed by Arora, Hazan
and Kale \cite{mw}. Its comparator may be chosen after a sequence
of rounds, provided a single distribution serves the whole sequence.

\paragraph{Arithmetic and memory.}
The exponent for a wide input uses the rational multiplication
construction in \cite{hm}. For the underlying exponent see
Williams, Xu, Xu and Zhou \cite{mm}. The ability to multiply large
integers in one scalar operation does not provide unit-cost access
to their digits. We use explicit comparisons for extracting fields
and distinguish sequential batches from addressed lookups.
\input{paper/adaptive_pricing.tex}
\input{paper/progress.tex}
\input{paper/pricing.tex}
\input{paper/histories.tex}
\input{paper/operators.tex}
\input{paper/labels_and_recovery.tex}
\input{paper/main_proof.tex}
\section{Computational verification}\label{s15}
\subsection{Reproducing the finite calculations}
Run these commands at the repository root with Python 3.12.
\begin{verbatim}
python -I -B -X utf8 certificates/round87_pricing/ledger87.py
python -I -B -X utf8 paper/schedule.py
python -I -B -X utf8 paper/check_interfaces.py
python -I -B -X utf8 paper/check_feedback.py
python -I -B -X utf8 certificates/round65_sign/test_auction.py
python -I -B -X utf8 paper/check_signed.py
python -I -B -X utf8 paper/check_progress.py
python -I -B -X utf8 paper/check_terminal_progress.py
python -I -B -X utf8 paper/rebuild_marked.py
python -I -B -X utf8 paper/rebuild_suffix.py
python -I -B -X utf8 paper/check_suffix_rates.py
python -I -B -X utf8 paper/check_tapes.py
python -I -B -X utf8 paper/check_disclosure.py
\end{verbatim}
The first command checks the witnesses and the operation table.
The second checks the edge ranges, regenerates all twenty rows
from the supplied rate data and compares them with the typeset table.
It sums the widths independently at both grid points. Both programs
use the same underlying data and rate code. Keep assertions enabled.

The third command runs the local pricing tests, including one
extra candidate of arity 25 outside the schedule. The thirteen
selected early rows each have $79^2\cdot6=37\,446$ cells.
It checks the shape of the failure polynomial, verifies the retention
bounds and runs discrete tests for the quantile routine. The profile
and marked mass tables are inputs. These tests do not reconstruct
their underlying reference laws.
The fourth checks finite feedback and packed arithmetic examples.
The fifth compares assignment routines with direct small instances.
The sixth tests the signed search. It uses the five smaller rows
from \texttt{signed\_rows.json} and the active \texttt{shrink}
coefficients for $12\le k\le24$, including the replacements at
12 and 16. It checks prefix positivity, the derivative bounds,
binomial inversion, positivity of the log arguments for the
stated weights, and the Bernstein comparison with both the
original and upward-rounded reduced fees. The smallest gap
between the original fee and the computed prefix requirement
exceeds $1.611656\cdot10^{-6}$ at $k=10$. The finite tests
also compare the field formula with enumeration and check small
alignment certificates. They do not simulate the asymptotic step
budget or generate the LP histories.

Programs seven and eight reconstruct the numerator and mark loss
controls of Theorem~\ref{thm:calibrated}. The last seven stages
are checked against the supplied history charges by a rational
ramp minimization and a dyadic success test. Together with the
third program the checks cover the following cells.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
Rows & True draws & States & Parts per band & Total cells\\
\midrule
$24$ through $12$ &6&79&6&486798\\
\texttt{t10\_11} through \texttt{c7}&6&27&24&87480\\
S7&5&12&24&3456\\
S5&4&12&96&13824\\
\bottomrule
\end{tabular}
\end{center}
Each scaled failure margin $\alpha(r\,\mathrm{value}-c_i)$
exceeds $10^{-4}$. This tests the local inequalities at fixed
inputs. Programs nine and ten rebuild the within-run history
tables as derived in Section~\ref{app:expenses}. The first rebuild
uses three grids with $49\cdot79$ entries each and can take several
minutes. The second recomputes the three 27-state and two 12-state
expense vectors, including two uses of a larger probe cap.
The eleventh program checks the seven remaining rates at order 8000
directly from the bands without using the older logged rates.
The twelfth compares the archive bounds of Appendix~\ref{tapes}
with each service budget, including the decay margins for delayed
disclosure. It tests inequalities only. The thirteenth checks the
box factorization on 512 small partitions, compares 1,280
counter services with full sorting and enumerates 32,805 nested
exit and prefix inequalities. These tests use exact rational
weights and ordinary lists. They do not measure head movements.

See Appendix~\ref{fees} for the twenty activation fees.

\paragraph{Constructing the arrays.}
On a rank interval $(l,h]$ use the density cap
$f=F_{ij}U/g_i$ from the supplied transition table $F$ and
normalization $U$. These are inputs to the calculation.
Round $f(h-l)$ upwards on the $10^{-14}$ grid to get $M'_{ij}$.
In Appendix~\ref{moment} take $a=m_e$, $c=(B-1)/(1-l)$ and $h=W_j$.
The denominator $1-w\le1-l$ gives the required lower bound for $q$.
Round the integral upper bound outwards and take its minimum with
the raw mass cap. Increase it if necessary to at least
$M'_{ij}/\gamma$, with $\gamma$ a lower approximation to
$1.001^{8000}$, and round up to obtain $D_{ij}$. Round
$(u/u_{ij})^{8000}$ upwards to obtain an upper bound $H_{ij}$.
The power routine rounds a positive denominator down when bounding
its reciprocal from above. For a subtracted reciprocal the direction
is reversed. This distinction is necessary in the integral of
Appendix~\ref{moment}.

\paragraph{Testing the witnesses.}
For each memory length the input is a positive integer matrix in
\texttt{bound20.json} or \texttt{bound21.json}. The low operator has
denominator $10^{14}$ and the high operator uses a mass and a
discount with joint denominator $10^{28}$. Both composition orders
therefore admit the common denominator $10^{42}$. Greedy sorting
is by integer products, so ties introduce no approximation.
Taking the smaller numerator at each entry and comparing against
the corresponding witness entry tests Theorem~\ref{th:product}. The decimal upper
bound on the maximum quotient is rounded upwards. No numerical
eigenvector routine is needed to check the proposed matrices.

\subsection{Why density control matters}
The rate table alone cannot prove a claim about an adaptive execution.
For example, a total mass cap of one on a rank interval permits a
point mass at its upper endpoint. There $q=1$, so the low inverse
moment is one. A uniform density on a nontrivial interval with the
same total mass has strictly smaller inverse moment whenever $m_e>0$.
This is why the proof needs conditional density control even after
the history is fixed.

\subsection{Dependency check for Theorem~\ref{th:main}}

\paragraph{Adaptive pricing.}
Theorem~\ref{thm:attempt} reduces the correction to two exits.
The exchange proof verifies the reference comparison under the
axis movement and bin conditions. Section~\ref{part:trajectory} proves the negative
learner mean at the energy threshold. Section~\ref{sec:slow}
proves termination by full scans. Theorem~\ref{thm:fast} and
Section~\ref{part:compact} treat the two endpoint representations.
Section~\ref{app:events} uses full bins for the signed rows,
including S7. This avoids using the perturbed compact-menu
argument in the application. Only S5 uses compact witnesses.
Section~\ref{sec:small} covers the signed six-position search
for S7 and the winner comparison for S5.
Theorem~\ref{thm:calibrated} supplies the integral, including
the success term, marks and log denominator, on the specified
nominal reference. Its use requires that the local reference
at each actual probe has this law.

\paragraph{Reference transport.}
The proof of Section~\ref{sec:history} charges losses against a mass
cap $U$. At a transition that merges descriptors referring to a
common atom, let $\mathcal T$ be the positive transport operator,
$V$ the child measure and $K$ the atom cap. If
$\mathcal T V\le V'$ and $\mathcal T K\le K'$ then
\[
 \mathcal T(V\wedge K)\le(\mathcal T V)\wedge(\mathcal T K)
                         \le V'\wedge K'.
\]
The first inequality follows by applying positivity to both
pointwise upper bounds. This argument requires domination after
coincident descriptors are merged. Separate bounds on each copy
can fail to control the sum. Section~\ref{s10} supplies the caps for one
birth with persistent names. Section~\ref{app:expenses} derives
the within-run bounds for the specified rank kernels.
Section~\ref{app:carry} proves the change of encoding estimate
for Cartesian experts. Section~\ref{app:joins} derives the
common root gap from local event hypotheses, the specified
recursion and a sufficiently small uniform modification deficit.
Theorem~\ref{th:blocks} gives that budget and the replay identity
under its event assumptions.

\paragraph{Implementation.}
Section~\ref{cost:defer} shows how to defer registration in a
fixed-bin ascent. Theorem~\ref{thm:winner} handles the correlated
winner subproblem. For the signed stages, selection, field
evaluation, alignment and filling fit the stage exponents once
the original rows and comparison data are available.
Section~\ref{app:events} constructs the tables and bounds
denominator growth across attempts. Section~\ref{s14} charges retries.

\paragraph{Simultaneous execution check.}
For every adaptive auxiliary law $P_t$, the actual selected
table, the full menu and the true cells must give the following
tests in the same round. An ordinary witness must pass
$\mathbb E_{P_t}\ell\le\beta_{\rm a}$ on the full menu.
At a crossing or terminal rejection, the one-sided fill and
the registered fees must satisfy all three inequalities
of \eqref{eq:fill} with the same comparison distribution
throughout the attempt. At S5 there is only the ordinary test.
The required work per round is $\soft(N^k)$, including at
$k=6$ with the faster alignment and at $k=5$ with only the
selected test registered. Lemma~\ref{lem:round} gives the joint
argument. This step and the induction over the record algorithm
are mathematical arguments outside the finite sweeps.

\paragraph{Fixed tapes.}
For Theorem~\ref{th:sequential} the additional finite tests
verify the decay bounds and the exponents in
Proposition~\ref{tape:budget}. Lemma~\ref{lem:runprice} supplies
the order of reads and updates. Lemma~\ref{lem:runlabel}
accounts for the comparison streams. Section~\ref{sec:runproof}
applies the progress inequalities to the resulting transcript.
These mathematical arguments have not been independently certified.
\section*{Disclosure of AI assistance}
ChatGPT and Codex (OpenAI) assisted with algorithm design,
proof development, manuscript preparation and the implementation
of the exact arithmetic checks. These programs verify the finite
inequalities described in Section~\ref{s15}. They do not formally
verify the proofs. The complete argument has not been independently
verified.

\appendix
\input{paper/appendices.tex}
\input{paper/tapes.tex}
\end{document}

%% file: paper/adaptive_pricing.tex
\section{The common price problem}\label{s5}
Let $\mathcal S=\{(i,\sigma):1\le i\le N,\ \sigma\in\{-1,1\}\}$.
For $s=(i,\sigma)$ write $Y_s=\sigma Y_i$. A query at a scalar
price vector $Y$ returns one label in $\{-1,1\}$ per coordinate.
A hypothesis consists of a nonempty support $S\subseteq\mathcal S$
and positive integer demands $A_s$ on $S$. Put
\[
 d_s(Y)=A_s-Y_s,\qquad D(Y)=\max_{s\in S}d_s(Y).
\]
At a maximizing slot when $D(Y)\ge0$, consistency requires label
$\sigma$ at $i$. This condition concerns all ties. It places no
restriction at a strictly submaximal slot. In the LP application
each output position has a hypothesis containing its true signed
slot. The support is fixed by the input. Section~\ref{s12} explains
when the demands may change.

\subsection{Physical prices and analysis thresholds}
At the root use threshold $t=0$. A scalar price fails when $D(Y)>t$.
A child can inherit $t$ or replace it by the surplus of a pivot
slot at an ancestor quote. In the latter case the comparison
$d_s(Y)>t$ has the form
\[
      A_s-A_{\hat s}+Y^{(\ell)}_{\hat s}>Y_s .
\]
The algorithm knows the quote at depth $\ell$ and enumerates
candidate pivots. The analysis supplies the particular pivot,
rank and demand vector only after fixing the physical path.
An ordered list uses the labels to orient ties as in \cite{hm}.
When comparing an oriented price with a scalar we give the scalar
second coordinate zero. The exact failure fraction is defined
in Section~\ref{part:coupling}.

\subsection{The search task}
One trial constructs the same tree of quotes for every output
position. At a node, a probe either accumulates progress by
corrections or posts a quote, obtains an oriented child list,
and updates the weights using its feedback. A leaf selects a
common scalar price in each coordinate from the quotes on its
path. The root middle prices supply the votes. If a true slot
receives a wrong sign vote, its signed price is at most zero,
and its surplus is at least one. This is why a bound on the
number of failures implies a bound on the number of wrong votes.
The converse is unnecessary.
\section{Experts and adaptive feedback}\label{s6}
\label{sec:adaptive}
The temporary table used to choose a quote can correlate coordinates.
The reference used to evaluate protection is a product measure
conditional on one history. We separate the comparison for this
product measure from the choice of ranks after the quote is fixed.
\subsection{One comparison row for an adaptive sequence}\label{part:witness}
The following construction applies to a fixed auxiliary arity $k$
and a fixed system of bins throughout one attempt. There are $k+1$
positions including a ground position of value zero. All true
differences $z=p_i^*-p_j^*$ and finite bin endpoints belong to
$G^{-1}\mathbb Z$. Use singleton bins at endpoints and open intervals
between them. An oriented comparison asks whether $z$ is below,
equal to or above a key $a$. Include reversed comparisons too.

For an open bin $(l,u)$ containing $a$, call the comparison charged
if $z$ lies in
\[
 (a-D(a-l),a+D(u-a)).
\]
Here $D(w)$ rounds a positive distance down to $m2^e$ with $m$
an integer in $[B,2B)$, $B$ a fixed power of two greater than $k$.
Put $D(\infty)=\infty$. Thus $0\le w-D(w)<D(w)/B$.
Singleton comparisons are never charged.

\begin{lemma}
There is a finite menu of additive price vectors determined by the
bins alone, one of which reproduces every uncharged comparison
throughout the attempt. For fixed arity and polylogarithmically many
endpoints per pair the menu has polylogarithmic size.
\end{lemma}
\begin{proof}
For each ordered pair choose no lower bound or a lower bound $b$
equal to a finite endpoint or that endpoint plus $1/(64G)$.
Enumerate all such choices and insertion orders. Maintain constraints
on differences. If the existing upper bound on $p_i-p_j$ given by
shortest paths is $D_{ij}$, insert the lower bound
$\min(b,D_{ij})$, taking missing paths as infinity. This creates
no negative cycle since the new reverse edge has length at least
$-D_{ij}$. A zero-length source edge to each vertex gives feasible
shortest-path potentials. Shift the ground potential to zero.
The number of choices is a product of a fixed number of menu sizes
times a fixed factorial.

To prove coverage, put every uncharged equality first. Equality in
an open bin would be charged, so both directions can be imposed
at their exact endpoint. They are consistent with the true vector.
For every remaining oriented pair keep the largest uncharged key
with $z>a$ if one exists. Write $\Delta=z-a$. At a singleton request
$b=a+1/(64G)\le z$. Otherwise request $b=u$. This is finite since
a missing upper endpoint would charge the comparison. In the case
$z<u$, being uncharged gives $\Delta\ge D(u-a)$, so
$b-z<\Delta/B$. In all cases $a<b\le z+\Delta/B$.

Insert these requests in nondecreasing order of $\Delta$.
Each earlier edge bounds its true difference from above with
possible shortfall at most $\Delta/B$. A shortest simple path has
at most $k$ edges. Thus $D_{ij}\ge z-k\Delta/B>a$, so even the
clipped request enforces the strict comparison. All weaker requests
follow and reversing the pair handles upper bounds. This proves
existence without giving the algorithm the true vector or future keys.
\end{proof}

\paragraph{From simultaneous regret to a correction.}
Let $g_{bt}\in[-1,1]$ be auxiliary scores for $K$ menu rows and
$R$ rounds. Start with weights one and multiply by $1+\lambda g_{bt}$
with $0<\lambda\le1/2$. If the current weighted mean is at most
$\lambda$ each round, total weight is at most $K e^{R\lambda^2}$.
Since $\log(1+x)\ge x-x^2$ for $|x|\le1/2$, every row satisfies
\[
 R^{-1}\sum_t g_{bt}\le2\lambda+\log(K)/(\lambda R)\le3\lambda
 \quad\text{when }R\ge\log(K)/\lambda^2 .
\]
The bound therefore holds for a distribution over rows chosen after
the attempt, provided that distribution is common to all rounds.

For a product reference on $q\ge2$ true draws, let $p_t$ be the
probability of at least one charged pair. Each auxiliary pair has
charge probability at most $p_t$ by embedding its one or two draws
in the true sample. With identical pair bins and the same slot law,
the menu lemma and a union bound give auxiliary score error at most
$k(k+1)p_t$. This holds for scores in $[-1,1]$ determined by the
comparisons. For general scores divide by a common magnitude bound
first. A comparison multiplier $c$ therefore requires a penalty of
at least $ck(k+1)$ per charged true sample in normalized units.
The menu is selected separately for each tuple but once for the
whole attempt. Its pushforward of the fixed tuple law is the required
common distribution.

Suppose the resulting mean witness $X$ satisfies $|X|\le L$,
$\mathbb E_{\rm current}X\ge\gamma>0$ and
$\mathbb E_{\rm reference}X\le\gamma/4$. For
$\alpha=\min\{1/(2L),\gamma/(4L^2)\}$ use
$R_X=(1-\alpha X)/(1-\alpha\gamma)$.
Its current mean is at most one, its floor is at least $1/2$ and
\[
 \mathbb E_{\rm reference}\log R_X
 \ge-\alpha\gamma/4-\alpha^2 L^2+\alpha\gamma
 \ge\alpha\gamma/2 .
\]
This last calculation needs a lower bound on the actual current
mean of the penalized witness. Simultaneous regret alone supplies
only the reference side.
\subsection{Feedback of an adaptive attempt}\label{part:feedback}\label{sec:feedback}
Here $p$ denotes the current probability law on actual experts,
including the virtual experts used by the pricing procedure.
It stays fixed within an attempt. The temporary probability law
$P_t$ on auxiliary rows changes after each unsuccessful round.
Conflating these two laws would invalidate the averaging argument.
We follow the attempt in \cite{hm}, \texttt{pricing.tex}, with a
second exit for a failed auxiliary search.

Set $\varepsilon=10^{-8}$, $\tau=\varepsilon/8$, $\chi=16$ and
$\beta_{\rm a}=\tau/(12\chi)$. The subscript distinguishes this
tolerance from the transition multiplier in Section~\ref{s7}.
Let $S$ bound the absolute unmarked gain and the one-norm of a
feedback supergradient. For an ambiguous comparison use the upper
gain $\theta_e S$, where $1\le\theta_e\le\chi$ is the mark multiplier.
For unambiguous comparisons use the gain of the representative
order, or zero for a cyclic order. Denote this function by
$G_e(y,v;f)$, where $y$ is a tentative quote, $v$ specifies the
perturbation, and $f$ is feedback. Once $v$ is fixed, comparisons
are fixed. The ranked linear feedback is affine in $f$.
Subtracting a nonnegative multiple of a positive part of an affine
difference preserves concavity. The cyclic and ambiguity rules
are constant in $f$. Thus
\[
 F(v;f)=\mathbb E_p G_e(y,v;f)
\]
is concave in its second argument and has a supergradient of norm
at most $B_f=\max(1,\chi S)$ there. This claim requires no
concavity in the first argument.

\paragraph{Publishing before seeing the feedback.}
Start at $v_1=0$. Return the first witness with
$F(v_j;v_j)>\varepsilon/2$. Otherwise let $a_j$ be the above
supergradient at $f=v_j$ and take a step $s=\varepsilon/(8B_f^2)$
in direction $a_j$. Project onto $[-1,1]^N$ and round down on a
dyadic mesh $\Delta\le s\varepsilon/(64N)$ containing both endpoints.
Use $J=\lceil16N/(s\varepsilon)\rceil$ steps. For every fixed $f$
in the box, the rounding increases the squared distance to $f$
by at most $4N\Delta+N\Delta^2\le5N\Delta$. Projection cannot
increase it. Expanding the squared norm before projection gives
\[
 2s(F(v_j;f)-F(v_j;v_j))
 \le\|v_j-f\|^2-\|v_{j+1}-f\|^2+s^2 B_f^2+5N\Delta .
\]
If no witness occurs, telescoping gives
\[
 \min_j F(v_j;f)\le\varepsilon/2+
 \frac{N}{2sJ}+\frac{s B_f^2}{2}+\frac{5N\Delta}{2s}
 \le\frac{81}{128}\varepsilon<\varepsilon .
\]
The sequence is computed without $f$. Use the common publication
map of \cite{hm}, \texttt{experts.tex}, for the whole perturbation
box. Only after feedback arrives select the minimizing index.
If the exact gain $g'_e$ uses the actual key on short records, it
agrees with $G_e$ off ambiguity and is bounded above by $G_e$
on ambiguity. The same upper bound holds for long records which
use $G_e$ directly. Consequently the factors
$(1+\eta g'_e)/(1+\eta\varepsilon)$ have current mean at most one.
For positivity require $1+\eta g'_e>0$ on each actual row.
The sufficient test $\eta\max_e\theta_e S<1$ can be weakened
by bounding just the negative part.

\paragraph{Adaptive ambiguity charges.}
For every oriented slot pair pool the occurrences in the current
law, counting multiplicity. Suppose each open bin has conditional
sample mass at most $\xi$, with weighted marginal CDF error at
most $1/(2K)$ per occurrence, or replace $1/K$ below by twice
the actual error including quantization. For any one open bin per pair,
the sum of true occurrence masses in the selected bins is at most
\[
 A=\binom{q+1}{2}(\xi+1/K).
\]
Indeed use the two endpoint CDF bounds for each occurrence, with
left limits for open upper endpoints. The sample masses sum to
at most $\xi$ times the total occurrence mass. The same proof
works for a weighted mixture of conditional marginal bounds even
if some pairs have zero sample mass. Since the bounds hold for
every endpoint, bins may be selected after observing the learner.
At most two open-bin closures contain any key. Thus the expected
count $D_e$ of ambiguous pairs is at most $2A$ provided all
occurrences of a given pair use the same key. This is precisely
why pivot offsets are pulled back before pooling.

\paragraph{Ordinary witness exit.}
Let $U$ bound the absolute auxiliary score and
$J_k=k(k+1)/2$. In units where the product comparison of Section~\ref{part:arities}
has multiplier one, use $C=2S+2J_kU$ and
$V_e=G_e(y,v;v)-C\theta_e D_e$. Here $D_e$ counts ambiguous pairs.
For the short-record version use the exact gain and charge the
indicator of the inner intervals instead. In both cases
\[
 \mathbb E_p V_e\ge F(v;v)-2\chi(2S+C)A>3\tau
\]
when $2\chi(2S+C)A\le\tau$. Write $\sigma$ for the measure of
marked independent draws reweighted by $M/\theta_e$ and
$\rho_\sigma=M/\|\sigma\|\in[1,\chi]$. Multiplying back by
$\theta_e$ cancels the reweighting. Ambiguity can increase the
unmarked score by at most $2S$ per affected tuple. Changing to
the common comparison row costs at most $2U$ per affected
auxiliary pair, each paid by the true pair marginal as proved above.
For short records the exact gain incurs no ambiguity increase.
It follows that
\[
 \mathbb E_{\sigma/\|\sigma\|} V_e
 \le\rho_\sigma\mathbb E_{\pi_\sigma}\ell_b
\]
for the auxiliary score $\ell_b$ on that row. A comparison multiplier
other than one is absorbed into both $U$ and $\ell_b$. Long records
can use one fixed additive representative for each feasible bin
pattern: impose its difference inequalities on the common grid,
tightening strict differences by one grid unit. The true differences
are feasible, and shortest paths give a representative. Comparisons
can change only on the charged open bins.

\paragraph{Early exit with a filled auxiliary table.}
This exit does not assume a successful tentative quote. Let
$b_0>0$, $R_c=4\tau/b_0$ and let $\bar H_b$ be the filled score,
$Q_e\ge0$ the charge on true experts. The three required inequalities are
\begin{equation}\label{eq:fill}
 \mathbb E_{P_t}\bar H\le-2b_0,\qquad
 \chi\mathbb E_p Q\le b_0/4,\qquad
 \mathbb E_{\pi_\sigma}\bar H\ge-\mathbb E_{\rm draws}Q .
\end{equation}
Here the last expectation uses the unweighted marked draw law.
Use $\ell_b=R_c(\bar H_b+b_0/2)$ and
$V_e=R_c\theta_e(b_0/2-Q_e)$. The three inequalities yield
$\mathbb E_{P_t}\ell\le-6\tau$, $\mathbb E_p V\ge\tau$ and the
same reference comparison as for an ordinary witness. For the
middle inequality of \eqref{eq:fill}, if the sum of nonnegative
charges over all bins of any one pair is at most $B_{\rm fee}$,
the expected charge is at most $B_{\rm fee} A$ by bounding the
mass of the heaviest bin separately for each pair. Any common
multiplicity factor must be included in $B_{\rm fee}$. Upward
rounding by $h$ on each of $q(q+1)/2$ axes adds at most
$hq(q+1)/2$. This calculation requires no independence under $p$.

\begin{theorem}\label{thm:attempt}
Assume the publication, positivity, precision and product comparison
conditions above. Suppose every unsuccessful round uses one of these two exits,
with \eqref{eq:fill} on the early exit and
$\mathbb E_{P_t}\ell\le\beta_{\rm a}$ on the ordinary exit.
Assume the same comparison distribution for both exits throughout
an attempt and a common $L\ge1$ bounding $|\ell|,|V|$.
Then a probe either posts with the current-mean guarantee above
or accumulates reference log gain at least $3M$.
\end{theorem}
\begin{proof}
Apply the simultaneous regret estimate to $g=\ell/L$ with
$\lambda=\beta_{\rm a}/L$. After at least
$\max(1,\lceil\log_2(K_{\rm rows})/\lambda^2\rceil)$ witness
rounds, the average of $\ell$ on every row is at most
$3\beta_{\rm a}$. The mean witness $X$ therefore satisfies
$\mathbb E_pX\ge\tau$ and
$\mathbb E_{\sigma/\|\sigma\|}X\le3\chi\beta_{\rm a}=\tau/4$.
Section~\ref{part:witness} with $\gamma=\tau$ gives a correction of current mean
at most one and reference log gain at least
$\xi_c\|\sigma\|$, $\xi_c=\alpha\tau/2$. Rebuild the bins with
the corrected weights. The auxiliary comparator may change between
attempts. The true measure for the probe must remain fixed.
Since $\|\sigma\|\ge M/\chi$, at most
$\lceil3\chi/\xi_c\rceil$ consecutive corrections suffice.
Earlier corrections have nonnegative reference gain if a later
attempt posts. The counts of corrections and witness rounds per
attempt are polylogarithmic when
$L$ is polylogarithmic, $K_{\rm rows}$ polynomial and the tolerance
fixed. Each projected ascent still uses up to $J$ steps.
\end{proof}

%% file: paper/progress.tex
\section{Progress of the recursive search}\label{s7}
\input{paper/transition.tex}
\subsection{Rank selection under a density cap}\label{part:ranks}
Fix a state and split each of its 79 bands into six cells.
Write $f_C$ for the density cap on cell $C$, $y_C$ for an endpoint
value, $l_C>0$ for a slope and $Q(w)\in[0,1]$ for a step function.
Set $d(w)=y_C-l_C(1-Q(w))$ on $Q(w)>0$ and $d(w)=0$
otherwise. We never request a child score at zero failure. Maximize $\int p d$ over densities
$0\le p\le f_C$, $\int p\le1$. Fill positive values in decreasing
order, breaking ties by rank. Then
\[
 \int p d=\min_{v\ge0}\left(v+\sum_C f_C\int_C(d(w)-v)_+\,dw\right).
\]
Indeed the right side bounds every feasible integral from above.
If all positive values fit take $v=0$. Otherwise fill to mass one
and set $v$ to the last value used. This attains equality including
on the tie set. Truncating the final interval preserves the cap.
This constructs a conditional subprobability without renormalizing.
It occurs after fixing the physical quote and may depend on that quote.

\paragraph{Computing the cell credit.}
Let $S$ be the degree-six Bernstein polynomial stored as
\texttt{step} in the pricing profile. For its controls $s_i$,
the derivative controls are $6(s_{i+1}-s_i)$ and those of
$-S''$ are $30(2s_{i+1}-s_i-s_{i+2})$.
Restricting each polynomial to the nineteen intervals
$[j/100,(j+1)/100]$, $0\le j<19$, gives positive controls for both.
The additional verification script checks this with rational arithmetic.

Suppose $Q$ is nondecreasing within a band $I=(u,h]$. Since
$S'$ decreases, integrating
$(S'(x)-S'(y))(Q(x)-Q(y))\le0$ over $I^2$ gives
\[
 M_i\int_I S'(w)(1-Q(w))\,dw
 \ge M_i(S(h)-S(u))(1-\overline Q_I).
\]
For the six equal cells of the band the right side equals
$\sum_{C\subset I} A_C(1-\overline Q_C)$ with
$A_C=M_i(S(h)-S(u))/6$. This averaging takes place over the
whole band before subdivision. It requires a monotone failure
profile and an integral lower bound from the original feedback.

\begin{lemma}\label{lem:ramp}
Suppose the remaining failure credit is at least
$B_0+\sum_C A_C(1-\overline Q_C)$, with $\overline Q_C$ the uniform
cell mean and $A_C\ge0$. For any $0\le m_C\le
\min\{f_C|C|,A_C/l_C\}$ the combined contribution is at least
\[
 B_0+\min_{v\ge0}\left[v+\sum_C
 \min\{A_C,m_C(y_C-v)_+\}\right].
\]
\end{lemma}
\begin{proof}
Fix $v\ge0$ and write $m=m_C$, $A=A_C$, $l=l_C$ and $y=y_C$.
At a point with $Q>0$,
\[
 A(1-Q)+m(d-v)_+
 \ge (A-ml)(1-Q)+m(y-v)_+\ge m(y-v)_+ .
\]
At a point with $Q=0$ the left side is $A$. Thus on the whole
cell the left side dominates $\min\{A,m(y-v)_+\}$. Average over
the cell, increase the coefficient of the average positive part
to $f_C|C|$, sum over cells and then minimize over $v$.
\end{proof}
For $m_C>0$ the only possible breaks are $y_C$ and $y_C-A_C/m_C$.
Rounding $A_C$ down to a multiple of $m_C$ preserves the lower bound.
Start at zero and integrate the slope up to each nonnegative break.
Beyond the last break the slope is one. This proves the finite
minimization used by \texttt{ramp} in \texttt{round70\_pricing/verify.py}.
Theorem~\ref{thm:calibrated} derives the external credit.

\subsection{Paying negative intercepts with the same selection}\label{part:ranks2}
Let $a_C=y_C-l_C$, $\Xi=\max_C(-a_C)_+$. If $\Xi=0$ there is no
loss. Otherwise write $b_*=\max_{a_C<0} y_C$. Suppose a nonnegative
success credit covers $\Xi$ whenever active mass is at least $z_0$.
For smaller active mass suppose $Q(w)=1$ for $w>z_0$. Put
\[
 t_C=\mathbf1_{y_C>b_*} f_C |C\cap(z_0,1]|,\quad
 M_+=\sum_C t_C,\quad P_+=\sum_C t_C a_C .
\]
If $M_+>1$ or $P_+\ge\Xi(1-M_+)$, the success credit plus
$\sum_C a_C\int_C p(w)\,dw$ is nonnegative. For large active mass
use $\int p\le1$. Otherwise, if a negative intercept is selected
with positive mass, its ordering value is at most $b_*$. Every
interval counted by $t_C$ has strictly greater value, so all are
filled, forcing $M_+\le1$. Their credit is $P_+$ and the remaining
loss is at most $\Xi(1-M_+)$. For failure fraction $p_0>0$ the
decomposition $p_0d(w)+(1-p_0)a_C$ therefore uses a single measure
for both terms. When $p_0=0$ choose zero transfer.
\subsection{Boundary repetitions with integrated errors}\label{app:joins}
We specialize Boundary frames and Joining runs in \cite{hm},
\texttt{progress.tex}, to executed child measures and additive
deficits. We state the exact local hypotheses so that a proof for
a different row or for error-free leaves is not silently imported.

Take the odd list length $J=1000000001$ used in the charge tests.
Use Oriented lists of \cite{hm} with the row's $\alpha$, taking
the coordinate ranks
$\lceil rJ[\alpha+(1-2\alpha)(m-1/2)/J]\rceil$,
$1\le m\le J$, in the pool of child lists.
The middle member of a failing scalar output witnesses failure
fraction exceeding $1/2$. For state $i$ and incoming mark bound $p$
use the positive-failure target
\[
 T_i(t;p)=\Gamma_i(p)[\alpha+(1-2\alpha)t]-P_i+M_i H_i(p),
 \qquad \Gamma_i(p)=c_i+rM_i[L(\bar p_i)-L(p)] .
\]
Here $H_i$ is the rebate of Section~\ref{part:markloss}, $H_i(0)=0$.
At $t=0$ use only the floor and the zero-selection convention.
At entry the mark bound is zero, and a failed middle member has
target at least $B_0=\Gamma_0(0)/2-P_0$. The entry test is
\[
                    B_0-2\mathcal M\bar L>0 ,
\]
where $\mathcal M$ bounds nominal mass of the run and $\bar L$
is its largest single-exit log loss bound. The thirteen early tests
in \texttt{audit.py} use the finite-memory mass of Section~\ref{app:expenses},
before substituting the fees into the local sweep. For the other
rows the following lower bounds are obtained by rounding down
in \texttt{rebuild\_suffix.py} with the actual targets.
\begin{center}\small
\begin{tabular}{lrrrrrrr}
\toprule
&\texttt{t10\_11}&\texttt{t10}&\texttt{c9}&\texttt{c7\_8}&\texttt{c7}&S7&S5\\
\midrule
Gap above &1226&1192&1063&1015&488&1.031&.633\\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}\label{lem:join}
Suppose the ordinary score implication holds for each selected row
under the kernels and Cartesian references of Section~\ref{app:carry}, Section~\ref{app:expenses},
with positive uniform slack for modifications and additional
expenses. More precisely, assume that on a positive failure fraction
the executed score is at least the target less a deficit obtained by
summing the transported child shortfalls as in
Section~\ref{sec:majority}. On every outcome require the stated
single-exit floors. Suppose the deficit from record modifications
at each call, including frames, can be made smaller than any fixed
positive constant on its nominal reference. Then the rows admit
fixed repetition counts, a bounded root measure depending only on
$S$ and the schedule, and a strictly positive root gap before
charging the transported leaf errors. The extra coefficients
on the errors change the composed estimate by only a constant.
\end{lemma}
\begin{proof}
Proceed upwards from the last run. At a boundary insert an upper
market with $r$ probes and no boost, pivot birth or local reference.
In each probe run $m$ successive lower entries with the same
incoming law and threshold, resetting the lower state, streaks
and marks to zero and keeping the expert weights. Return the
coordinatewise median of their middle members. Take the median
over probes, orient it by its labels and repeat it $J$ times.
Neither frame contributes to the ordinary price record. The
lower-class return in the repetition frame is $(1+P)/2$, with
$P$ the product of the lower entries' returns. Use the upper far
exit on the product over probes.

Let $V$ be the lower nominal entry measure including previously
chosen reserves. Its mass is bounded by $U$, and write $L'$ for
the lower single-exit bound. By induction the lower gap
$\Delta'=B'_0-2UL'$ is positive. The same $V$ works for every
probe and repetition since the entry coefficients and caps use
only the common incoming data. Passing from a dominated executed
measure to $V$ adds log score at least $-UL'$ by the floor.
A failing middle member thus earns at least $B'_0-UL'$ less its
error, and every member earns at least $-UL'$.

Use reference $\zeta V$ at the boundary with rational
$0<\zeta\le1$. Transport these extra components up the ordinary
edges by the product bounds of Section~\ref{sec:history}, with
one possible birth, maximizing over compatible state sequences.
At a lower entry the incoming law occurs only in product factors
of at most $q_c+1$ slots, with any cap applied afterwards.
An upper arity $v\ge q_c$ therefore gives the same relative
and absolute bounds there. At distance $n$ above the boundary
the added mass is bounded by $C\zeta(1+n)\rho^n$, with $C$
depending only on the lower rows and finitely many boundary
choices already made. Indeed the lower offsets have summable
coefficients by geometric decay, and a pivot can be born at
only one of the $n$ upper levels or below. The state ratios
telescope on both sides of a birth. Use the uncapped product
majorants for this estimate and propagate the absolute caps
separately. The maximum in $n$ is finite. Thus the extra expense,
at most this mass times $r\bar L+\log(1/s_\infty)$, can be made
less than half the upper slack. Choose $\zeta$ also small enough
to leave the upper entry gap positive after adding this mass.
This choice is independent of $m$.

If the boundary median fails in a slot, at least half the probe
medians fail there, each with at least half its middle members
failing there. This holds for either sign since signed negation
commutes with odd medians. For each such probe the integrated
$\log P$ is at least $m\Delta'/2$ less the sum of entry errors.
Always $\log((1+P)/2)\ge-\log 2$, and also it is at least
$\log P-\log 2$. Consequently the boundary score on failure
is at least
\[
 \zeta\left(\frac{rm\Delta'}4-U(r\log 2+\log(1/s_\infty))\right)
 -(r+1)\delta_0-\zeta\sum_{p,a}E_{pa},
\]
where $E_{pa}$ are the entry errors and $\delta_0$ bounds the
modification deficit of each frame. Choose odd $m$ large enough
that the part preceding the errors exceeds the largest upper
target. The integrated errors may be subtracted even when they
exceed the ideal gains because the unconditional floor still holds.
There are finitely many boundaries, so one positive $\delta_0$
suffices. All added factors and multiplicities are constants.

At the root the construction starts with the uniform law on $S$.
Neither the incoming law nor the nominal coefficients, birth
indices or caps use the demands, analysis ranks or realized
probe maxima. Set the measure to zero on classes discarded at the
root whose recorded return is one, charging the omission in the
assumed deficit. This is a public choice. Passing to this nominal
measure on a failure uses the same floor argument as at a lower
entry. Writing $U_*,L_*$ for the full root mass bound and floor,
one gets $c_0=B_0-U_*L_*$ and $a=U_*L_*$, with $c_0>a$.
This proves the lemma.
\end{proof}

This argument uses the ordinary score implication on the actual
child returns. In particular it does not infer a bound on changed
learner weights merely from the sign tests on nominal draws.
\subsection{The ordinary score implication}
Here we deduce the ordinary implication of Lemma~\ref{lem:join}
under the event hypotheses of Theorem~\ref{thm:calibrated},
the laws of Section~\ref{app:expenses} and the prescribed list recursion. In
particular, the sign and score comparisons have to hold on the
actual transcript. No independence of the child score and its
incoming rank is assumed.

At one probe with posted price $Y$ and incoming threshold $t$,
let $p_0$ be the child list's failure fraction at $t$. Use the
rank order of decreasing surplus $d_s(Y)=A_s-Y_s$. At rank $w$
take the child threshold $\max(t,d_Y(w))$. If the threshold
increases, take the rank slot as pivot, otherwise retain the old
threshold description. The Coupled signs lemma of \cite{hm} gives
exactly the $Q$ required by Section~\ref{part:ranks}. Indeed, writing $p(t')$
for the child failure fraction at threshold $t'$, use a single
uniform variable for all slot signs. Conditional on its being at
most $p_0>0$, the probability that the protected prefix ends before
$w$ is
\[
 Q(w)=p(\max(t,d_Y(w)))/p_0 .
\]
This is nondecreasing and equals one above the active mass.
For $p_0=0$ use empty transfer. The sign test sees an independent
product law on the ordered slots before the mark divisor since
the local part of the reference is never cut down. This independence
is in the analysis and does not constrain how the physical price
was found. The rank selection sorts finitely many cells split at
the slot endpoints, and truncates a last interval. All endpoints
and choices are measurable by finite comparisons and arithmetic
on the incoming masses. In particular the conditional density
required in Appendix~\ref{moment} holds for every past, even when the
chosen intervals themselves depend on the past.

For $p_0 Q(w)>0$ the child target after multiplication by $\lambda$
is bounded below by
\[
 p_0[y_C-l_C(1-Q(w))]+(1-p_0)(y_C-l_C).
\]
This is the affine identity of Section~\ref{part:markloss} at the upper endpoint
of the mark bound. The coefficient of the child $\Gamma$ is at
least $\alpha$, so the endpoint substitution is conservative.
Select positive values of the first bracket by Section~\ref{part:ranks}, taking
no weight at $Q=0$. The failure integral of
Theorem~\ref{thm:calibrated} and Lemma~\ref{lem:ramp} pay for the
first bracket. The success integral and Section~\ref{part:ranks2} pay any
negative intercept of the second bracket with that same selection.
Thus the integrated log numerator plus the selected ideal targets
at this probe is at least
\[
 p_0\left[\frac{c_i+d_i}{r}
              +M_i\{L(\bar p_i)-L(u)\}\right],
\]
where $u$ is the actual incoming mark probability and $d_i$ the
strict surplus in the failure sweep. If the implementation ends
a probe by exhaustion with no child and a fabricated list, its
$3M_i$ credit must cover the failure part directly. It suffices
to charge the local failure integral at $Q=0$ and the local success
credit without using a child, as in Theorem~\ref{thm:calibrated}.
There is then no error branch for this probe.

Write $t_{\rm out}>0$ for the parent list failure fraction. By
Oriented lists the average $\bar p_0$ over probes satisfies
\[
 \bar p_0\ge\alpha+(1-2\alpha)(t_{\rm out}-1/(2J))
 \ge\alpha
\]
since $t_{\rm out}\ge1/J$. With $u\le p\le\bar p_i$, sum the probe
bounds, subtract the charge in Section~\ref{app:expenses} and keep the saving
$M_i J_0(1-\mathbb E[1/T_K])$ on local mass. Here $K$ is binomial
with parameters $q,u$ and $J_0$ is the rounded upper exit cost.
The saving uses this same rounded cost because the remaining
mass times the rounded cost still bounds the true bill. By the
rebate inequality of Section~\ref{part:markloss},
\[
 J_0(1-\mathbb E[1/T_K])+r\alpha[L(p)-L(u)]\ge H_i(p).
\]
The target follows with spare terms $\alpha d_i$ and
$.002-\Gamma_i(0)(1-2\alpha)/(2J)$ before modifications and
further reserves. Each exceeds $10^{-4}$ in the rational tests.
The algebra applies only on positive failure. On zero failure
the unconditional floor suffices. By Section~\ref{app:expenses} and positivity,
an error in a selected child is charged at most its integral
against $\lambda\,d\pi$, without multiplying by $p_0$ again.

At the bottom take the oriented price of Section~\ref{price}, copied
$J$ times, with return one. Its deficit is at most a fixed upper
bound for the positive target times the scalar violation indicator.
Section~\ref{sec:majority} therefore applies to the expanded error
sum. This reduces the ordinary hypothesis to the local event and
list hypotheses and the composed moment estimate, with the
modification budget supplied by Theorem~\ref{th:blocks}.
\section{Signed rank weights and calibrated gains}\label{s8}
\subsection{Comparison of arities}\label{part:arities}
Fix the past and a slot law. Break ties by fixed priority and
represent a draw by a uniform rank on $[0,1]$ in decreasing order
of utility. Subdivide an atom uniformly, keeping the same feedback
on each copy. Let the active ranks be $[0,a]$ up to endpoints and
let $|F|\le1$ be the feedback. For $b_{i,n}(x)=\binom ni x^i(1-x)^{n-i}$ put
\[
 P(x)=6\sum_{i=0}^5 w_{i+1}b_{i,5}(x),\qquad
 D(x)=k\sum_{i=0}^{k-1}u_{i+1}b_{i,k-1}(x).
\]
The real score uses six ordered independent draws with weights $w$
and subtracts $\psi$ if any draw is active. The auxiliary score uses
$k$ ordered independent draws with weights $u$. Inactive draws score zero.

\begin{lemma}
The expected real score is at most the expected auxiliary score
for all bounded feedback as above if
$\int_0^a |P-D|\,dx\le\psi[1-(1-a)^6]$ for every $a\in[0,1]$.
\end{lemma}
\begin{proof}
Condition on a distinguished draw at rank $x$. Exactly $i$ other
draws precede it with probability $b_{i,n-1}(x)$ for sample size $n$.
Sum over distinguished positions. The expected difference equals
$\int_0^a F(P-D)\,dx-\psi[1-(1-a)^6]$, which is nonpositive.
\end{proof}
The test in \texttt{fee.py} elevates the difference to degree $k-1$
and restricts it to intervals of length $1/n$. Replace the local
Bernstein controls $e_i$ by $|e_i|$ to majorize the absolute
difference by positivity. The antiderivative has controls
$C_j=C_0+\sum_{i<j}|e_i|/(nk)$ by differentiation. Carry $C_k$
to the next interval. The chord of $1-(1-a)^6$ is a lower bound
by concavity. Its controls interpolate the endpoint values linearly.
Comparing corresponding controls proves the inequality on the
continuum. At the origin both sides vanish. Conditioning permits a
different valid choice in each round. The calculation alone gives
no comparison for a correlated temporary table.
\subsection{From observed feedback to a rank integral}\label{part:coupling}
Fix the quote $Y$, the demand vector $a$, the oriented child lists
$X_s^m$ with weights $\omega_m$ summing to one, and slot masses $\mu_s$
summing to one. Use the lexicographic label convention of \cite{hm}
in which a child label never ties the query label zero. Write
\[
 d_s=a_s-Y_s,\quad
 p(t)=\max_s\sum_m\omega_m{\bf1}_{X_s^m<(a_s-t,0)},\qquad
 \pi_s=\sum_m\omega_m{\bf1}_{X_s^m<(Y_s,0)} .
\]
Then $p$ is nonincreasing and $\pi_s\le p(d_s)$ by substitution.
The observed feedback $f_s=1-2\pi_s$ has the following joint
representation (the coupled signs of \cite{hm}). For a single
uniform $U$ on $(0,1)$ set $Z_s=1-2{\bf1}_{U\le\pi_s}$.
On $U>p(t)$ every slot with $d_s\ge t$ has positive sign.
On $U\le p(t)$ denote by $\zeta$ the mass of slots with $d_s>t$
and $p(d_s)<U$. These slots also have positive sign. They form a
prefix in decreasing surplus order including entire tie classes.

Let $d(w)$ be the surplus at rank $w$ in this order. For $p_0=p(t)>0$
and almost every $w$,
\[
 Q(w)=\Pr(\zeta<w\mid U\le p_0)=p(\max(t,d(w)))/p_0.
\]
Indeed, above the threshold, missing the slot containing $w$ means
$U\le p(d(w))$. At or below the threshold it is always missed.
This proves monotonicity on the full rank interval and identifies
the child failure fraction even on a plateau. If $p_0=0$ only the
success event is needed.

Let $R$ be the reference integral of the log numerators at this quote.
For gains concave on the full slot cube with positive factors there,
$R(f)\ge\mathbb E R(Z)$ by composition and Jensen's inequality.
A restriction to antisymmetric feedback alone would not justify
this step, since opposite slots need not have opposite coupled signs.
Suppose the deterministic sign estimates are $R(Z)\ge B$ on success
and $R(Z)\ge M_i[S(\min(\zeta,h))-L(u)]$ otherwise,
where $h$ is the largest transferred rank and here $S$ includes
any constant fee and profile shifts. Integrating
$S'(w){\bf1}_{w\le\zeta}$ gives
\[
 R(f)\ge(1-p_0)B+p_0M_i\left[S(0)-L(u)
                 +\int_0^h S'(w)(1-Q(w))\,dw\right].
\]
Thus Section~\ref{part:ranks} applies even when the quote depends on all previous
feedback. Theorem~\ref{thm:calibrated} derives both estimates
and subtracts the common posting denominator separately.

\paragraph{Interpolation of the mark saving.}
Write $T,L,H$ in degree six Bernstein form, with $T_0=1$,
nondecreasing $T_j,L_j$ and
$H_j=\min_{t\le j}\{J(1-1/T_t)+r\alpha(L_j-L_t)\}$ for
$J,r\alpha\ge0$. The choice $t=j$ gives $0\le H_j\le J(1-1/T_j)$.
The sequence $r\alpha L_j-H_j$ is a running maximum, hence
nondecreasing. The derivative formula for Bernstein polynomials
preserves this ordering as monotonicity of the interpolant.
For six independent marks of probability $u$, the reweighted mass
is $m=M\sum_j b_{j,6}(u)/T_j$. Consequently for $u\le x\le1$,
\[
 M H(x)\le M H(u)+r\alpha M(L(x)-L(u))
 \le (M-m)J+r\alpha M(L(x)-L(u)).
\]
The reciprocal is taken before averaging. This justifies the
controls in \texttt{verify.py} whenever
the transition supplies the indicated order of mark probabilities.
\subsection{Calibration and the protected prefix}\label{part:calibration}\label{sec:calibration}
We now derive the sign estimates used in Section~\ref{part:coupling}. The
pointwise statement is for each fixed coupled sign vector, integrated
over the reference draws. Individual ordered tuples may have
negative gain. Throughout, $q$ counts true draws and $k$ counts
auxiliary positions. The signed stages through \texttt{c7} have
$q=6$, S7 has $q=5$, and S5 has $q=4$.
Here calibration refers to the posting and gain parameters.
Theorem~\ref{th:labels} supplies consistent demands for these quotes.

\paragraph{Keeping comparisons when posting.}
For completeness we give the grid argument of \cite{hm}
(Posting a grid price) and its indexed cost. Suppose the comparisons
are $w^\top y\le\kappa+z$ where $z$ ranges over the integers in
$[-4R,4R]$, $R$ integral. Binary comparisons have $w=e_a-e_b$
for signed unit vectors and $\kappa=0$. Unary ones have $w=e_a$
and offset zero or a signed historical price on the grid
$(2k_0)^{-1}\mathbb Z$. Put $\vartheta=1/(16Nk_0)$.
For each direction and offset take the least such right side
$c\ge w^\top y-2\vartheta$, skipping an empty choice.
Every comparison true anywhere in the perturbation box then
holds weakly at any solution of $w^\top Y\le c$ for these choices.

On signed slots add the arc $b\to a$ of length $c$ and its
reflection $-a\to-b$ for binary comparisons. A unary comparison
uses $-a\to a$ of length $2c$. Zero directions are automatic.
All lengths are multiples of $1/k_0$. Subtract the test potential
difference from each length. The reduced lengths are at least
$-4\vartheta$, so each simple cycle has length at least
$-8N\vartheta=-1/(2k_0)$ and hence nonnegative length. Take
shortest distances $\pi$ from a new zero source and set
$Y_a=(\pi(a)-\pi(-a))/2$. Averaging the two reflected inequalities
proves feasibility, including the self-reflected arcs.
This grid quote is determined before feedback and works for all
subsequent choices of test index.

The bound $4R$ applies to the integer comparison, whereas historical
offsets enter the posted price too. If the largest absolute offset
on the ancestor path is $H$, every arc has length at most
$2(4R+H)$ in absolute value. The distances lie between
$-2(2N-1)(4R+H)$ and zero by simple paths, so
$|Y_i|\le (2N-1)(4R+H)$. Start with $H=0$ and use only ancestor
postings as offsets. There are $O(\log(2N))$ levels and $k_0$
is common to the tree. Thus the integer parts have
$O(\log R+\log^2(2N))=O(\mathfrak b)$ bits and all coordinates
lie on the same grid. Selecting coordinates, orienting signs and
taking odd medians preserve both bounds. Interrupted prefixes
obey the same argument.

For the indexed cost suppose the quote and offset integer parts
have $\soft(N^4)$ bits, and there are $\soft(N)$ historical
coordinates used as offsets and $\soft(N^2)$ directions including
offset choices. Extract integer parts once per coordinate by the
ladder of Section~\ref{cost:reg}. Computing $\lceil w^\top y-2\vartheta-\kappa\rceil$
then needs only a bounded carry from fractional parts. Clip
to the allowed range, discarding overflows above it. Shortest
paths on the resulting graph cost $\soft(N^3)$, so the posting
cost is $\soft(N^5)$ under these input bounds.

\paragraph{Retention under arbitrary choice of test index.}
Assume true comparisons are the surplus comparisons against each
other and threshold $t$. If $d_s(Y)>t$, ground cannot weakly beat
$s$ at the chosen test price, or it would also do so at $Y$.
Likewise a strict posted ordering of two slots holds at the test
price. A test-active slot has posted surplus at least $t$.
Consequently on the failure event of Section~\ref{part:coupling} the protected
whole classes occupy an active initial interval in test order.
On success all test-active slots have positive sign and their
mass is at least $z_t=\mu\{d_s(Y)>t\}$. Neither inference requires
that ties at $Y$ persist at the test point.

\paragraph{The reference and the two fees.}
Fix the history, test price, marks rule and coupled signs.
Draw $q$ independent copies of a jointly distributed slot and
mark, ordering the copies by test utility with ground winning
zero ties. Split atoms by independent uniform ranks within each
slot. Let $u$ be the marginal mark probability and $J$ the count.
The reference has density $M_i/T_J$ relative to this draw law,
with $1=T_0\le\cdots\le T_q=\chi_i\le\chi=16$. Use the
row maximum $\chi_i$ for the logarithmic estimates and the
common upper bound $\chi$ for the learner. The unmarked score is
\[
 G=\sum_{j=1}^{m}w_j s_j-\psi'{\bf1}_{m>0},
 \qquad W_j=\sum_{a=1}^j w_a,\quad W_0=0,\quad W_q=1 ,
\]
where $m$ is the active count. Use the actual affine weights
without adding a further perturbation. Write $\psi\ge\psi'>0$
for the original fee and $S_*=\sum|w_j|+\psi$.
The reference log numerator divided by $M_i$ is
$\mathbb E[T_J^{-1}\log(1+\eta T_JG)]$.
We check $\eta\chi_i S_*<1$ in each row.

On failure fill the inactive zeros with independent fair signs,
even for repeated occurrences in the same slot. Charge $\psi'$
on the completed tuple whether or not a draw is active. Its
conditional mean equals $G$ when $m>0$ and is $-\psi'\le G$
otherwise. Concavity and monotonicity of the logarithm therefore
give a lower bound by averaging the completed log numerator.
The completed data can be sampled as independent marked points
with signs before sorting, since the ground comparison is
pointwise in each draw.

Write $X=w^\top s-\psi$ on the completed word. By integrating
the logarithmic derivative between $X$ and $X+\psi-\psi'$,
the improvement after division by $T_J$ is at least
$\eta(\psi-\psi')/(1+\eta S_*T_J)$. If $u\le\bar p_i$ let
\[
 \Theta=\sum_{j=0}^q T_j b_{j,q}(\max_i\bar p_i),\qquad
 \Delta=\left\lfloor\frac{\eta(\psi-\psi')}{1+\eta S_*\Theta}
                  \right\rfloor_{10^{-14}} .
\]
The floor is to the indicated mesh. Jensen's inequality for the
decreasing convex reciprocal gives mean improvement at least
$\Delta$, since $J$ has the binomial marginal and the multipliers
are nondecreasing. No independence of sign and mark is used.
The improvement is relative to the completed old-fee lower bound.
On an all-inactive actual tuple the two actual gains are both zero.

For a transition of rank $w$ let the incoming high set have
mass $a\le w$. Its multiplier in Section~\ref{s7} is at most $b$,
including the discount on a long high run. With the mark
indicating membership in this set, the next mark probability is
at most $ba\le bw\le bW_j^{\rm band}\le\bar p_j$, where
$W_j^{\rm band}$ denotes the band upper endpoint. In fact
$bW_j^{\rm band}=(B-b)/(B-1)$ and
$\bar p_j=(B-\beta g_j/g_{\max})/(B-1)$. This also covers
the strict unmodified boost. A new entry with no marks starts
at zero. The argument concerns the nominal independent local
draws. It makes no product assumption on a capped deep measure.

\paragraph{Success.}
The prefix sums satisfy $W_j>\psi$ for $j\ge1$. Put
$W_*=\max_jW_j$ and take
$c_+\le\log(1+\eta\chi_i W_*)/(\chi_i W_*)$ rounded down.
The chord from zero gives normalized gain at least
$c_+(W_m-\psi)$ for $m>0$, and zero for $m=0$.
For $a$ the actual test-active mass, $m$ is binomial with
parameter $a$. Set $V_0=0$ and $V_j=W_j-\psi$ otherwise.
For any $z\le z_t$ use
\[
 B_+(z)=c_+\min_j\{\text{Bernstein controls of }
              \textstyle\sum V_j b_{j,q}\text{ on }[z,1]\}.
\]
This lower bound follows by positivity of the basis since
$a\ge z_t$. It is nonnegative and nondecreasing because
restriction takes convex combinations. Monotonicity of the
individual prefix sums is unnecessary.
\subsection{A quadratic lower bound for each protected sign law}\label{part:signbound}
\label{sec:quadratic}
For the completed word define
\[
 C\ge\frac{-\log(1-\eta S_*)-\eta S_*}{S_*^2},\quad
 U(X)=\eta X-CX^2,\qquad
 L_j(X)=T_j^{-1}\log(1+\eta T_j X).
\]
Truncate the numerator series at degree 32. Bound the remainder
by $(\eta S_*)^{33}/[33(1-\eta S_*)]$ and round the quotient up
on a $10^{-14}$ mesh. The series bounds $U(X)\le L_0(X)$ on the
whole range. We first bound $\mathbb E U$ for arbitrary signs
on the unprotected tail, then pay for $U-L_J$.

\begin{lemma}\label{lem:psd}
For the weights of every actual row, conditional on $\ell$ draws
in a protected prefix, the expected off-diagonal quadratic form
of the remaining ordered weights is negative semidefinite as a
form on functions of tail rank.
\end{lemma}
\begin{proof}
For $n=q-\ell<2$ there is no cross term. Otherwise distinguish
two of the $n$ independent uniform tail ranks and condition on
the other $n-2$. They cut the unit interval into intervals indexed
by the number $a=0,\ldots,n-2$ of preceding points. For a function
$f$ let $v_a$ be its integral over interval $a$. In two intervals
$a\le b$ the ordered weight product is
$w_{\ell+a+1}w_{\ell+b+2}$, including when $a=b$.
Thus after dividing by $n(n-1)$ the negative cross form is
\[
 \sum_{a,b} r_{\max(a,b)}
       (w_{\ell+a+1}v_a)(w_{\ell+b+1}v_b)
 =\sum_{j=0}^{n-2}(r_j-r_{j+1})
          \left(\sum_{a\le j}w_{\ell+a+1}v_a\right)^2 ,
\]
where $r_j=-w_{\ell+j+2}/w_{\ell+j+1}$ and $r_{n-1}=0$.
The exact weight checks give $r_j\ge r_{j+1}$. Averaging preserves
the sign. The same argument applies to any reweighted point law
after splitting its atoms into uniform ranks.
\end{proof}

\paragraph{Supporting affine functions.}
Fix $0\le z\le h_*$ with positive signs throughout the first
$z$ of the rank interval. The checked range is $h_*=0.19$ except
for S5, where $h_*=0.23$. Conditional on $\ell$ protected draws,
rescale the remaining interval to $[0,1]$. Let $f(x)$ denote
the conditional mean of one plus the completed sign at rank $x$.
Thus $0\le f\le2$ and the second moment of one plus the sign
is $2f$. Conditional on the ordered ranks the individual signs
are independent under the fixed coupled vector. With
$X_\ell=2W_\ell-1-\psi$, $v_j=w_{\ell+j}$, and ordered tail
ranks $x_j$, the exact conditional expectation is
\[
 U(X_\ell)+
 \mathbb E\sum_{j=1}^n v_j(\eta-2C(X_\ell+v_j))f(x_j)
 -C K_\ell(f,f),
\quad
 K_\ell(f,f)=\mathbb E\sum_{j\ne b}v_jv_b f(x_j)f(x_b).
\]
For any anchor $d$, Lemma~\ref{lem:psd} gives
$-K_\ell(f,f)\ge K_\ell(d,d)-2K_\ell(d,f)$ by polarization.
The resulting lower bound has constant
$U(X_\ell)+C K_\ell(d,d)$ and a linear integral with density
\[
 g_\ell(x)=n\,\mathbb E\left[
 v_j\left(\eta-2C\left(X_\ell+v_j+
            \sum_{b\ne j}v_b d(x_b)\right)\right)\right],
\]
where $x$ is a distinguished tail draw, $j$ its random rank
among the $n$ points, and expectation is over the other $n-1$.
For $n=0$ use zero density and cross term.

\paragraph{Why a different anchor per control is legitimate.}
The mixture weights for $\ell$ are $b_{\ell,q}(z)$.
With $t=z/h_*$,
\[
 b_{\ell,q}(h_*t)=\sum_{i=\ell}^q b_{i,q}(t)b_{\ell,i}(h_*)
\]
by binomial thinning. For a fixed $z$ keep the same rescaled $f$
in all terms. Each control $i$ is a positive mixture of the
conditional functionals with weights $b_{\ell,i}(h_*)$.
Apply the tangent bound separately to that mixture with the
anchor for $i$. This argument imposes no common tail function
across different $z$.

The anchors alternate between zero and two on the consecutive
intervals in the supplied knot lists. Compute $K_\ell(d,d)$ by
multinomial counts of the $n$ draws in those intervals.
For $g_\ell$ condition on the interval counts of $n-1$ draws.
If $r$ of them are in the interval containing $x$, the number
of these preceding $x$ is binomial with parameter its relative
position in the interval. Thus the density on that interval is
a Bernstein polynomial of degree at most $q-1$, elevated to five.
Form the mixed density $g^{(i)}$ using the same mixture as for
the constant. On each of 64 equal subintervals $I$ of each
anchor interval, let $e_{Ij}$ be its six controls. Then
\[
 \int g^{(i)}f\ge-2\int(-g^{(i)})_+
 \ge-2\sum_I\frac{|I|}{6}\sum_{j=0}^5(-e_{Ij})_+ .
\]
Subtract this last penalty from the mixed constant, rounding
the net loss upward to $10^{-19}$ on the six-draw rows.
This constructs the lower controls from the weights alone.

Write $S$ for the stored prefix polynomial and $c_0$ for the
constant convention in the certificate. For six draws $c_0=0$.
For S7 and S5 the files shift the computed lower controls up by
$c_0=\eta\,\texttt{DELTA}$ and subtract it in the cell calculation.
The checker restricts the stored $S$ back to $[0,h_*]$ and
verifies exact equality of every control after this shift.
Consequently $\mathbb E U(X)\ge S(z)-c_0$. Subdivision checks
$S'\ge0$ and $S''\le0$ on this entire interval.
\subsection{Loss from marks and integration of the feedback}\label{part:markloss}
\label{sec:markloss}
\paragraph{Six draws.}
For each sign word $s$ put $h_j(s)=U(X)-\underline L_j(X)$,
using a downward logarithm bound. The checker reduces positive
arguments by powers of two and uses the first twenty odd terms
of $2\operatorname{arctanh}((x-1)/(x+1))$ on $[1,2]$ with a
geometric remainder. Below one it negates the upper bound for
the reciprocal. With $\delta=0.15$ for \texttt{p0} and $0.175$
otherwise, take
\[
 A(s)=\max(0,\max_{j<6}\delta^{j-6}h_j(s)),\qquad
 B(s)=h_6(s)-A(s).
\]
Thus $U-L_J\le\delta^{6-J}A+{\bf1}_{J=6}B$ word by word.
The second table may contain negative entries. Multiplication
by $\delta^{6-J}$ weights each unmarked draw by $\delta$.
After normalization the draws are again independent with the
same tilted law. Conditioning on all marks also leaves an
independent sample. The two factors outside the expectations
are $(u+(1-u)\delta)^6$ and $u^6$. Omit a zero-probability term.

To bound either expectation under any such law, take a row of
the supplied square certificate. Choose disjoint sets of $a,j,j$
sample indices uniformly, the first set serving as anchors.
Sort the anchors by rank and require their specified sign word.
For each of the two other groups compute the same integer function
of its signs and its interleaving with the anchors. Conditional
on the complete anchor data, the two function values are independent
and identically distributed. Their product times the anchor
indicator has nonnegative expectation. Given a sorted six-letter
word the index sets have uniform placements by exchangeability
of the original indices. The code averages the product over
$\binom6a\binom{6-a}j\binom{6-a-j}j$ placements, multiplies by
the positive first column divided by $10^{23}$, and adds it to
the word table. This increases its expectation even if some
individual entries decrease.

Round the adjusted values up on the $10^{-19}$ mesh. For either
table let $D_6$ be these integer numerators. For $n>6$ define
\[
 D_n(s)=\frac{1}{n-6}\sum_{i=1}^n D_{n-1}(s\setminus i).
\]
Each six-position subword is counted exactly $n-6$ times.
A uniformly chosen subword of a sorted independent sample has
the original sorted six-draw law. Hence the maximum of $D_{16}$
divided by $10^{19}\binom{16}6$ bounds the expectation.
Call the two bounds $a_0,b_0$. The reconstructed loss is
\[
 L(u)=a_0\big(u+(1-u)\delta\big)^6+b_0u^6 .
\]
Its controls $a_0\delta^{6-j}+{\bf1}_{j=6}b_0$ match the stored
values exactly. This is a bound on the joint expectation for
each coupled sign vector. It is not a bound conditional on a
particular sorted mark pattern.

\paragraph{Four and five draws.}
Here $T_j=1$ through $q-2$, so only the last two counts require
payment. For $t=T_{q-1},T_q$ round
$U(X)-t^{-1}\log(1+\eta tX)$ upward on a $10^{-16}$ mesh.
The checker may further enlarge the first term to an upper
bound on $\log(1+\eta X)$, valid by the definition of $C$.
For $q-1$ marks generate fourteen marked draws and a single
unmarked outsider. Sort them and retain the outsider and
$q-1$ uniformly chosen others. This has the required conditional
law. Enumerate the $2^{15}$ sign words and all outsider positions.
Subtract the subword sum after deleting the outsider from the
total subword sum, and divide by $\binom{14}{q-1}$ and the
mesh denominator. The recurrence above uses $q$ instead of six.

For all marks use ordinary $q$-subwords of fifteen marked draws.
On S7 the checker can improve this bound by subtracting
$m\lfloor10^{12}X^2\rfloor$ from the integer loss numerator
before maximizing, for $0\le m\le200$. Restore the expectation
by adding $mV/10^4$ where
\[
 V=\sum_j w_j^2+2\psi\cdot1.004+\psi^2 .
\]
Indeed the cross term in the mean square of the signed sum is
nonpositive by Lemma~\ref{lem:psd} at $\ell=0$. Its mean has
absolute value at most the integral of the absolute rank density.
That density integrates to one and its negative part has integral
below $0.002$ by the Bernstein upper controls on 256 intervals.
Thus $\mathbb E X^2\le V$. Minimizing over the finite choices
is valid for every marked law. On S5 use $m=0$. These two
conditional bounds are exactly the last two controls of $L$,
with earlier controls zero.

\begin{theorem}\label{thm:calibrated}
Assume the true comparisons, feedback and nominal local reference
of Section~\ref{sec:calibration}. For each of the twenty scheduled
rows and every fixed coupled sign realization, the reference
log numerator is at least $M_i B_+(z_t)$ on success and
\[
 M_i\left[S(\min(\zeta,h_i))+\Delta-c_0-L(u)\right]
\]
on failure, where $h_i$ is the highest transferred rank.
For observed feedback the log of the normalized update integrated
against this reference is therefore bounded below by
\begin{align*}
 &M_i(1-p_0)B_+(z_t)-M_i\eta\varepsilon\\
 &\quad+M_i p_0\left[
 S(0)+\Delta-c_0-L(u)+
 \int_0^{h_i}S'(w)(1-Q(w))\,dw\right].
\end{align*}
When $p_0=0$ the entire last term is zero.
\end{theorem}
\begin{proof}
Use the fee comparison, quadratic bound and mark loss just
proved at the protected length truncated to $h_i$. The sign
law is fixed before integrating the draws. The true score is
affine on the full slot cube, so Section~\ref{part:coupling} applies even if
the test index was selected after feedback. On ambiguous records
the upper gain only raises the numerator. Integrating the prefix
derivative against the conditional tail of $\zeta$ gives the
display. The reference mass is at most $M_i$, hence the cost
of the posting denominator is at most $M_i\log(1+\eta\varepsilon)
\le M_i\eta\varepsilon$. It is included in the local expense
for $r$ probes as $rM_i\eta\varepsilon$ and must be paid once.
Corrections before a post have nonnegative integrated log gain.
An exhausted probe gives $3M_i$ by Section~\ref{part:feedback}, sufficient since
the maximum restricted control plus $\Delta$ is below three
and $B_+\le\eta W_*<1$.
\end{proof}

\paragraph{Passage to the finite certificate.}
On a band $(a,b]$ subdivided into $n$ parts the integral supplies
$A_C=M_i(S(b)-S(a))/n$ per cell multiplying $1-\overline Q_C$,
by Section~\ref{part:ranks}. The shifts are constant. Replace $L(u)$ by
$L(\bar p_i)$ for a uniform lower bound, or retain the difference
as mark credit. For a child cell with right endpoint $v$, put
$x=b_{ij}v$ and define
\[
 \Gamma(x)=c_j+rM_j[L(\bar p_j)-L(x)],\qquad
 \lambda=\frac{\rho}{\beta b_{ij}^q}.
\]
With the supplied child expense $P_j$ and the interpolated saving
$H$ of Section~\ref{part:coupling}, the endpoint and slope used by the check are
\[
 y_C=\lambda[(1-\alpha)\Gamma(x)-P_j+M_jH(x)],
 \qquad l_C=\lambda(1-2\alpha)\Gamma(x).
\]
For $0\le Q\le1$ the coefficient of $\Gamma$ in
$(y_C-l_C(1-Q))/\lambda$ is
$\alpha+(1-2\alpha)Q\ge\alpha$. Since $r\alpha L-H$ is
nondecreasing, replacing an actual mark probability at most $x$
by $x$ can only lower that expression. This proves the direction
of the endpoint substitution, including the slope. At $Q=0$
take no child payment as in Section~\ref{part:ranks}. For the older rows
the success check also uses dyadic intervals $[a,b]$ for $z_t$.
The lower credit at $a$ suffices if it pays
$\Xi(1-M_+(b))_+$, since the eligible capacity decreases with
$z_t$. This is Section~\ref{part:ranks2} with the extra positive intercept
credit discarded. The rank estimates establish the local side
of these tests. Section~\ref{app:expenses}, Section~\ref{app:joins} supply the expense and
transport arguments for deeper histories.

%% file: paper/transition.tex
\label{sec:transition}
We describe the local calculation behind the two transfer matrices.
Here the state of an edge and the past of an individual coordinate
play different roles. The edge determines the mass available for
redistribution. The coordinate's past determines its minimum payment.

\subsection{Ranks and the baseline update}
The state indices run from $0$ to $78$. Use the following rational
numbers, with the displayed decimals interpreted exactly:
\[
 B=5.812843901546,\quad d_0=0.066162613566,\quad
 Z=1+(B-1)d_0,\quad \beta=B/Z,\]\[
 \theta=1.0223617,\quad H_0=1.045224 .
\]
The state scales $g_i$ are the entries of \texttt{gg} in
\texttt{kernel.json}. For $i\to j$ put
\[
 b=\beta g_j/g_i,\qquad \ell=b/B,\qquad
 W_j=(1/\ell-1)/(B-1).
\]
The rank band is $(W_{j+1},W_j]$, with $W_{79}=0$ and $i$ fixed.
For a rank $w$ in this interval, order coordinates by their values
and take a threshold so that the mass $a$ strictly above it is
at most $w$. Ties at the threshold are low. Raising the threshold
preserves the upper bound on $a$. Write
\[
 l=\frac{1-ba}{1-a},\qquad
 m_e=\min\{0.001,0.15(1-\ell)\},\qquad
 q=\min\{1+m_e,1+(B-1)(W_j-w)/(1-w)\}.
\]
Multiplying high masses by $b$ and low masses by $l$ preserves total
mass. Since $b>1$, the function defining $l$ decreases in $a$.
Substitution of $W_j$ gives
$l\ge(1-bw)/(1-w)\ge\ell q$. Also
$1-l\le ba(1-1/B)$ because $l\ge\ell$ and
$1-l=a(b-l)$.

\subsection{History and admissible intervals}
Fix $L\in\{20,21\}$. The vector $y$ is the row indexed by $L$ and
mode 1 of \texttt{states.json}, divided by $10^{12}$. The rational tests
in \texttt{reserve.py} and \texttt{priced.py} enforce
\[
 g_i y_i\ge1,\quad 1/\theta\le y_i\le1,\quad
 1\le\theta y_j\le R_{ij}:=\theta y_j/y_i\le H_0,\qquad
 e R_{ij}\le1,\qquad e=\ell(1+m_e)<1 .
\]
Each coordinate carries an actual mass $\mu$ and a virtual mass $V$.
Initialize $V=\mu$ at the beginning of a stage. On a high step
multiply $\mu$ by $u_{ij}b$, dividing also by $\theta$ if the preceding
$L$ steps were all high, and reset $V$ to this new mass.
On a low step, let $s$ count the preceding consecutive low steps and put
\[
 V'=\ell q V r_s,\qquad
 r_s=\begin{cases}1&s<L-1,\\
 \theta y_j&s=L-1,\\ R_{ij}&s\ge L.\end{cases}
\]
Choose the actual low mass in
\[
             [\max\{l\mu,V'\},\ \min\{1,H_0 l\}\mu].
\]
If $V\le\mu$, the interval is nonempty by the displayed bounds.
We prove that a single common interpolation parameter suffices to
obtain total mass one. This also maintains $V'\le\mu'$.

\subsection{A bound on the distribution of run lengths}
At state $i$ normalize $V$ by $g_i$ for runs shorter than $L$ and by
$g_i y_i$ otherwise. Denote the result by $W$ without a subscript.
Its sum over all coordinates is at most one whenever $V\le\mu$.
Along a low transition its multiplier is $q/Z$ before reaching $L$
and $\theta q/Z$ upon reaching or exceeding $L$. At the first long
step the $y_j$ in the update cancels the new denominator.

Let $d_1=1.001/Z$ and let $U_j$ bound the total normalized mass of
runs of length at least $j$, for $0\le j<L$. Initially we may use
$U_j=(\theta d_1)^j$ by tracing the last $j$ low steps backwards.
The following simultaneous refinement preserves the bounds:
\[
 U_j\gets\min\left\{U_j,\ d_1^j
 \left(1+\sum_{p=1}^j(\theta^p-\theta^{p-1})U_{L-1+p-j}\right)\right\}.
\]
Indeed, a run receiving the extra factor on at least $p$ of those
steps already had length at least $L-1+p-j$ at their start.
Expand $\theta^k=1+\sum_{p=1}^k(\theta^p-\theta^{p-1})$
for each coordinate and sum at that common earlier time.
If fewer than $j$ steps have elapsed, the target set is empty.
The checker makes five passes, rounding upper bounds upwards.
No fixed-point argument is required.

\subsection{Paying for low runs}
Set
\[
 A_0=\theta y_j-1,\quad A_1=\theta y_j-y_i,\quad
 a_1=\theta U_1+\sum_{k=2}^{L-1}(\theta^k-\theta^{k-1})U_k .
\]
Define the reserve and the retained high multiplier by
\[
 \Delta_{ij}=
 \left\lceil(1-1/B)d_1^{L-1}\right\rceil_{16}
 g_i\frac{e}{1-e}\big[(1-U_1)A_0+a_1 A_1\big],
 \qquad u_{ij}=\lfloor1-\Delta_{ij}\rfloor_{12},
\]
where subscripts denote decimal places. Let $u$ be the common
lower bound returned by \texttt{law} in \texttt{reserve.py}.

\begin{theorem}\label{thm:mass}
For either memory length the update above admits total mass one
on every step, for every sequence of admissible ranks and states.
\end{theorem}
\begin{proof}
Induct on the length of the completed prefix. The run-length bounds
apply to every already constructed prefix, so they are available
before choosing the new masses. For $r=r_s$ the extra cost of a
low coordinate above its baseline is at most
\[
 (\ell qr-l)_+ V\le (1-l)\frac{e}{1-e}(r-1)V .
\]
For $l\le e$ use $\ell q\le l$ and $l/(1-l)\le e/(1-e)$.
For $l\ge e$ use $\ell q\le e$ and
$(1-l)e(r-1)-(er-l)(1-e)=(l-e)(1-er)\ge0$.

Only coordinates low throughout the preceding $L-1$ steps can cost
extra. Trace them to the start of those steps. If the old run length
was zero, the coefficient of its old normalized mass in
$(r_s-1)V$ is at most $g_i d_1^{L-1}A_0$. For old length $k\ge1$ it
is at most $g_i d_1^{L-1}\theta^{\min(k,L-1)}A_1$ by the normalization
above. Since $A_1\ge A_0\ge0$, summing the successive increments
of this increasing function bounds the bracket by
\[
 A_0+(\theta A_1-A_0)U_1+
 A_1\sum_{k=2}^{L-1}(\theta^k-\theta^{k-1})U_k .
\]
In particular no upper bound on the mass of length zero by $1-U_1$
is needed. Using $1-l\le ba(1-1/B)$ now bounds the total excess by
$ba\Delta_{ij}$. The high coordinates release at least that amount.
Thus the lower endpoints and the prescribed high masses sum to at
most one.

For the other direction write $P=(B-\beta/Z)/(B-1)$. The finite
tests give $ba\le bW_j\le P<1$, $ub/\theta>1$ and
$H_0\ge1+(1-u/\theta)P/(1-P)$. With upper multiplier one the sum
is at least $1-a+uba/\theta\ge1$. With upper multiplier $H_0 l$
it is at least $H_0(1-ba)+uba/\theta\ge1$. Their minimum therefore
suffices. If the endpoint totals coincide both equal one. Otherwise
interpolate linearly to one. This completes the induction.
\end{proof}

\subsection{From actual histories to observable records}
For a binary word $x$ let $n_j(x)$ count its all-$j$ windows of
length $L+1$ and set
\[
 A(x)=(uB)^{|x|_1}\theta^{n_0(x)-n_1(x)}.
\]
Along a path of length $k$, the actual mass of a coordinate is at
least its initial mass times
\[
 Z^{-k}\frac{g_{\rm end}}{g_{\rm start}} A(x)
 \prod_{x_e=0}q_e\prod_{x_e=1}(u_e/u).
\]
To see this, split into maximal constant runs. A low run of length
$s\ge L$ contributes an extra $\theta^{s-L+1}y_{\rm end}\ge
\theta^{s-L}$ by following the virtual mass. A high run pays one
factor $\theta^{-1}$ per all-high window. The remaining state ratios
telescope. Short runs also satisfy the formula with no window factor.

Flipping one zero to one affects at most $L+1$ windows. A window
cannot change directly from all zero to all one. Hence $A$ grows
by at least $uB/\theta^{L+1}\ge1.001$, enough to cover the disappearing
$q_e$, while $u_e/u\ge1$. The bound remains valid on replacing $x$
by any coordinatewise smaller public record with the same edge data.
Also $A(x)A(\bar x)=(uB)^k$. These facts provide the early-stage
score properties used in Section~\ref{price}. Theorem~\ref{th:composition}
applies them to the strict violation at a scalar leaf.

%% file: paper/pricing.tex
\section{Accelerated pricing}\label{s9}
\subsection{Certifying a rejected quote by signed exchanges}\label{part:exchange}
For the long-record ranked oracle let $g$ be the price gradient of
the weighted sum of ordered positive utilities $b_s-y_s$, using
fixed priorities. Ground has value and direction zero. Write
$U=\sum |u_i|$. The eighty interval tests in \texttt{fee.py}
give $-D'\ge0$ and $D(1)>0$, hence $D\ge0$. Individual weights
need not decrease.

\begin{lemma}
Fix a finite trajectory independently of fresh reference draws.
On segment $j$ let the displacement divided by a positive scalar
be $\tilde d_j$, with $\|\tilde d_j-d_j\|_\infty\le e_j$.
Allow common endpoint perturbations independent of the draws.
Retain only exchanges on a prescribed set of active axes for each
segment. Under the true product law the expected retained sum
in $(g_{\rm end}-g_{\rm start})^\top\tilde d_j$ is nonnegative.
\end{lemma}
\begin{proof}
Condition on perturbations and the two draws at a crossing above
ground. If $p$ is the probability of preceding the crossing, the
number preceding among the other draws has law $\mathrm{Bin}(k-2,p)$.
With $i$ preceding, the slope jump is
$(u_{i+1}-u_{i+2})|\Delta\tilde d_j|$, where $\Delta$ subtracts
the two slot coordinates. Its conditional mean is
$-D'(p)|\Delta\tilde d_j|/[k(k-1)]$. Below ground it vanishes.
At a ground crossing condition on one draw. The remaining count
has law $\mathrm{Bin}(k-1,p)$ and the mean jump is
$D(p)|\Delta\tilde d_j|/k$. Activity depends only on the axis
and fixed trajectory, so summation preserves nonnegativity.

To handle ties add small priority offsets to entities and ground,
then smaller independent continuous offsets to draws, constant
along each segment. Finite supports and perturbation grids allow
all strict endpoint orders to be preserved. Nonparallel triple
crossings have probability zero. Reordering identical copies does
not change the gradient since they have identical directions.
\end{proof}

\paragraph{Transfer to fixed representatives.}
Suppose on each axis $\sum_{j\ {\rm active}}|\Delta d_j|\le D_*$
and $\sum_j e_j\le E$. Suppose all keys of that axis on inactive
segments lie in one open bin, called its last bin. Representatives
with any difference in such a bin are exceptional. Otherwise put
\[
 H=\sum_j\mathbb E[(g_{\rm end}-g_{\rm start})^\top d_j]+2UE .
\]
There are no inactive inversions on these rows. Each active pair
inverts at most once per segment with coefficient at most $2U$
in absolute value. Thus both $|H|$ here and the absolute retained
true sum are bounded by $C=2UJ_k(D_*+2E)+2UE$ or any larger cap.
Set $\bar H=C$ on exceptional rows and require $\bar H\ge H$
elsewhere. Charge $2C$ to each last bin. To every open bin $I$
on an axis add
\[
 2U\sum_{j\ {\rm active}}|\Delta d_j|
 \sum_{a\in\{\rm start,end\}}\Pr(K_{ja}\in\overline I)
\]
with $K_{ja}$ the endpoint key. Total fees per axis are at most
$2C+8UD_*$ since each key meets at most two closures.

Outside the last bins the retained true sum equals the full
gradient difference. Replacing directions by $d_j$ costs at most
$2UE$ by the endpoint gradient norm. Sort each endpoint order
into the representative order by adjacent inversions. Only a
comparison with key in its open bin closure can invert, at cost
at most $2U|\Delta d_j|$. Thus the filled score plus fees dominates
the retained sum, including exceptional tuples by the cap.
The representative has the same bins, including singletons,
throughout the attempt. Each auxiliary pair has expected fee
bounded by the expected sum on all true pairs by embedding before
sorting. Taking $Q_e$ to be $J_k$ times that true sum proves
the third inequality of \eqref{eq:fill}. Hence
$B_{\rm fee}=J_k(2C+8UD_*)$ suffices. Choose $A$ and the rounding
mesh to satisfy the second inequality.

\paragraph{Terminal rejection.}
If $-\mathbb E_{P_t}g(y+\vartheta v)^\top v>\beta_{\rm a}$,
take the single segment from $y+hZ$ to $y+\vartheta v$,
$\|Z\|_\infty\le1$, with all axes active, $d=v$ and $E=h/\vartheta$.
If $\|\mathbb E_{P_t,Z}g(y+hZ)\|_1\le\beta_{\rm a}/4$ and
$2UE$ plus upward rounding is at most $\beta_{\rm a}/4$, then
$\mathbb E_{P_t}\bar H\le-\beta_{\rm a}/2$. This proves the
first inequality for $b_0\le\beta_{\rm a}/4$. Earlier stopping
still requires a negative mean on the learner table. The exchange
lemma controls the reference side of this comparison.
\subsection{A checkable stopping rule for the signed search}\label{part:trajectory}
Here is a sufficient transcript test for the earlier stop. It
can be evaluated on the full learner law $P_t$ by direct scans.
Write $\widehat P$ for the law used to run the search, allowing
$\widehat P=P_t$. Use a common perturbation $hZ$ with
$\|Z\|_\infty\le1$, ground fixed. Let $g$ now denote the average
gradient under $\widehat P$ and the perturbation. Use diagonal
$W_{ii}=1/N+U\mathbb E_{\widehat P}\#i$, counting both signs.
Then $\Lambda=\operatorname{tr}W=1+kU$ and
\[
 Q(g)=g^\top W^{-1}g/2,\qquad
 \|g\|_1^2\le2\Lambda Q(g),\qquad Q(g)\le\|g\|_1/2 .
\]
The first inequality is weighted Cauchy--Schwarz and the second
uses $|g_i|\le W_{ii}$. Set $\theta=\beta_{\rm a}^2/(64\Lambda)$,
$b_0=\theta/8$, and $\epsilon=\theta/(128S_0)$ for a step budget
$S_0$. Initialize at $\|g\|_1\le\theta/4$.

\paragraph{Controlling movement by the radius weights.}
Take $L$ the smallest power of two at least $S_0$, $J=\log_2 L$.
Include all representative comparison walls, all bin endpoints
and one permanent zero wall, $M$ in total. A wall is an equation
$x_i-x_j=b$ in oriented prices. Start with unit weights. For
$P\ge1$ and current width $h>0$ put
\[
 z=\min(16L+3,\lceil |x_i-x_j-b|/(Ph)\rceil),\qquad
 a(z,r)=\min(8,(z+2)/r).
\]
Minimize the new weight sum over $r=1,2,4,\ldots,L$, deleting
walls with $z>16r+2$ and multiplying survivors by
$1+a(z,r)/(128(J+1))$. This determination precedes the step.

Indeed, average with probabilities $r/(2L-1)$. In numerator
units the increase per unit weight is at most $(z+2)/128$.
For $z\le18$ this is at most $20/128$. For $18<z\le16L+2$
the deleted radii include a power of two at least $(z-2)/32$,
which pays the increase. Larger $z$ deletes the wall surely.
Thus the minimum multiplies total weight by at most $1+1/L$.
It stays below $eM$. By $\log(1+t)\ge t/2$ on $[0,1]$, each
surviving wall accumulates $\sum a\le A$ up to its last survival,
where $A=256(J+1)(1+\lceil\log_2(2M)\rceil)$.
The zero wall gives $\sum 1/r\le A/2$.

Require every displacement to have maximum norm at most $4R$,
$R=Prh$, and the next width to be at most $rh/(64L)$.
Then $R_{\rm next}\le R/64$. After deletion the distance initially
exceeds $(16r+2)Ph$ at the deletion step (with the ceiling
convention). All later relative movements together cost at most
$8R\cdot64/63$, plus perturbations at most $2h$. This keeps
the comparison strict on the same side forever. Once an axis has
no survivors all its endpoint keys therefore lie in one open bin.
For an axis choose a wall surviving to its last active step.
On two consecutive survivals the normalized displacement $d$
on the first satisfies
\[
 |\Delta d|\le a(z,r)+\min(8,z_{\rm next}/(64L)).
\]
This follows by the triangle inequality through the wall and
$|\Delta d|\le8$. The second term is at most the next $a$.
The final survival costs at most eight, so $D_*=2A+8$ suffices.
Couple the two endpoints of each ordinary step with the same $Z$.
Then $e_j\le2/(Pr_j)$ and $E=A/P$ suffices. Choose
$P\ge1024(1+U)A/\theta$.

\paragraph{The two stopping tests.}
On ordinary steps require the exit residual
$\|d+W^{-1}g^+\|_W^2\le\epsilon$, with $\|x\|_W^2=x^\top Wx$.
For $\Delta g=g^+-g^-$, subtraction of squared residuals gives
\[
 Q(g^+)-Q(g^-)+d^\top\Delta g\le\epsilon/2 .
\]
On a jump immediately following an ordinary step require
$|d_{\rm old}^\top\Delta g|+\|\Delta g\|_{W^{-1}}^2\le\epsilon$.
Expanding $Q$ and using the preceding residual and Young's
inequality gives $Q(g^+)-Q(g^-)\le3\epsilon/2$.
These tests are on the search law alone.

Check $Q\ge\theta$ after every step, including jumps. At the first
crossing sum only ordinary directional differences into $H$, adding
$2UE$ as in the exchange argument. Telescoping over all steps gives
\[
 \mathbb E_{\widehat P}H
 \le\theta/8-\theta+3S_0\epsilon/2+2UA/P<-\theta/2 .
\]
All representatives are protected by walls here, so none is
exceptional. If using a smaller table require
$\mathbb E_{P_t}H-\mathbb E_{\widehat P}H\le\theta/8$.
An upper fill with mean excess at most $\theta/8$ now gives
$\mathbb E_{P_t}\bar H\le-\theta/4=-2b_0$.
If terminal width is reached without crossing, then
$\|g\|_1<\beta_{\rm a}/\sqrt{32}$. A full-table gradient error
at most $\beta_{\rm a}/16$ suffices for the terminal rejection
test above. Take $h\le\beta_{\rm a}\vartheta/[64(1+U)]$.

These estimates certify either exit of a trajectory satisfying
the tests. They do not show that every box produces its exit
residual or that enough jumps pass the test to reach terminal
width within $S_0$. Direct scans remove the table approximation
errors but can charge the entire table at each step.
\subsection{A terminating full-table implementation}\label{part:descent}\label{sec:slow}
For the signed rows there is a way to remove the trajectory
assumptions if we allow a larger operation count. Use the full
auxiliary table and no jumps. We give explicit termination bounds
to distinguish the feedback guarantee from the faster service
requirement. Assume fixed bins with additive representatives,
positive tolerance, nonnegative prefix sums of the rank weights
(as checked by \texttt{fee.py}), and a public bound $B_h$ on
$\lceil\log_2(h_0/h_{\rm end})\rceil$ with
$h_0=1+\max |b_s|$ and
$h_{\rm end}=\beta_{\rm a}\vartheta/[64(1+U)]$.
Use $S_0=\max(1,B_h)$ and take $h^+=rh/(64L)$ at every step.
The number of ordinary steps is at most $S_0$ since width decreases
by at least a factor of 64. The bound concerns the representative
price grid. It must be polynomial in dimension to give a strongly
polynomial count.

\paragraph{A descent inequality on a discrete grid.}
Let $\Phi_h$ be the expectation of the weighted sum of positive
ordered utilities at $x+hZ$, with each distinct entity independently
uniform on $\{0,1/B,\ldots,(B-1)/B\}$ and ground fixed.
Let $F_h$ average the selected gradients, including ties.
These are finite sums, computable by enumerating at most $B^k$
labelings per row. For any center $x$, scale $R>0$, and displacement
$w$ in normalized coordinates, put
$\phi(d)=\Phi_h(x+Rd)/R$ and $G(d)=F_h(x+Rd)$. For
$C_B=4k\sqrt{kU}$ we have
\[
 |\phi(d+w)-\phi(d)-G(d)^\top w|
 \le 4k(R/h)\|w\|_W^2+
          (C_B/B)\|w\|_W .                                  \tag{*}
\]
Indeed along the segment, outside finitely many breaks the slope
is the selected gradient applied to $w$. Persistent ties have
equal slopes. A pair can change order only when its initial
perturbed difference lies in a closed interval of length
$R|\Delta w|$. Conditioning on all but one involved entity
bounds this probability by $R|\Delta w|/h+2/B$, since the
remaining coefficient has magnitude at least one. For identical
names $\Delta w=0$. Each inversion changes the directional slope
by at most $2U|\Delta w|$. Sum over unordered pairs, integrate
over the segment, and use
$\sum_{\rm pairs}|\Delta w|^2\le2k\sum_{\rm slots}|w_s|^2$
and $\sum_{\rm pairs}|\Delta w|\le k\sum_{\rm slots}|w_s|$.
For the linear term one can use
$\mathbb E\sum_{\rm slots}|w_s|\le
\sqrt{k/U}\|w\|_W$ by Cauchy--Schwarz.

\paragraph{Ordinary box.}
Use (*) with width $h^+$, $R=Prh$ and
$J(d)=\phi(d)+\|d\|_W^2/2$. Start at zero. Set
$v=-d-W^{-1}G(d)$ and stop when $\|v\|_W^2\le\epsilon$.
Otherwise replace $d$ by $d+\alpha v$, choosing
\[
 0<\alpha\le1,\qquad
 \alpha(4kR/h^++1/2)\le1/4,\qquad
 C_B/B\le\sqrt\epsilon/4.
\]
Choose the largest dyadic step allowed and a common power-of-two
grid size satisfying this and the initialization condition below.
Every iterate stays in the unit box by convex combination, since
$|G_i|\le W_{ii}$. The linear term of the update is
$-\alpha\|v\|_W^2$. The quadratic and grid errors each cost at
most $\alpha\|v\|_W^2/4$. Thus the decrease exceeds
$\alpha\epsilon/2$. The unregularized potential changes by at
most $U$ from its initial value inside the box, by the gradient
one-norm bound. There are at most $2U/(\alpha\epsilon)$ updates.
The returned point satisfies exactly the ordinary residual test.

\paragraph{Initialization.}
Use (*) with $x=0$, $R=h=h_0$, without the quadratic term.
The potential is nonnegative by summation by parts against the
decreasing positive utilities, and at zero it is at most $2U$.
Set $v=-W^{-1}G(d)$ and iterate as above until
$\|G(d)\|_1\le\theta/4$, replacing $\epsilon$ in the step and
grid conditions by $\theta^2/(16\Lambda)$. Before stopping,
$\|v\|_W^2$ exceeds this value by Cauchy--Schwarz. The same
decrease estimate proves termination without a box constraint.

\begin{theorem}
Under the grid, prefix and common-bin conditions above, the
full-table signed search terminates with an ordinary witness,
a post, or a filled correction satisfying \eqref{eq:fill},
provided the precision of the bins and charge rounding satisfies
Section~\ref{part:exchange} and the product comparison of Section~\ref{part:arities} holds.
\end{theorem}
\begin{proof}
The initialization and every ordinary step terminate by descent.
Apply the threshold test after each step. At a crossing evaluate
$H$ exactly on the full table with $\bar H=H$.
Otherwise terminal width is reached with small gradient. Run the
projected ascent of Section~\ref{part:feedback}. If it gives a witness, test its
actual auxiliary mean and use Section~\ref{part:exchange} on rejection. These
exhaust the possibilities. In the terminal rejection charge use
$D_*\ge2$ and enlarge the common cap if necessary. For fixed
arity all sums are finite. With polynomial $B_h$ and polynomially
many walls, $A,P$ are polylogarithmic for fixed tolerances,
so the fee bound grows only polylogarithmically. The number
of field evaluations is
$O(1+S_0(1+PL)/\epsilon)$ with constants depending on the row.
Each can cost $O(K_{\rm rows}B^k)$, with additional scans for
the fills and wall tests. This count does not give the service
exponents of Section~\ref{s2}.
\end{proof}
\subsection{Aligning comparison walls for a jump}\label{part:alignment}\label{sec:align}
We now accelerate Section~\ref{sec:slow}. Throughout the accelerated
search every game uses one sign within that game. Signs may differ
between games. Thus each comparison is an ordinary difference of
prices, possibly after reversing the axis. The ground coordinate
is fixed at zero. Repeated entities have identical bids and share
one perturbation. These conditions are needed for the jump and
the fast evaluation of the field.

\begin{lemma}\label{lem:align}
Let $d=N+1$, $l\ge\lceil\log_2(2d)\rceil$ an integer. On $d$
vertices take $m$ observations $p_j-p_i\simeq a_e$ of positive
weights summing to at most one, a box $|p_i|\le b_i$ including
$b_0=0$, and tolerances $\tau>0$, $0<\xi<1$. Put
\[
 \lambda_0=\xi/(2^{16}l),\quad H=\lceil\log_2(1/\lambda_0)\rceil,
 \qquad \delta=\xi/(4096lH).
\]
In $\soft(m+d^6 H)$ operations one can either return a point
in the box with errors at most $(3d+1)\tau$ except on weight
at most $\xi$, or certify that every point in the box has error
strictly above $\tau/2$ on weight strictly above $\delta$.
\end{lemma}
\begin{proof}
Orient parallel observations alike and replace them by a weighted
median $m_{ij}$ with combined weight $W_e$. Set $m_{ji}=-m_{ij}$.
If weight above $\xi/2$ differs from its median by more than
$\tau$, report failure. Indeed if more than half a group is within
$\tau/2$ of a proposed difference the median belongs to that interval.
Otherwise at least half the group is bad. Thus failure forces bad
weight above $\xi/4$.

Give both directions of each merged edge length $\lambda_0$.
For arc values $c_{ij}=m_{ij}-\tau$, a conflict is a simple cycle
of positive sum or a simple path from $s$ to $v$ of sum above
$b_s+b_v$. Any box point violates the median tolerance $\tau$
on at least one edge of each conflict by telescoping. At least
half that edge's weight then violates the original tolerance $\tau/2$.

With current lengths $\lambda_e$, use integer lengths
$q_e=\lceil16d\lambda_e\rceil$. For each source compute maximum
arc-value sums to every vertex at each exact integer length
through $8d$, starting at value zero at the source and minus
infinity elsewhere. Append each possible last arc from the
corresponding smaller length. A violating walk yields a conflict
by removing simple cycles, keeping any positive cycle found.
A two-arc reversal has negative sum. Thus the conflict uses each
undirected edge at most once and has length at most $1/2$.

Add $v_*=\min_{e\text{ in conflict}}W_e$ to a running total $V$
initially zero and multiply each conflict length by $1+v_*/W_e$.
Lengths stay at most one, and one doubles on every update.
There are $O(d^2 H)$ updates. On any edge the accumulated charges
are at most $2HW_e$ by $\log(1+x)\ge x/2$ for $0\le x\le1$.
If $V>\xi/(1024l)$, every point has original bad weight at least
$V/(4H)>\delta$. Otherwise continue until there is no short conflict.
Every simple path or cycle of length at most $1/4$ was then
covered by the integer test since its integer length is at most
$4d+d$. Also
\[
 P_\lambda=\sum_e W_e\lambda_e\le\lambda_0+V/2<\xi/(1024l).
\]

For rounding, take a root in the remaining induced graph and
shortest distances $D_i$. For $0<r<1/32$, put $B_r=\{i:D_i\le r\}$
and define volume as $P_\lambda/d$ plus the sum of $W_e\lambda_e$
on internal edges and $W_e(r-D_i)$ on edges leaving from $i$.
If there are no edges return zero on the remaining vertices.
Volume has no downward jumps by the triangle inequality and
its derivative between breakpoints is the cut weight.
Some interval has cut weight at most $64l$ times its final
left-limit volume, since otherwise integrating the logarithmic
derivative gives $2l<\log(d+1)$, a contradiction. Scan sorted
breakpoints and take that interval's ball. Remove it and repeat.
The initial shares sum to at most $P_\lambda$ and each edge is
charged only at its first removal. Total cut weight is at most
$128lP_\lambda$. Discard also internal edges longer than $1/8$,
of weight at most $8P_\lambda$. Together these cost below $\xi/2$.

Each ball has a shortest path tree of diameter below $1/16$.
Integrate the medians along this tree. Each retained chord has
residual at most $d\tau$ by the two orientations of its fundamental
cycle. Tree paths give $|\pi_i-\pi_j|\le b_i+b_j+d\tau$ for the
integrated potentials. Thus the intervals of allowed common shifts
expanded by $d\tau$ at both ends intersect pairwise and hence jointly.
Shift and clip to the original box. The median error is at most
$3d\tau$, proving the desired bound after restoring observations.
Each conflict test costs $O(d^4)$ after sorting and merging once.
The lengths have polynomial height by multiplication of a polynomial
number of fixed weight ratios. They do not enter the returned shifts.
\end{proof}
\subsection{Counting actual steps of the signed search}\label{part:jumps}\label{sec:jumps}
Fix the search law $\widehat P$ for the entire trajectory.
Include its comparison walls, the original bin endpoints and
the additional protection points specified below. In Section~\ref{part:trajectory}
use
\[
 S_0=dl^{12},\quad \gamma=l^{-8},\quad \xi_0=1/(dl^8),
 \qquad \xi=\xi_0/J_k .
\]
Use the smallest admissible integer $P$ and power of two $B$
satisfying the descent requirements below and $4J_k/B\le\xi_0$.
The observation weight of a wall is its game probability per
occurrence divided by $J_k$. Protection walls have zero observation
weight. The radius weights remain separate. All copies of an axis
share the same activity test.

Start with an ordinary step and force one after any jump if still
running. Otherwise choose the radius and delete walls once as in
Section~\ref{part:trajectory}. If the preceding ordinary direction $D$ satisfies
$|\Delta D|>\gamma$ on a currently active axis, perform an ordinary
step. Otherwise test a jump using only surviving observations.
For width $t=h2^{-a}$ start at $a=J+6$ and end at the larger of
this index and the first index reaching terminal width.
For each surviving positive-weight observation $x_j-x_i=b$
submit to Lemma~\ref{lem:align}
\[
 a_e=b-(x_j-x_i),\qquad b_i=4R-32PLt\ (i\ne0),\qquad
 \tau=t/(8dB).
\]
On success take $y=x+(1-t/h)p$. The box radii are at least
$3.5R$ and the actual displacement is at most $4R$.
Except on weight $\xi$, the normalized wall offset changes by
at most $(1/t-1/h)(3d+1)\tau\le1/B$.
If the initial test fails, take an ordinary step with this same
radius. Otherwise take the terminal jump if its test succeeds.
If it fails, bisect between success and failure, keeping opposite
outcomes until adjacent, and execute the successful jump. This
requires no monotonicity of the test. The public polynomial bound
on the log width range permits polylogarithmically many calls
and repeated squaring for the dyadic powers.

\paragraph{Energy at a jump.}
Couple perturbations by identical grid labels. Deleted comparisons
stay strict by Section~\ref{part:trajectory}. On each good observation, conditioning
on the other label leaves at most four grid values per $B$ that
can reverse the order, including ties. Hence expected inversions
per game are at most $J_k\xi+4J_k/B\le2\xi_0$.
Each changes the gradient one-norm by at most $4U$ and its pairing
with $D$ by at most $2U\gamma$. Since $W\ge I/N$, the jump passes
the residual test of Section~\ref{part:trajectory} provided
\[
 4U\gamma\xi_0+64U^2N\xi_0^2\le\epsilon .
\]
In particular no jump term is needed in the correction.

\paragraph{Large movements.}
For any prefix build the nested active graphs in reverse order.
On adding an edge keep it only if its endpoints lack a path of
at most $2a-1$ edges, $a=\lceil\log_2(2d)\rceil$. The final graph
has no cycle of length at most $2a$ by the last insertion on such
a cycle. It has fewer than $4d$ edges, since otherwise peeling
vertices of degree at most three leaves a nonempty graph of
minimum degree four. Breadth-first expansion to depth $a$ there
requires at least $1+4\sum_{i<a}3^i>d$ vertices by the girth bound.
Each forced large movement therefore charges a retained edge
active also on the preceding step with movement above
$\gamma/(2a-1)$. The preceding steps are distinct. There are at
most $4d(2a-1)D_*/\gamma$ such charges.

\paragraph{Failed alignments.}
Each nonterminal test step $s$ supplies a failed width $t_f$,
either $h/(64L)$ or half the successful width $t$. Every later
center lies in the failed box relative to $x_s$. In the first
case motion totals at most $R+4R/63$. In the second it totals
at most $4R-32PLt+4PLt\cdot64/63\le4R-16PLt$.
Also $h_{s+1}\le2Lt_f$. Set
$w=1+\lceil\log_{64}(1024dBPL^2)\rceil$.
If step $s+w$ occurs, each surviving wall after deletion then
has residual at most
\[
 18PLh_{s+w}\le36PL^2t_f/64^{w-1}\le t_f/(16dB).
\]
Thus $x_{s+w}-x_s$ would satisfy every surviving observation
at the failed tolerance $\tau/2$. Weight above $\delta$ must
have been deleted in the intervening steps. Each deleted weight
pays at most $w$ times, so there are at most $w/\delta+w+1$
test steps including the incomplete windows and terminal success.

Choose $l$ by doubling from $a$ until the jump energy inequality and
\[
 1+4d(2a-1)D_*/\gamma+2(w/\delta+w+1)<S_0
\]
hold. With a fixed polynomial upper bound for the wall count,
$A,D_*,P=O(l^2)$ and $w,H=O(l)$ for polynomial grid size in
$d,l$. The left sides are respectively $O(1/(dl^{16}))$ and
$O(dl^{11})$. Hence $l=O(\log(2d))$ suffices with row-dependent
constants. One may overestimate $M$ in $A$ using the original
table size and the prescribed protection point count.
No prefix can reach $S_0$ steps. Every ordinary box terminates
by Section~\ref{sec:slow}, so the search reaches a stopping test.
\subsection{Total gradient evaluations}\label{part:amortized}\label{sec:totalfield}
Use the descent of Section~\ref{sec:slow} on the search law.
In ordinary boxes $R/h^+=64PL$. Take the largest dyadic
$\alpha\le1$ satisfying its step bound and additionally require
$2C_B^2/B^2\le\epsilon/32$ on the common label grid.
For any prefix of $T$ updates in one box let $D=d_T$,
$t_i=(1-\alpha)^i$, $w_i=v_i-t_iD$ and put
\[
 a_D=2U\,\mathbb E_{\widehat P}
            \sum_{\text{active pairs in the game}}|\Delta D|.
\]
Inside the doubled unit box
$|(G(z)-G(0))^\top D|\le a_D$ by adjacent inversions.
Indeed a wall deleted on this step is farther than $16R$ from
the center before perturbation. For earlier deletions the bound
$8R_{\rm del}\cdot64/63$ still covers the preceding moves and a
last doubled box, since $2R$ is within the allowed $4R$.
With the endpoint $D$ of each completed box, the fixed search
law gives $\sum a_D\le2UJ_kD_*$ by the per-axis movement bound.

Use the analysis potential
\[
 E_i=\phi(d_i)+t_iG(0)^\top D+
                    \tfrac12\|d_i+t_iD\|_W^2 .
\]
The shifted argument advances by $\alpha w_i$ and
$G(d_i)+W(d_i+t_iD)=-Ww_i$. Split the actual step into
$\alpha w_i$ and $\alpha t_iD$. The intermediate point is
$d_{i+1}-\alpha t_iD$ in the doubled box. Use (*) on the first
part and integrate the bound $a_D$ on the second. The linear
term of the second cancels the change in $t_iG(0)^\top D$
up to $\alpha t_i a_D$. Thus
\[
 E_{i+1}-E_i\le
 -\tfrac34\alpha\|w_i\|_W^2+
 \alpha(C_B/B)\|w_i\|_W+\alpha t_i a_D
 \le-\tfrac\alpha2\|w_i\|_W^2+\alpha\epsilon/32+\alpha t_i a_D .
\]
Integrating on $[0,D]$ gives
$E_0-E_T\le a_D+\Lambda t_T$ since the final squared norm
is at least the initial one. Therefore
\[
 \tfrac\alpha2\sum_{i<T}\|w_i\|_W^2
 \le 2a_D+\Lambda t_T+\alpha T\epsilon/32 .
\]
For $i\ge m=\lceil1/\alpha\rceil\lceil\log_2(8\Lambda/\epsilon)\rceil$
each update has $\|w_i\|_W^2\ge\|v_i\|_W^2/2-t_i^2\Lambda
\ge\epsilon/4$. Substitution for $T\ge m$ gives
$T\le 2m+2/\alpha+32a_D/(\alpha\epsilon)$, also valid for
shorter prefixes. Since $\alpha^{-1}=\soft(N)$ and
$\epsilon^{-1}=\soft(N)$, summing and including each final
test gives $\soft(N^2)$ field evaluations.

\paragraph{Exact evaluation without enumerating the grid.}
For one game condition on the grid index of a distinct entity.
The count of indices of any other entity preceding it is a
clipped affine integer function of the chosen index. Indeed the
index coefficient is one up to sign, and priority determines
whether to include equality. Locate the constant number of
breaks and the first count on each piece by binary searches
in $[0,B]$. On positive-utility pieces, multiply the factors
$(B-c)+c z^r$ for the other entities, where $c$ is their count
and $r$ their multiplicity. The coefficient of $z^j$ counts
labelings with $j$ positions ahead. Weight it by the sum of
the next rank weights over all copies of the chosen entity and
apply the price sign. Ground wins zero ties. Sum over each integer
piece using fixed-degree power sums, obtainable by telescoping
successive powers, and divide by $B$ to the number of distinct
entities. This gives the expected gradient in polylogarithmic
work per game. The denominator divides $B^k$ times a fixed rank
denominator. The iteration uses fixed $W$, dyadic steps and a
fixed search law. After clearing their common denominators each
update adds at most polynomially many bits. The returned jump
shifts use only sums of tree labels and box limits, followed by
clipping and dyadic scaling, so a common denominator can be
carried through all centers without repeated squaring of the
previous denominator.
\subsection{One table for all winner switches}\label{part:selection}\label{sec:selection}
Here $\soft$ suppresses polylogarithms in $N$, and $k\ge7$ is
fixed. There are $\soft(N^k)$ rows with a probability law $P_t$.
For any nonempty subset $I$ of positions let $w_I$ be its
winner against ground. Binomial inversion gives
\[
 u_j=\sum_{r=1}^k \binom{k-j}{r-1}c_r,\qquad
 g_b(x)=-s\sum_{I\ne\varnothing} c_{|I|}e_{i_{w_I(x)}},
 \qquad C_u=1+\sum_I|c_{|I|}|,
\]
where $s$ is the row sign and $e_0=0$. Indeed the winner at
positive rank $j$ can be joined only by lower ranks. Define
$K=2J_k C_u$. We will use a tolerance $\lambda$ with
$\lambda^{-1}$ polylogarithmic.

\begin{lemma}\label{lem:switch}
One can construct a probability law $\widehat P$ on
$\soft(N^{k-2})$ original rows in $\soft(N^k)$ indexed scalar
operations with the following property. For each $I$ and ordered
pair of different winning positions $a,b$ including ground, group
by sign and the names at these positions. Writing $\nu=P_t-\widehat P$,
\[
 \sum_{\eta}\sup_{x,y}
 |\nu\{\eta,\ w_I(x)=a,\ w_I(y)=b\}|\le\lambda .
\]
The analogous single real winner estimate holds as well.
\end{lemma}
\begin{proof}
Fix the event type. There are $c=1,2$ real centers. Split all
remaining positions into two parts of sizes $a',b'$ differing
by at most one, each at least two, including unused positions.
Each required comparison is between a center (possibly ground)
and an outside name, or between centers or ground. For every
comparison, within group $\eta$ and conditional on the outside
name if present, sort the row bid differences and bin them into
singletons and consecutive intervals. Each nonsingleton has
conditional mass at most $\zeta=\lambda/(32k)$ by separating
atoms above $\zeta$ and greedily packing the rest. The number
of bins is $O(1/\zeta)$ since consecutive light bins in a run
have combined mass above $\zeta$. Keep priority fixed.

A side label consists of its names and their comparison bin
indices. Put center-only tests on the left. For fixed prices
the indicator that all comparisons certainly pass factors over
the two labels, as does the indicator that each can pass
separately. These lower and upper indicators sandwich the true
event. A single comparison is uncertain only in one nonsingleton
bin. Thus their mean gap in each group is at most
$2k\zeta P_t(\eta)$, regardless of dependence. For zero-weight
rows use extra bins in gaps or extend bin boundaries, always
keeping heavy singletons separate. This preserves the mass bound.

We detail the simultaneous selection to account for decreasing
tolerance. This uses the trace argument of \cite{hm} with an
indexed coloring. Round to $L_o=\soft(N^k)$ equal occurrences
with total absolute error at most $\lambda/16$, by taking
$L_o\ge16\,\#\mathrm{rows}/\lambda$ and at least $N^k$,
rounding counts down and distributing the remainder.
Each occurrence gives an edge in each of a constant number $m$
of event families. Within a group batch each side in sets of
$D=N^2$ vertices. Each pair of batches forms a block. There
are $\soft(N^{k-4})$ blocks since each side has at most
$\soft(N^{a'})$ or $\soft(N^{b'})$ labels per group.
Split blocks into chunks of at most $D^2$ edges. Duplicate
vertices across chunks and split each vertex into copies of
degree at most $D$ by consecutive incidence lists. This adds at
most $2D$ copies per chunk. The total vertex count is
$p=\soft(N^{k-2})$.

Use $H$ colors, the smallest power of two at least $4mD$.
Process occurrences in order. At the $2m$ endpoints the total
number of previously used incidences is at most $2mD$.
Bisect the color range, keeping a half with average combined
count below one. Sparse binary trees of counts at the endpoints
support this in $O(m\log H)$ per occurrence. The final color is
unused at every endpoint. Thus each color is a matching in
every family.

Let $B_c$ be its symmetric adjacency matrix, in direct sum over
families and blocks, and $\bar B=H^{-1}\sum B_c$.
Then $X_c=B_c-\bar B$ has norm at most two and mean zero.
Let $q=\lceil\log_2(2p)\rceil$. Starting with $P=0$, add a
color increment minimizing $\operatorname{tr}(P^{2q-1}X_c)$.
After $T$ additions $\|P\|_2\le 8q\sqrt T$. To see this, for
$F(z)=\operatorname{tr}(P+zX_c)^{2q}$ we have $F'(0)\le0$.
In an eigenbasis of $P+zX_c$,
\[
 F''=2q\sum_{ij}(X_c)_{ij}^2
 \sum_{r=0}^{2q-2}\lambda_i^r\lambda_j^{2q-2-r}
 \le 8q(2q-1)p^{1/q}F^{1-1/q}.
\]
The inner sum is nonnegative as a divided difference of the odd
power. Bound each absolute monomial by weighted arithmetic and
geometric means, use squared row norms at most four and then
the power mean inequality. Convexity bounds $F$ on $[0,1]$
by its larger endpoint. If $F(1)>F(0)$, Taylor's formula gives
$F(1)-F(0)\le16q^2 F(1)^{1-1/q}$.
Thus $F(1)^{1/q}-F(0)^{1/q}\le16q^2$ by factoring the powers.
Summation proves the stated bound.

Give each occurrence of a chosen color weight $H/(TL_o)$
per selection. For arbitrary left and right functions bounded
by one, the bilinear error against the rounded law is at most
$8pqH/(L_o\sqrt T)$ by the spectral bound. Choose
$T=\lceil(256pqH/(L_o\lambda))^2\rceil$, polylogarithmic.
Testing constants and normalizing adds at most $\lambda/32$
more error. Together with initial rounding this gives at most
$\lambda/8$. There are at most $Tp$ selected occurrences.
The functions may vary by group. For each group choose prices
approaching its supremum and use the upper or lower indicator
according to the sign of the discrepancy, multiplying the left
function by that sign. The sandwich costs at most $2k\zeta$
in total under the original law. This proves the claim without
a union bound over trajectories.

Each trace step forms block powers after clearing the denominator
$H$. Entries have polylogarithmic bit length since $q=O(\log p)$
and $T$ is polylogarithmic. The packed product in Section~\ref{cost:winner}
costs $\soft(D^2)$ per block. Scan all occurrences once to sum
the corresponding entries by color, omitting the common mean
term. This costs $\soft(N^k)$ in all.
\end{proof}
\subsection{Computing the filled scores within budget}\label{part:fill}\label{sec:fastfill}
Set $D_*=2A+8$, $E=A/P$, $C=2UJ_k(D_*+2E)+2UE$ as in
Section~\ref{part:exchange} and $C_1=KD_*+2UE$. Take $\lambda>0$ with
\[
 KD_*\lambda\le\theta/64,\qquad kC_u\lambda\le\beta_{\rm a}/16.
\]
Use Lemma~\ref{lem:switch} once per auxiliary round, before
running the search. For each physical axis bin the full law's
wall occurrences conditionally so that open gaps between
protection points have mass at most
$\rho=\theta/[64J_k(C+C_1)]$. Include singleton points for
heavy values and protect finite bin boundaries. These points
and the original comparison endpoints enter the radius table,
along with the selected games' walls. Their count is
$\soft(N^2+N^{k-2})$. Constants can be fixed without using the
unknown trajectory. For example bound the number of distinct
protection points by twice the number of original wall occurrences
plus all original bin endpoints, then compute $A$ and the
tolerances. Select protection points from observed values by
taking the first value taking cumulative open mass above $\rho$
as a singleton and restarting after it.

\paragraph{Comparing the two laws.}
For each axis take the closed hull of all its perturbed keys on
ordinary endpoints after the axis becomes inactive, ignoring
an empty hull. No protected point is in it by the deletion
estimate. Call a row exceptional if one of its differences is
in the corresponding hull. There are no exceptional selected
rows. The full probability of exceptions is at most $J_k\rho$
by summing occurrence masses. Hull extremes require only the
extreme labels of two entities.

Expand the difference of gradients in $H$ into winner switches.
A switch $a\to b$ for subset $I$ on ordinary step $j$ contributes
\[
 -s c_{|I|}(d_{j,i_b}-d_{j,i_a})
 {\bf1}_{w_I(x_j+h_j Z)=a,\ w_I(x'_j+h'_j Z)=b}.
\]
Keep only switches on active axes and the safety constant $2UE$,
calling the result after averaging $H^{\rm tr}$. Its absolute
value is at most $C_1$ by summing the axis budgets for the at
most $2J_k$ ordered pairs per subset. Outside exceptions it is
exactly $H$, since an inactive comparison cannot reverse.
In each group of Lemma~\ref{lem:switch} the coefficient and
activity are fixed at each step. Take the supremum for that
group before summing over steps and averaging labels. Thus
\[
 |(\mathbb E_{P_t}-\mathbb E_{\widehat P})H^{\rm tr}|
 \le KD_*\lambda,\qquad
 \|\mathbb E_{P_t}g_h-\mathbb E_{\widehat P}g_h\|_1
 \le k C_u\lambda ,
\]
where $g_h$ denotes a row's averaged terminal gradient.
These estimates hold on the actual adaptive trajectory.
Set $H^+=C$ on exceptions and $H^+=H$ elsewhere. At an energy
crossing its learner mean is at most
$-\theta/2+KD_*\lambda+J_k\rho(C+C_1)$.
For true draws with a difference in an original last bin,
the $2C$ fee of Section~\ref{part:exchange} still covers any loss since
$|H^+|\le C$. Otherwise representative and truth are outside
the hulls by common bin membership. This uses the adjacent
exchange proof on the true law. No positivity of a truncated
subset expansion on that law is needed.

\paragraph{A one-sided evaluation on all rows.}
Use the comparison labels of Lemma~\ref{lem:switch}, refining
them if necessary to make
$2k\zeta KD_*\le\theta/64$. The labels may be constructed anew
under $P_t$. Replace the grid for this computation alone by a
power of two $B_1$ with $16k KD_*/B_1\le\theta/128$,
requiring $B\ge B_1$. Couple by rounding down the same continuous
labels. For any comparison between distinct entities a change
requires the continuous difference to lie within $2/B_1$ of a
cutoff in label units. Conditioning on the other label costs
at most $4/B_1$. Identical entities keep their order.
There are at most $2k$ comparisons in a switch test. Summing
absolute coefficients gives row error at most $\theta/128$.
Add this allowance to the result.

For each fixed coarse labeling use the upper indicator of the
selection proof for a positive coefficient and the lower indicator
for a negative coefficient. This increases every row's score.
The full mean increase is at most $2k\zeta KD_*$ by conditioning
within each group before summing absolute movements. For this
argument labelings can first be fixed on all entities. For
computation, split by the equality pattern of names and average
only over at most $B_1^k$ labelings of the distinct entities in
the game. Conditional comparison bins may include this pattern
in the group throughout. Round each signed coefficient up to a
common dyadic mesh at most $\theta/(128 S_0 2^k\,2J_k)$.
The total rounding error is at most $\theta/128$ per row.
Finally round the sum upward by at most $\theta/128$, clip at
$C$ from above, and assign exceptions exactly $C$. Consequently
$\bar H\ge H^+$ and
\[
 \mathbb E_{P_t}\bar H
 \le-\theta/2+2\theta/64+2\theta/128+\theta/64
               +2\theta/128<-\theta/4 .
\]
Here the grid allowance is paid twice, once for the possible
error and once for the added constant. This proves the required
mean even for $b_0=\theta/8$.

\paragraph{Batch evaluation.}
For a group, labeling and switch type, take the left indicator
times the scaled integer coefficient as a matrix indexed by
left label and time, and the right indicator as a matrix indexed
by time and right label. Their product gives all sums. For $m$
left labels, $n$ right labels and $T$ times, use the packed
formula of Section~\ref{cost:winner} with exponents $i,mj$ and offset $TU_0^2$
for integer entry bound $U_0$. Input packing, multiplication
and decoding cost $\soft(mT+nT+mn)$ since each digit has
polylogarithmic length. The packed scalar itself has polynomial
height. Group labels by sorting and look up the entry for each
original row. With $c$ real centers the total exponent is
\[
 c+\max\{a'+1,b'+1,a'+b'\}=k .
\]
The hull, wall and original fee computations scan at most
$\soft(N^2)$ axes per step apart from sorting the original rows.
An endpoint bin probability uses counts of one uniform label
or of differences of two labels, obtainable by binary search
and arithmetic progression sums. Terminal rejection requires
only one full scan by Section~\ref{sec:totalfield}.

\begin{theorem}\label{thm:fast}
For fixed $7\le k\le24$, under the same-sign, common-bin,
grid and weight conditions of Section~\ref{part:exchange} through Section~\ref{part:alignment}, the auxiliary
signed search on any correlated table of $\soft(N^k)$ rows
implements the feedback alternatives of Section~\ref{sec:slow}
in $\soft(N^k)$ indexed scalar operations per auxiliary round.
Here the initial comparison endpoints per axis are polylogarithmic
and the log width range has a public polynomial bound.
\end{theorem}
\begin{proof}
Selection and filling cost $\soft(N^k)$. The fixed table of
$\soft(N^{k-2})$ rows is evaluated $\soft(N^2)$ times.
There are $\soft(N)$ steps, each costing
$\soft(N^{k-2}+N^6)$ for radii, alignment and jump tests.
The resulting exponent $\max(k-1,7)$ fits even at $k=7$.
Section~\ref{part:trajectory} applies to the selected law. At a crossing the filled
mean and the true exchange comparison give \eqref{eq:fill}
with the specified fee precision. Otherwise the terminal gradient
error gives the rejection test, and acceptance is checked against
the full table. Rebuilding the selected law leaves the original
menu and the comparator of Section~\ref{part:feedback} fixed. For six true draws
and one pivot, $\soft(N^7)$ initial records with the grouping
property of Section~\ref{cost:defer} give $\soft(N^6)$ keys per ascent step,
so the $O(N)$ steps also fit. With the stated polylogarithmic
precision and fixed row constants the correction and witness
counts add only polylogarithms.
\end{proof}
The next subsection adapts the comparison to compressed endpoints.
Whether the retained history supplies the required input tables
is a separate issue.
\subsection{Compressed comparisons for deterministic witnesses}\label{part:compact}
We give an alternative representation with few long coordinates.
Section~\ref{app:events} uses only its deterministic case at S5.
In the indexed implementation all signed rows can retain full bins.

Use the additive menu of Section~\ref{part:witness} on the original bins, folding
identical entities before enumeration. Include all its rows,
without requiring their differences to belong to the original
bins of a particular tuple. Apply selection, protection and
alignment to the actual differences of these rows. None of those
operations used common-bin membership. We replace its use in the
reference calculation as follows.

\paragraph{One anchor per trajectory.}
Use the last center $x_*$ as anchor. For each ordinary endpoint
$x$ of width $h$, every perturbed comparison key $a$ satisfies
\[
 |a-(x_{*,i}-x_{*,j})|\le(1+8PL\cdot64/63)h\le16PLh .
\]
Indeed subsequent radii start at most at $PLh$ and decrease by
a factor of at least 64. For terminal rejection take the smoothed
center and the deterministic endpoint as two separate anchors.
For an ordinary witness take its exact price as anchor.

Let $M_b$ bound the number of original finite endpoints per axis.
Put $\eta_0=\theta/128$. Choose a polylogarithmic integer $H_s$
large enough that $16UJ_k D_* M_b/H_s\le\eta_0$ and increase
$B$ to at least $H_s$ before testing the step bound. A perturbed
key within $h/H_s$ of an endpoint is bad. For distinct entities
the bad probability is at most $4M_b/H_s$ by conditioning on
one label. Deterministic keys are always good. Identical entities
need no stored test. All keys after axis deactivation are good
and in the same open bin by the strict separation at deletion.

\paragraph{Representing inner intervals.}
Let $G$ be the original grid denominator. Set
$X_0=(\lfloor Gx_{*,i}\rfloor-\lfloor Gx_{*,j}\rfloor)/G$
in the orientation of the comparison. At a finite bin endpoint
$E_0$ round the signed integer $n=G(E_0-X_0)$ toward the bin
interior to a multiple of
$2^{\max(0,\lfloor\log_2|n|\rfloor-b)}$, leaving zero unchanged.
Take $2^b\ge 256(k+1)(1+16PLH_s)$. Store the signed mantissa
and exponent. The resulting displacement of the endpoint is at
most $|E_0-a|/[32(k+1)]$ for every good key $a$ in the bin.
Indeed it vanishes for small integers. Otherwise
\[
 |n|\le G(1+16PLH_s)|E_0-a|+1
\]
by the anchor bound and goodness, and the rounding changes $n$
by at most $2^{-b}|n|$. The same estimate holds for deterministic
keys with their own anchor. Use the resulting open interval
inside the bin, keeping infinite ends infinite. An empty interval
charges nothing. A good key strictly inside the bin remains inside
the rounded interval.

For all good comparisons in the entire attempt use this rounded
interval as the charge set. For an uncharged strict lower test
$z>a$ with $z<u$ in the notation of Section~\ref{part:witness}, one has
$u-z\le(u-a)/[32(k+1)]$, hence
$u-z\le(z-a)/(32(k+1)-1)$. Equality and singleton tests are
unchanged. Thus the shortest path insertion proof of Section~\ref{part:witness}
still works with a path of at most $k$ edges. It yields one
representative per true tuple for all good comparisons, including
all rounds and both exits. This is an existence statement after
the sequence is known. The menu itself precedes the sequence.

\paragraph{Charging the discrepancy.}
Charge the last-bin fee only on its rounded interval.
If unpaid, every inactive comparison agrees at every scored
endpoint, so the true and representative orders have no inactive
inversions. If paid, $2C$ suffices. A representative exception
is covered directly by $C$. For active axes charge the original
endpoint fees only on their rounded intervals. Good uncharged
comparisons agree. At a bad key use the full inversion bound
$2U|\Delta d_j|$. Summing over both endpoints, pairs and steps
gives at most $16UJ_kD_*M_b/H_s$ for every tuple in expectation.
Add $\eta_0$ after clipping to every filled score. The displayed
mean estimate in Section~\ref{sec:fastfill} still lies below
$-\theta/4$ after this addition. Terminal rejection has the
same allowance since $\theta/128\le\beta_{\rm a}/128$ and the
field error and width terms sum to at most
$\beta_{\rm a}/\sqrt{32}+\beta_{\rm a}/16+\beta_{\rm a}/32$
before rounding. Use upward rounding at most $\eta_0$ there.
The ordinary witness uses exact gains after the binned ascent
and charges only the inner intervals. These are subsets of the
original bins, so Section~\ref{part:feedback} bounds the current penalty and
the same comparator bounds the reference mean. Exact comparisons
for a deterministic price on the true grid require only the
integer anchor parts and the sign of the fractional difference.

Thus the pricing guarantee of Theorem~\ref{thm:fast} extends to
this menu with $\soft(N)$ long and $\soft(N^2)$ short fields per
event, counting a constant number of anchors. Endpoint roles,
equality flags and the order of the two fractional parts are
stored per axis. With $\soft(N^4)$ integer bits per grid coordinate
one can extract the integer parts and rounded endpoints even by
$\soft(N^4)$ comparisons per axis, within $\soft(N^7)$.
The charge values use the upward mesh of Section~\ref{part:feedback}. The
movement and fee bounds are polylogarithmic, so these values
need only polylogarithmic bits. This count excludes reconstructing
the input history and retaining the output events.

\paragraph{Closing the precision choices.}
For a trial value of $l$ use an upper bound for $\log_2(2M)$
of the form $c_k l$. Then $D_*=O_k(c_k l^2)$ and the fee bound
$B_{\rm fee}=J_k(2C+8UD_*)$ is of the same order, increasing
$C$ if necessary for the terminal segment. For $q=6$ put
$J_q=q(q+1)/2$ and let $C_{\rm ord}$ be the ordinary penalty
coefficient in Section~\ref{part:feedback}. It suffices to enforce
\[
 A_{\rm bins}=J_q(\xi_{\rm pool}+1/K_{\rm cdf})
 \le\min\left\{\frac{\tau}{2\chi(2S+C_{\rm ord})},
        \frac{b_0}{8\chi(1+B_{\rm fee})}\right\},
 \qquad h_{\rm fee}\le\frac{b_0}{8\chi J_q}.
\]
Here $\tau$ is the witness margin, $1/(2K_{\rm cdf})$ includes
quantization error, and $h_{\rm fee}$ is the final upward mesh
on each true pair charge. Use half the allowed bin error for
each summand. Thus $\chi\mathbb E_p Q_e\le b_0/4$ and the
ordinary loss is at most $\tau$. Separating heavy atoms requires
only $O(1/\xi_{\rm pool})$ bins per axis. With fixed arity the
resulting menu size is at most $N^k$ times a fixed polynomial
in $c_k,l$. All additional protection walls can be taken from
the full table. Hence a sufficiently large constant $c_k$ works,
since the logarithm of that polynomial grows only logarithmically
in $c_k,l$. Check the bound on counts before running the search.
The grid requirements on $B$ are now polynomial in $d,l$, as
used in Section~\ref{sec:jumps}.

\paragraph{Contribution to the schedule.}
For each signed row in the table of Appendix~\ref{data} the service exponent
is $P_i=k$. The four contributions from selection, field evaluation,
alignment and filling have exponents
\[
 (k-4)+4,\qquad (k-2)+2,\qquad
 1+\max(k-2,6),\qquad
 c+\max(a'+1,b'+1,a'+b').
\]
Each is at most $k$. At $k=7$ alignment uses the entire allowance.
With the input and publication conditions of Section~\ref{part:feedback}, the
correction count is polylogarithmic. Multiplying by the trial
and probe counts therefore gives exponent $4+X_i+k=28.70257370$
before the separate $2\nu$ reserve. No polynomial slack is
available here for an extra scan per time step.
\subsection{The two final auxiliary laws}\label{part:smallpricing}\label{sec:small}
The S7 stage has five true positions. Its six-position auxiliary
score has weights
\[
 (1200,-220,30,10,2,1)/1000 .
\]
It is a signed score, so selecting a single winner would not
establish its comparison. The true weights in order are
$(142811660,-60844623,23305096,-6330874,1058741)/10^8$ and
$\psi=\psi'=0.03901$. For S5 use the four weights
$(1228697,-290416,68635,-6916)/10^6$ and
$\psi=\psi'=0.02455$. Its auxiliary score is $1.00238$ times
the winner among five draws against ground. The argument of
Section~\ref{part:arities} uses $q$ in place of six, including in the activation
probability. For S7 the sixteen-interval comparison has fee
requirement at most $9069410323177/314572800000000$.
For S5 the 4096-interval requirement is below $0.024287$.
For S7 the four-interval derivative test gives
$-D'\ge297/12800$ and $D(1)=3/500$.

\paragraph{A faster alignment bound for S7.}
At $k=6$ the all-source conflict search of Section~\ref{part:alignment} would
exceed the budget. Instead grow the balls of that proof at
the beginning of each length iteration. Check only the tree
paths and fundamental cycles used by rounding. On a ball with
tree potentials $\pi$ take vertices attaining the maximum left
and minimum right endpoints of $[-b_i-\pi_i,b_i-\pi_i]$.
If the first exceeds the second by more than $d\tau$, the tree
path from the first vertex to the second violates the path
test, since it contains fewer than $d$ edges. Otherwise their
midpoint gives clipping error at most $d\tau/2$. Check also
every internal edge of length at most $1/8$. A median residual
above $d\tau$ in absolute value gives a conflicting cycle
consisting of the chord and its tree path in the violating
orientation. These conflicts have length below $1/4$.
On any conflict apply the same weight update and restart with
all vertices and edges. Only the final successful iteration
discards cut edges or long chords. Every update still costs at
most $v_*/4$ in weighted length and doubles some edge. Thus
the packing, failure certificate and final rounding estimates
of Section~\ref{part:alignment} hold without detecting other conflicts.

For each root settle vertices in distance order, processing
ties together. Check the volume inequality at the left limit
of the next distance or $1/32$, whichever comes first.
Stop immediately on obtaining a qualifying ball. Discard
tentative distances outside it. A dense scan of vertices and
edges per settled vertex suffices for the distance updates,
cut, volume and tests. Each successful ball removes its settled
vertices, so at most $d$ vertices are settled in the entire
iteration. Recovering the first conflicting path also fits
$O(d^3)$ work. This gives $\soft(m+d^5H)$ for alignment.

For $k=6$ both label sides in Section~\ref{part:selection} still have at least
two free positions. Field work is $\soft(N^4N^2)$, alignment
costs $\soft(N^5N)$, and the packed fill costs $\soft(N^6)$.
Five true positions plus one pivot allow $\soft(N^6)$ initial
records and $\soft(N^5)$ ascent keys under the same grouping
hypothesis. The exchange proof conditions on four other draws
for two real crossings and five for ground. The fee and precision
arguments use $J_q=15$ and $J_k=21$. For S5 apply
Theorem~\ref{thm:winner} with tolerance $\beta_{\rm a}/1.00238$
and this multiplier included in the auxiliary score bound.
Only the ordinary witness is needed there. For S7 keep full
comparison bins as in Section~\ref{app:events}. For S5 use the
compact menu of Section~\ref{part:compact} with a separate witness anchor.
The $\soft(N^4)$ extraction cost per coordinate totals
$\soft(N^5)$, and, given these integer parts, the relative
offsets have to be rounded on each axis only for the witness
that is retained. For a deterministic key one may use Section~\ref{part:compact} directly with distances between the key and original endpoints.
The next paragraph makes explicit the required cost per axis.

For an endpoint $E$ and deterministic anchor $X_0$, the integer
$n=G(E-X_0)$ of Section~\ref{part:compact} is obtained from the given grid
values and extracted parts. Find the exponent of $|n|$ by binary
search among the polynomially many bit positions, using repeated
squaring to form each test power. With the exponent known,
the rounded mantissa has $O(\log N)$ bits and is found by
bounded binary search and a sign test. Handle zero directly.
Thus Section~\ref{part:compact} also works in $\soft(1)$ additional work per
axis for S5. These are costs for pricing and writing a single
event with its input table available.
\subsection{A winner oracle for correlated tables}\label{cost:winner}
\begin{theorem}\label{thm:winner}
Fix $k=5$ or $6$ and a constant rational tolerance $\delta>0$.
Consider $O(N^k)$ games with arbitrary joint weights summing to
one, each with $k$ signed names and ground. A name $s$ has bid
$b_s$, utility $b_s-y_s$ and $y_{-s}=-y_s$, with ground fixed
at zero. In $\soft(N^k)$ indexed arithmetic operations one can
choose $y$ so that for every antisymmetric $v$ of norm at most
one in the maximum norm, every $a>0$ and every selection of winners
at $y+av$,
\[
 \mathbb E v_{\rm winner}\le\delta .
\]
All intermediate heights are polynomial for rational input of
polynomial height.
\end{theorem}
\begin{proof}
Assume $\delta<1$, reducing it if necessary. Set
$\epsilon=\delta/(16(k+1)^2)$. For each ordered pair of positions
and names, partition the bid differences into ordered bins of
conditional weight at most $\epsilon$, except for singleton values.
Isolate heavy atoms and greedily pack consecutive remaining atoms,
closing a bin before overflow. Consecutive light bins between
heavy atoms have combined mass above $\epsilon$, giving a constant
number of bins. Ignore zero weight games. Use strict comparisons
for a guaranteed winner, declaring an exact tie according to fixed
priority if ties are to be resolved that way. For now fix priority.
For each position $i$ let $A_i$ indicate that all its comparisons
win throughout their respective bins. The score
\[
 W=-1+\sum_i(1+v_{s_i})A_i
\]
lies between $-1$ and the selected score. A priority winner can
fail its guarantee only in a bin straddling a comparison cutoff.
There is at most one such bin per conditional group, hence expected
loss at most $2k(k+1)\epsilon$. To cover arbitrary ties simultaneously,
use priority by decreasing $v_{s_i}$, breaking residual ties by
position. This priority is constant within each group for fixed $v$
and dominates all selections.

Each summand factors over two vertex sets. Fix the central position
and group by its name. Split the remaining real positions as evenly
as possible, placing the comparison with ground on the left for a
real center. A vertex lists the names on its side and their bin
indices against the center. Its function tests these comparisons,
including the factor $1+v_{s_i}$ on the left. Each side has at least
two free names. Group each side into batches of $N^2$ vertices.
Pairing batches within each center name gives $O(N^{k-4})$ blocks
in total per position, also when the center is ground.

Round the game law to $L=cN^k$ equal occurrences by rounding down
and distributing the remainder to distinct games. Take the integer
$c$ large enough for total absolute error at most $\delta/8$.
Each occurrence supplies an edge in every position family.
Within each block split into chunks of at most $N^4$ edges,
then clone vertices in groups of at most $N^2$ incident edges.
Use fresh vertices per chunk. This gives $O(N^{k-4})$ blocks
of order $O(N^2)$, maximum degree $N^2$, and $p=O(N^{k-2})$
vertices, so $pN^2=O(L)$. Apply the simultaneous selection lemma
of \cite{hm} (\texttt{pricing.tex}, label \texttt{pc:select})
with error $\delta/[8(k+1)]$ per family. Its uniform bilinear
bound applies since cloned functions are bounded by two and one.
Round the resulting $O(p\log^2(2p))$ weights to equal copies as
above with absolute error sum at most $\delta/8$ using
$\soft(N^{k-2})$ copies. The original expected winner score is
therefore at most the new expected priority score plus
$2k(k+1)\epsilon+3\delta/8$. Only the original law needs a
straddling-bin bound.

For clarity, the selection lemma charges near-linear work in
occurrences plus a polylogarithmic number of matrix products
and quadratic work per block. In its proof powers are computed
after clearing a common denominator, with polylogarithmic bit
length. For integer matrices of order $s$ bounded by $U$ let
$T=sU^2$ and choose a power of two $Z>2T$. With zero-based indices
form by Horner evaluation
\[
 \sum_t\left(\sum_i A_{it}Z^i\right)
 \left(\sum_j B_{tj}Z^{sj}\right)+T\sum_{h<s^2}Z^h .
\]
The digit at $i+sj$ is $(AB)_{ij}+T$. Read digits from the top
by binary search in $[0,2T]$ and subtraction. This costs
$\soft(s^2)$ scalar operations with polynomial bit length and
gives the claimed selection cost in this model.

\paragraph{Balancing the equal copies.}
Give each copy a left choice $u=s$ maximizing $b_s-P_s$ and a
right choice $u=-s$ maximizing $b_s+P_{-s}$ on unrestricted node
potentials $P$, including ground. Maintain equal left and right
counts at each node. Start empty at zero potentials. Insert both
maximizers, say at $a',b'$. A left reassignment $u$ to $w$ supplies
an arc $u\to w$ with length $b_{\rm old}-b_{\rm new}+P_w-P_u$.
A right reassignment supplies the reverse arc with the corresponding
reversed potential difference. Lengths are nonnegative by optimality.
There is a path from $a'$ to $b'$ through ground using the inserted
choices, omitting any zero-length stay. Compute distances from $a'$
truncated at the distance to $b'$, including unreachable nodes at
that cap. Set $P_u\gets P_u-d_u+d_0$. The triangle inequalities
preserve nonnegative lengths and a simple shortest path becomes
tight. Reassign along it. Each left choice has a unique old tail
and each right choice a unique old head, so none moves twice.
Tightness preserves optimality and the path restores balance.
For equal endpoints no move is required.

Store an indexed heap per ordered node pair keyed by bid loss.
All arcs in it have the same potential shift. Dense Dijkstra
and updating the constantly many alternatives of each moved choice
cost $\soft(N^2)$ per insertion. All potentials have a common
denominator dividing the product of input bid denominators.
Each update increases the maximum absolute size plus one by at
most a factor $O(N)$ after including the largest bid in this bound.

The sum of the two maxima over copies is minimized at the balanced
potentials since the chosen affine terms sum to a constant.
Reflection $P_u\mapsto-P_{-u}$ preserves the objective, hence by
convexity the antisymmetric average $y$ minimizes it too. There
it equals twice the sum $F(y)$ of ordinary winning utilities.
Evaluating winners at $y+av$ back at $y$ gives
$F(y)\le F(y+av)\le F(y)-a\sum v_{\rm winner}$.
Thus the equal-copy mean is nonpositive for every tie selection.
The preceding error bound proves the result.
\end{proof}
This theorem concerns a single winning position. A signed sum of
several ranks does not generally have this convex objective.

%% file: paper/histories.tex
\section{Maintaining price histories}\label{s10}
\input{paper/transfer.tex}
\subsection{A marked six-draw comparison}\label{hist:mark}
Fix a transition of Section~\ref{sec:transition}. Let $m$ denote
the actual mass multiplier for one draw and $m_0$ the baseline
multiplier, equal to $b$ on a high draw and $l$ otherwise. A mark
denotes a high draw. The update ensures equal mean one and
\[
 ub/\theta\le m\le b\quad\text{on high draws},\qquad
 l\le m\le H_0l\quad\text{on low draws}.
\]
Use six conditionally independent draws. Let $T_j$ be the positive
nondecreasing mark multipliers and put
\[
 c_j=1+(1-T_j/T_{j+1})(H_0-1)\quad(0\le j\le4),\quad
 c_5=H_0,\quad c_6=1 .
\]
The tests in \texttt{audit.py} and \texttt{reserve.py} give
$c_0\le\cdots\le c_5$ and $(T_j/T_{j+1})ub/\theta\ge H_0$
for $0\le j\le4$. For total mark count $K$ and any $t\ge0$,
\[
 \mathbb E\left(\frac{\prod m}{T_K}-t\right)_+
 \le\mathbb E\left(c_K^{6-K}\frac{\prod m_0}{T_K}-t\right)_+ .
\]
\begin{proof}
Replace one factor at a time, accumulating $c_K$ for each replaced
low draw. Condition on the other five draws with $j$ marks and
$s$ already replaced low draws. For $j=5$ the comparison follows
pointwise from the multiplier bounds. Otherwise divide by the
common positive prefactor for a low draw. A high draw now carries
the additional coefficient
$A=(T_j/T_{j+1})(c_{j+1}/c_j)^s$. The comparison replaces the
low value $m$ by $c_j l$ and the high value $Am$ by $Ab$.
All the high values are at least $H_0\ge H_0l$.

For a threshold up to $c_j l$ the difference between the old and
new expected positive parts is nondecreasing, since all new
values exceed the threshold up to that endpoint. At $c_j l$ the
low excess satisfies
\[
 (m-c_j l)_+\le \frac{H_0-c_j}{H_0-1}(m-l)
               =\frac{T_j}{T_{j+1}}(m-l)
\]
by the chord on $[l,H_0l]$. Its expectation on low draws is at
most the expected high saving $A(b-m)$ on high draws by equality
of the means. From $c_j l$ to $Ab$ the old positive part is convex
in the threshold and the new one affine. At $Ab$ both vanish,
so the inequality holds throughout and beyond. Iterating proves
the claim. The comparison changes the positive-part estimate only.
The actual mark weights used by the algorithm stay unchanged.
\end{proof}

\subsection{Changing from nominal to executed returns}\label{hist:exec}
For one descriptor on a finite refined space, write $N_u$ for its
nominal measure at node $u$. Let $T_{up}$ be a positive transport
for physical probe $p$, including the rank integration, and assume
$T_{up}N_{\rm child}\le N_u$ for every allowed probe. Set
$V_u^{(0)}=N_u$ and recursively
\[
 V_u^{(j+1)}=\bigvee_p T_{up} V_{\rm child}^{(j)},
\]
where the maximum is pointwise on common atoms and boundary values
are held fixed. By positivity $V^{(1)}\le V^{(0)}$, and induction
gives $V^{(j+1)}\le V^{(j)}$. Thus for any fixed truncation depth
$j$ one has $T_{up}V_{\rm child}^{(j)}\le V_u^{(j)}$. A different
depth on each node is allowed when the child depth is at least
the parent depth minus one. The maximum must be taken before
projecting to a coarser space. Positive projection preserves each
of the resulting dominations.

If a child log return $f$ pulled back to the common space is bounded
below by $-L$, domination applies to $f+L$. Consequently
\[
 \int f\,dV_u\ge\int f\,d(T_{up}V_{\rm child})-L\|V_u\| .
\]
The same argument after capping requires transport of the cap
itself. It does not follow from a comparison of total masses.
\subsection{One pivot and coincident descriptors}\label{hist:birth}
We specialize the transport in \cite{hm} to a fixed activation
and a single possible pivot birth. Keep the birth level (or absence),
copy index and ordered slot names in the atom. Store marks as
deterministic functions of these data and the fixed history, or
split the mass among their possible values by a probability kernel.
This last convention requires that later merges sum the portions
of a split atom. For an activation of arity $q_c$ the number of
unmarked names per level and copy is at most $(2N)^{q_c+1}$.

Suppose a rank subprobability has density bounded by $F$, and
at an edge of arity $v\ge q_c$ with parent and child states $i,j$
the child slot law is bounded coordinatewise by $b\mu$ for parent
law $\mu$, with
\[
 b=\beta g_j/g_i,\qquad
 \lambda\le(\rho/\beta)b^{-v},\qquad \beta\ge1.
\]
Here $\lambda$ is the return coefficient and $1\le g_i\le G$.
Assume the names persist except at birth. For $k$ persistent draws,
a product envelope at the child transfers with coefficient at most
$(\rho/\beta)b^{k-v}$ relative to the parent product.
Indeed bound the $k$ factors separately before rank integration.
At birth a specified new name $s$ is selected on ranks of length
$\mu_s$, so its integral is bounded by $F\mu_s$. Use $k$ equal
to the number of other draws and multiply the coefficient by $F$.
This argument also covers a rank partition into multiple pieces
naming the same slot, since their lengths add.

For an absolute bound per named atom discard the rank restriction
and use $\rho\beta^{-v-1}(g_i/g_j)^v$ on every edge, including
birth. This uses a unique preimage of the named persistent tuple
at each rank for a given birth level. If several child states are
selected on disjoint rank sets, bound the integrand by the maximum
over compatible paths before integration. Simultaneous additive
copies must retain their copy indices. Starting with bounded local
product coefficients and atom caps, both bounds telescope on each
stretch with fixed row and draw count. For fixed many rows, bounded
copy counts and depth $d$ the resulting mass is bounded by
\[
 C(1+d)\min\left\{
 \prod_e\rho_e\beta_e^{q_c-v_e},\
 (2N)^{q_c+1}\prod_e\rho_e\beta_e^{-v_e-1}
 \right\}.
\]
Indeed $k\le q_c+1$, birth splits at most one stretch, and $C$
absorbs bounded scale ratios, birth density and boundary factors.
Only the number of possible birth levels grows with depth.

On projection to stored records assign each record the sum of
its preimage caps. For a positive transport $T$, child mass $V$
and cap $K$, $T(V\wedge K)\le TV\wedge TK$ pointwise. Apply this
before projection, then sum both inequalities over each fiber.
This permits arbitrary collisions without granting a fresh cap
per occurrence. It requires tracking the split through the next
transport or proving that the transport factors through projection.
In particular the argument alone gives no envelope for a mark
change that replicates the entire mass into several copies.
\subsection{Registration and quantiles}
\label{sec:index}
We charge each addressed access to a scalar and all operations on
the $O(\log N)$ address bits. The next construction avoids taking
the floor of a long rational independently in every direction.

\subsection{Registration}\label{cost:reg}
Let $k_0$ be the required original quantile count, $k=2k_0$ and
$S$ the smallest power of two at least $4k$. For each retained
signed coordinate write
\[
 x=S Q+r+f,\qquad Q\in\mathbb Z,\quad 0\le r<S,\quad
 r\in\mathbb Z,\quad 0\le f<1 .
\]
For $|x|<2^b$, a ladder of powers of two and comparisons computes
$Q$ in $O(b)$ operations, starting at $-2^b$ and accepting successive
increments in decreasing order whenever the candidate times $S$
does not exceed $x$. The remaining integer $r$ takes $O(\log S)$
comparisons. For $b=\soft(N^4)$ and $\soft(N)$ retained coordinates,
registration costs $\soft(N^5)$. Trial points that are never retained
are excluded from this count.

A signed sum of a bounded number of coordinates with bounded
integer coefficients uses only a bounded carry from its fractional
parts. Each integer residue is obtained by reducing a short sum
modulo $S$. A correction $\pm m2^a$ with $32\le m<64$ and integer
$a$ has zero residue for $a\ge\log_2 S$, short integer part for
$0\le a<\log_2 S$, and magnitude below 64 otherwise. This handles
both strict and weak integer cuts. It assumes the correction is
already specified by mantissa and exponent.

\subsection{Clipping before quantization}\label{cost:clip}
Let $c_0\le\cdots\le c_M$ be sorted integer cuts, including the
walls. Assign mass one to each gap, uniformly over the integers
in $(c_{i-1},c_i]$ for a positive gap and as an atom at $c_i$
otherwise. Let $F$ be cumulative mass. For a fresh cell $(L,R]$
of mass $m=F(R)-F(L)>0$ use the targets
$t_a=F(L)+(a+1/2)m/k$, $0\le a<k$. Find $i=\lceil t_a\rceil$
by binary search on $[1,M]$. Return $c_i$ for an atom.
Otherwise put $x=\max(L,c_{i-1})$, $y=\min(R,c_i)$ and
\[
 u=\frac{(t_a-i+1)(c_i-c_{i-1})-(x-c_{i-1})}{y-x},
 \quad j=\lceil Su\rceil,\qquad z=x+\lceil j(y-x)/S\rceil .
\]
Because $F(L)<t_a<F(R)$ the clipped segment is nonempty and
$0<u\le1$. With $d=r_y-r_x$, the computation becomes
\[
 z=x+j(y-x-d)/S+\lceil jd/S\rceil .
\]
The first division is exact and the only ceiling lies in $[-S,S]$.
The sample is temporary. It never supplies an endpoint for a
later sample, so its own residue is unnecessary.

\begin{lemma}
For every integer prefix the empirical frequency differs from its
conditional probability by at most $1/(2k)+1/S\le1/(2k_0)$.
\end{lemma}
\begin{proof}
On a nonempty gap the returned sample is the exact discrete inverse
at a target displaced upwards by
$(j/S-u)(y-x)/(c_i-c_{i-1})$. The last ratio is the mass of the
intersection, at most $m$. Thus normalized targets move by at most
$1/S$. Atoms incur no shift. For a prefix of probability $p$ the
empirical count lies between the numbers of original midpoint
targets at most $p-1/S$ and at most $p$. The midpoint frequency
differs from the length of either clipped prefix by at most $1/(2k)$.
This proves the claim even at repeated cuts.
\end{proof}

\subsection{Retention and aggregate charges}\label{cost:agg}
Let $h$ be the minimum decay slope among the first eighteen stages
and $h_7,h_5$ the final two slopes. The checker verifies
$0<h_5<h_7<h<1$. For arities at most six in the prefix, five
in S7 and four in S5, respectively, Section~\ref{sec:history} gives
the following upper bounds on $L_*$:
\[
 \frac{11}{h},\qquad 1+\frac{10-h_7}{h},\qquad
 2+\frac{9-h_7-h_5}{h}.
\]
Indeed each final stage has width one. Replacing earlier slopes by
$h$ and extending a partial terminal stage to full width can only
decrease the accumulated decay for a fixed distance. All three
bounds are below $12.264$, so an additional exponent $10^{-7}$
still permits $\mu=8.265$. In particular a class born in either
terminal stage cannot survive to the root under the stated cap,
since the preceding width is already greater than 13.

A sorted batch supports a rank count by binary search. For selection
in a union of a polylogarithmic number of sorted batches, use the
weighted median of their middle keys, weighted by current lengths.
Break ties by distinct indices. Counting the keys below the pivot
determines the surviving side. At least a quarter of all keys are
discarded unless the pivot is returned, since at least half the
weight has middle key on the discarded side including the pivot.
Thus selection costs polylogarithmically many indexed operations.
A binary merge creates at most one new copy of a record per level,
so total merge work is linear up to logarithms in the number of
generated entries. This bounds queries and merges separately from
the cost of producing the entries.

For stage $i$ with $\soft(N^{X_i})$ probes per trial and service
cost $\soft(N^{P_i+2\nu})$ per probe, summing over $\soft(N^4)$
attempts gives $\soft(N^t)$ since $4+X_i+P_i+2\nu=t$.
The fixed number of stages changes only the constant. The service
bound must cover true and auxiliary price computation as well as
the indexed work proved here. Counting $N^5$ possible auxiliary
tuples does not by itself prove an $N^5$ service bound.
\subsection{Deferring the registration of tentative prices}\label{cost:defer}
Consider the four-draw stage. Assume each attempt fixes its bins
before the ascent and the pre-ascent list has $\soft(N^5)$ entries.
Each entry specifies four signed coordinates, a pivot, a bounded
mark type and a comparison bin for each ordered pair including
ground. For each pivot separately, pull the thresholds back using
its historical price and compute the exact mass of each resulting
piece. Only after this operation drop the pivot from the grouping
key. The original entry remains available for the final update.

Write $K(e)$ for the remaining key and $w_e$ for the mass. For a
binned ascent oracle whose score $F_{K(e)}(y,v)$ is determined by
that key and the query, form $W_K=\sum_{e:K(e)=K}w_e$. The equality
\[
 \sum_e w_e F_{K(e)}(y,v)=\sum_K W_K F_K(y,v)
\]
holds simultaneously for all queries and for each component of any
key-dependent selected slope. The ambiguity test uses membership
of the query in a stored bin. It needs no integer part of the query.
The number of keys is $\soft(N^4)$ since the number of pairs is
constant and the menu per pair is polylogarithmic. Sorting once
costs $\soft(N^5)$. At most $O(N)$ adaptive steps on this table
cost $\soft(N^5)$, including sparse slope aggregation by coordinate.
The tentative iterates need no registration. After selecting a
witness, register its coordinates once and scan the original list
to compute the actual comparisons and penalties. This gives
$\soft(N^5)$ per round and hence the same bound for logarithmically
many rounds. It would fail if a query changed the bins before the
ascent finished or if an exact historical comparison were required
at every tentative iterate.
\subsection{Changing the encoding at a rejected request}\label{app:carry}
We apply the proof of Carrying progress to the next stage of
\cite{hm}, \texttt{lp\_search.tex}, to a sequence of multi-event
probes. Here an epoch is a stage in that lemma. A change of depth
range inside a trial never changes the encoding.

\subsubsection{What has to persist}
Use the full Cartesian expert set in Definitions
\texttt{ex:descriptor} and \texttt{ex:true} of \cite{hm}.
For actual arity $q\in\{4,5,6\}$ there are $\binom{q+1}2\le21$
independently guessed integer axes in $I=[-4R,4R]\cap\mathbb Z$.
The larger tuples of the auxiliary search are temporary. A true
expert has $z_{il}=z_i-z_l$, with $z_0=0$ and $z_i=A_{s_i}$
or $A_{s_i}-A_{\hat s}$ according as the threshold is zero or
has pivot $\hat s$. In particular, a nonground axis cancels the
pivot and every axis is one of the projections in
Theorem~\ref{th:labels}, including the identically zero difference.
The historical price is part of an event, never part of an axis
guess. Root descriptors retain their names and any fixed copy
indices. A pivot born at a deeper level is identified by its
level and slot, independently of the prices at that level.

For each recorded comparison pull its threshold back to the integer
axis, including the historical price and any offset used by a mark.
Store the cuts immediately after $\lceil x\rceil-1$ and $\lfloor
x\rfloor$ for every finite endpoint $x$, omitting cuts outside the
interior of $I$. These two cuts distinguish less, equal and greater,
also for integral endpoints. Hence flags for open and closed ends,
ties, mark tests and the set of possible orders are constant on each
gap. For an ambiguous widened event allow the public minimum factor,
using the original factor if all required signs are determined.
Assume every realized event is a function of these comparisons and
fixed transcript data. This includes a list of corrections followed
by a posting, provided each correction has its own recorded tests.
Once the transcript is fixed, products, constant discounts and
nonnegative affine exits preserve constancy on products of final gaps.
This is a pointwise statement about the return multiplier. The
starting prior need not be constant there.

For each direction take initial centers $Z=\{-4R,4R\}$, and set
\[
 r_Z(y)=1+\min_{u\in Z}|y-u|,\quad
 w_Z(y)=2^{-\lfloor\log_2 r_Z(y)\rfloor},\qquad
 \pi_Z(y)=w_Z(y)/\sum_{x\in I}w_Z(x).
\]
Use the product of these priors per descriptor at epoch entry.
The static prior cuts affect pricing only. A nearest center has
at most $2^{k+1}$ integers at distances $2^k\le r_Z<2^{k+1}$.
Consequently, writing $B_R=1+\lfloor\log_2(8R+1)\rfloor$,
\[
 (2|Z|B_R r_Z(y))^{-1}\le\pi_Z(y)\le2/r_Z(y).
\]
At epoch exit use the final recorded cuts $K$ of completed trials,
including any incomplete group. Set
$Z'=\{-4R,4R\}\cup\Psi_j(Z\cup K)$, where $\Psi_j$ is the map
of Moving an integer comparison in \cite{hm}. Only one image per
old center or cut is needed. The number of centers per direction
is at most $2J+\sum_j|K_j|$ through $J$ epochs. The static prior
can be formed by sorting the nearest-center midpoints and dyadic
distances and summing lengths times dyadic values. This uses
$O(|Z|B_R)$ cuts. Its normalization has polynomial bit length for
polynomially many centers.

\begin{lemma}\label{lem:carry}
Suppose the total number of recorded cuts is polynomial, the expert
set is as above, returns are positive and constant on products of
final gaps, and the total exit weight in each class is polynomial.
For each fixed supported circuit $S$ there is one choice of demands
per epoch consistent with every completed trial there such that on
every supported retained descriptor
\[
 \log W^{\rm out}_j-\log W^{\rm in}_{j+1}\le O(D_*).
\]
The statement includes epochs with no votes.
\end{lemma}
\begin{proof}
For an axis projection $p$ let $\Delta_p$ be the width of
$p(\mathcal Q_j)$. For each of the polynomially many pairs $(p,u)$
of positive width and a center or recorded cut in its direction,
avoid the strip $|p(x)-u|<\Delta_p/(4h_0 M)$, where $M$ is the
number of pairs and $h_0$ is the affine dimension. A uniform point
in $\mathcal Q_j$ has projected density at most $h_0/\Delta_p$.
Indeed cones from a maximal section to both extremes give a volume
lower bound of its area times the width divided by $h_0$, in
orthonormal coordinates along the projection. The coordinate scale
cancels in the density. Thus all strips together have probability
at most $1/2$. If $M=0$ take any point. Floor the chosen point to
$A$, giving consistent demands with
$\Delta_p\le N^{O(1)}(1+|p(A)-u|)$ for all relevant pairs.

Write $y=p(A)$ and $y'=p(A')$ for the next choice. If the gap
containing $y$ has $g$ integers, put $s=\min(g,r_Z(y))$.
A nearest center or the right cut of the gap has
$1+|y-u|\le s$, using the right wall center for a final gap.
The cited map gives
\[
 r_{Z'}(y')\le 1+|y'-\Psi_j(u)|
 \le 2^{O(D_*)}(1+|y-u|+\Delta_p)\le 2^{O(D_*)}s .
\]
Thus $\pi_{Z'}(y')\ge2^{-O(D_*)}/s$. Take $s$ consecutive
integers in the old gap including $y$. On them $r_Z$ at most
doubles and $\pi_Z$ is at least $\pi_Z(y)/4$. Multiply these sets
over the axes. Their combined exit weight is at least
$W^{\rm out}_j\prod_i(s_i/4)$, since their return is identical.
The class bound and the product lower bound on the new prior
give the assertion. Restricting the expert pool to additive guesses
would invalidate this product argument.
\end{proof}

\subsubsection{Application to the majority test}
Suppose a measure on supported retained descriptors is fixed by
$S$ and the schedule alone and has bounded total mass. Assume the
within-trial integrated score against this measure is at least $c$
on failure and at least $-a$ always, $c>a\ge0$. A wrong sign vote
implies failure since $A_s\ge1$ on the true side, with a zero
coordinate counted as a negative vote. The lower score bound of
Section~\ref{sec:majority} therefore follows if the trial merges
cost at most $\delta T$ in aggregate and group discounts use
Section~\ref{sec:history} with polynomial $\Gamma$. Indeed each
group costs at most the reference mass times $\log\Gamma$ per class.
There are $O(1+\mathcal D)$ classes and at most $J+T/L_b$ groups
per class, giving $H=O(\log^2(2N))$. An interruption restores the
last committed trial before closing the current group. Its discount
depends only on the public envelope, so the prefix estimate in
Section~\ref{sec:history} applies. If widening only decreases returns,
the same block estimate gives the polynomial class bound by induction
from the number of descriptors.

For the upper bound integrate Lemma~\ref{lem:carry} against that same
measure. The initial product prior costs $O(\log R)$ per descriptor
in negative log weight, and final log weight is at most $O(\log N)$.
Thus one can take $U=O(\mathfrak b+\log(2N))$ and $V=O(D_*)$ in
Lemma~\ref{lem:majority}. The demands may change because the measure
on names does not. In particular no common demand across encodings
is required. Lemma~\ref{lem:join} constructs the single bounded
measure for the specified recursion.

\paragraph{Heights of stored products.}
For a fixed expert expand the recorded return as an expression tree
with each realized factor used once, counting repeated occurrences
separately. If the factor heights in bits are $b_e$, then the
height of the product is at most $\sum_e b_e+O(1)$ by using the
product denominator. An exit $x\mapsto a+bx$ adds at most the
heights of its coefficients plus a constant, by putting the two
summands over a common denominator. Thus a polynomial number of
polynomial-height recorded factors, discounts and exits gives
polynomial height, also after replay from the stored events.
Replaying replaces the old expression. It never multiplies the old
return by its own replay. Section~\ref{app:events} bounds the
heights of the factors produced by the adaptive learner.
\subsection{The six-draw history expenses at 79 states}\label{app:expenses}
Here we derive the inputs of the expense calculation for the
first thirteen rows. The derivation is for a fixed physical tree
and the following conditional rank laws. At a probe in state $i$
use a subprobability on the bands of Section~\ref{sec:transition}
with density bounded by $f_{ij}=UF_{ij}/g_i$, $U=78$ and
$0<F_{ij}\le1$ from \texttt{nova.row}. Marks record strict highs
at the preceding step. The only new name is the slot at the
rank of a pivot birth. On a tie assign consecutive intervals in
a fixed slot order. Each slot receives its own mass in interval
length, even though the entire threshold tie stays low.
A retained pivot persists. The six ordered draws, including
repetitions, have product law before division by the mark
multiplier. All statements below are uniform in earlier choices
of the subprobabilities. They also apply to fewer than $r$ probes
by inserting zero transports.

\subsubsection{Domination before the cap}
Let $x=\rho/\beta$, $b=\beta g_j/g_i$ and $\lambda=x/b^6$.
Write
\[
 o=\max_{i,j,k}\frac{M_j}{T_k b^{6-k}},\qquad
 o'=\max_{i,j,k}\frac{F_{ij} M_j}{T_k b^{6-k}},
 \quad 0\le k\le6.
\]
At offset zero use the local law $M_i/T_k$ times the six draws.
At a positive offset retain separate components by pivot status,
birth level and class. For an inherited threshold at offset
$l+1$ use coefficient $x^{l+1}o$ on the six draws. For a pivot
born after $d$ preceding edges and followed by $l$ more edges,
at offset $l+1+d$, use coefficient
\[
 x^{l+1}\frac{U}{g_i}\rho^d
 \begin{cases}o'& l=0,\\o& l>0\end{cases}
\]
on seven draws. A pointwise improvement for these seven draws
is given below. For the first pullback the high multipliers are
at most $b$ and low multipliers at most one. With $k$ marks
the density is bounded by $xM_j/(T_k b^{6-k})$. A birth at
that edge also contributes $UF_{ij}/g_i$ by integrating the
pivot interval. On later pullbacks six persistent names cost
at most $\lambda b^6=x$, and a birth from the inherited component
costs at most $xU/g_i$. A future pivot incurs the seventh factor
$b$ and $xb/g_j=\rho/g_i$. This proves the asserted bounds.

For a slot with current capped high streak $s\in[0,L]$ set
$D_m(s)=\theta^{-(m-L+s)_+}$. With multiplier $m_e$ and updated
streak $s'$,
\[
 (m_e/b)D_{m-1}(s')\le D_m(s),\qquad m\ge1 .
\]
On a high step the two exponents agree before saturation, and
at saturation the extra $1/\theta$ pays the difference. On a low
step $s'=0$, $m_e\le1$, and the difference is at most $L+1$,
covered by $b\ge\beta/Z\ge\theta^{L+1}$. Multiply the future
coefficient by $\prod_{a=1}^7D_d(s_a)$, even on repeated names.
The inequality proves domination recursively before taking maxima.
At entry all streaks reset to zero. With $A_*=\theta^7$ and
$o'\le o\le72$ the sum of the entry masses is at most
\[
 \mathcal M=M_0+\frac{72x}{1-x}
 \left[1+U\left(\sum_{j=0}^{L-1}\rho^j+
                   \frac{\rho^L}{1-\rho/A_*}\right)\right]
\]
since $g_0=1$. This nominal measure at entry depends on the incoming
law and public parameters alone. In particular the first run with
uniform law on $S$ has demand-independent within-run coefficients.

At each node use the actual local law, and for each deep component
take the pointwise maximum over probes of the integrals of the
child's executed component times $\lambda$. Induct from the bottom.
The preceding bounds dominate the maximum, which in turn dominates
each individual integral. Mark information is evaluated on the
actual history. At a fixed rank it gives one outcome per ordered
tuple. A forgotten mark is summed out, never replicated. The birth
intervals partition the rank line. These facts justify the
single-birth hypotheses of Section~\ref{sec:history} for this law.
With bounded measurable kernels this construction uses only finite
maxima and bounded integrals. Capping by the transported named caps
of Section~\ref{sec:history} preserves domination. On any projection
sum the preimage caps as there. Upper bounds on mass can be computed
before capping.

\subsubsection{A budget for selections of the largest densities}
Divide the executed density by its undamped nominal coefficient.
The result $Y$ relative to the parent product law is in $[0,1]$.
Define
\[
 C_Y(t)=\sup\{\mathbb E[JY]:0\le J\le1,\ \mathbb E J\le t\}.
\]
A projection cannot increase this bound since a test after projection
pulls back to an admissible test. We store global upper lines on
$[0,1]$. For any $v\ge0$ a valid one is $vt+\mathbb E(Y-v)_+$.
For maxima of $r$ densities bound the positive part of their maximum
by the sum of the positive parts.

\paragraph{First pullback.}
On an edge write $a$ for the high mass and $D_k=c_k^{6-k}$ for
the multipliers of Section~\ref{sec:history}, with $D_6=1$.
That comparison bounds the expected positive part by
\[
 \sum_{k=0}^6\binom6k\left[
 \frac{\gamma D_k}{T_k}a^k(1/b-a)^{6-k}
       -v a^k(1-a)^{6-k}\right]_+ .
\]
For inheritance take $\gamma=M_j/o$ and integrate against
$f_{ij}\,dw$. Jensen applies to the subprobability by adding zero.
For birth take $\gamma=F_{ij}M_j/o'$ and integrate against $dw$,
since the pivot slot under the parent law is the image of uniform
rank. Conditional averaging on the slot can only reduce the positive
part. Sum over bands and multiply by the probe cap. Replacing every
$D_k$ by one and multiplying the resulting total mass bound once
by $\sigma\ge\max_k D_k$ is also valid by applying the preceding
argument to the density divided by $\sigma$. The unmodified
$T_k$ define $o,o'$ and the score in either computation.

To integrate uniformly over $a\le w$, partition $[0,w_{\min}]$
and the rank band $(w_{\min},w_{\max}]$ separately. In a piece
$[l,h]$ write $a=(1-z)l+zh$. For each of six positions independently
choose the right endpoint with probability $z$. For $d=1,1/b$
the coefficients of $\prod_i(d-a_i+a_i X)$ average to the respective
binomial terms above. Convexity permits taking positive parts
before averaging. Replace the value at $j$ right endpoints by
the running maximum over earlier pieces and counts up to $j$ in
the current piece. This nondecreasing sequence, averaged against
the binomial count at the rank $w$ in its piece, bounds every
$a\le w$. Integration gives each count exactly one seventh of
the piece width. Earlier pieces below the band affect only the
running maximum. These are the operations in \texttt{strict\_profile}.

\paragraph{Further pullbacks.}
For $a'=6$ or $7$ let $X$ be the product of the actual slot
multipliers divided individually by $b$. On a rank piece ending
at $h$, each multiplier lies between $(1-bh)/(1-h)$ and $b$
and has mean one. Split each draw independently between these
endpoints preserving its conditional mean. The probability of the
upper endpoint is $h$. Write $B_h$ for the largest-mass curve of
the resulting normalized product. It is obtained by taking the
binomial atoms in descending order of the number of upper endpoints.
For any parent test $J$ of mass $t$, $\mathbb E[JX]\le B_h(t)$
by lifting $J$ unchanged to the split draws. Changing first to the
actual child product distribution gives
\[
 \mathbb E[J k X Y]\le k b^{-a'} C_Y(b^{a'}B_h(t)),
\]
with $k=1$ for persistent draws and $k=F_{ij}$ at birth.
Indeed the child test has mass $b^{a'}\mathbb E[JX]$.
This proof allows arbitrary correlation of $Y$ with the slots.

For persistent draws assign each atom of a test to the first
maximizing probe. If its part has mass $t_p$, the preceding bound
applies with $t=t_p$ at every rank of that probe. On the enlarged
domain $u\in[0,r]$ upper bound
$r k b^{-a'} C_Y(b^{a'}B_h(u/r))$ on each rank piece.
Maximize the sum with capacities $f_{ij}$ times piece width and
total at most one, then use a nondecreasing concave majorant $H$.
The sum over probes is bounded by
$\sum_p H(rt_p)/r\le H(\sum_p t_p)$.
At birth the parent test depends on the pivot. Pull it back to
uniform rank as well. Its conditional mass can now vary with rank.
Use the displayed bound at each rank for the six other draws,
and allow the slope segments of each piece to be filled independently
in descending order with capacities $r$ times piece width times
segment length. The budgets of the maximizing probe parts still
sum to at most $t$. No additional density factor is charged at birth.

\paragraph{Rounding proof for \texttt{envelopes.py}.}
In \texttt{branch} choose any segment of the concave binomial
curve and any child upper line $st+c$. Their extensions give the
upper line $k s r' B_h(u/r')+r' k c/b^{a'}$ with $B_h$ replaced
by that segment and $r'=r$ or one. The argument of the actual
child curve is at most one since $B_h(1)=b^{-a'}$. Therefore
a larger argument in the affine bound is harmless. The first
interval uses the bound $u$ directly. In \texttt{transfer} each
shared endpoint takes the larger adjacent bound. On a fixed
interval every feasible allocation is bounded by an affine function,
so the chord between endpoint maxima bounds the whole interval.
This justifies \texttt{fill} followed by the upper concave hull.
For \texttt{convolve} the sorted segments give a concave function.
Use the extension of a supporting segment at the right endpoint,
even when a breakpoint lies inside the interval. Taking a minimum
of valid lines or retaining just one of them in \texttt{intersect}
is safe. Fixed-point operations use unit $2^{-100}$. Probabilities
in the subtracted term are rounded down. Positive terms, line
coefficients, widths and capacities are rounded up. Grid points
and choices among globally valid lines need no one-sided rounding.

\subsubsection{Offsets and the two truncation depths}
For $l\ge3$ start with the bound one and perform three inheritance
pullbacks for the inherited component, or two followed by birth
for the pivot component. This applies to every longer suffix since
its normalized density is at most one. For future pivots start
again from one and iterate the seven-draw estimate, taking the
minimum with the previous bound at every step. Induction bounds
all components with at least that many preceding edges.
The first few iterations may use a finer grid, since only the
validity of their upper lines matters. Grouping $l\ge3$ and
$d>D_0$ in \texttt{bound} uses respectively the geometric weights
$(1-x)x^{l-3}$ and $(1-\rho)\rho^{d-D_0-1}$. Expanding these weights
recovers the individual coefficients above. Offsets 1 through 48
are kept separate and the rest are summed in bucket 49.

Let $\rho_0=.94$. At offset $k\le48$ a table computed at $\rho_0$
scales by $(\rho/\rho_0)^k$ because $k=l+1+d$ and the normalized
bounds do not involve $\rho$. For $k\ge19$ another estimate uses
$D_0=9$ or $12$. The inherited part and the terms $d\le D_0$ cost
at most
\[
 72x^{k-D_0}\left(1+\frac{U}{g_i}\sum_{j=0}^{D_0}\rho^j\right).
\]
For $d>D_0$ apply the streak bound only below the first $D_0$
pullbacks. The normalized starting density for those pullbacks
is at most $A_*^{-(d-D_0-L)_+}$. Factor this number out before
applying the universal seven-draw bound $Y_i$ at depth $D_0$.
The undamped infinite coefficient divided by $\rho^k$ is
\[
 C_i=Y_i\frac{U}{g_i\beta}
           \left(o'+\frac{o}{\beta-1}\right).
\]
The corresponding undamped table at offset 48 includes the terms
$0\le l\le46-D_0$ with this same universal bound. They contribute
at least $\rho_0^{48}(1-\beta^{D_0-46})C_i$. This extraction uses
only the universal part of that table, so even the unmarked
table requires no $\sigma$ here.

Weight $l=0$ by $o'$ and $l\ge1$ by $o\beta^{-l}$.
With $m=(k-1-D_0-L)_+$ the weighted average of
$A_*^{-(m-l)_+}$ on the infinite series is
\[
 K(m)=c A_*^{-m}-(c-1)\beta^{-m},\qquad
 c=\frac{o'+oA_*/(\beta-A_*)}{o'+o/(\beta-1)} .
\]
This follows by splitting at $l=m$ and summing each geometric
series. Extending the nonnegative sum to infinity gives the
upper bound $\rho^k C_i K(m)$. Raising $c$ increases it since
$1<A_*<\beta$. The code uses $o'\ge16.39$, $o\le71.23$.
From $k=49$ onward sum the two terms separately by dividing by
$1-\rho/A_*$ and $1-\rho/\beta$, keeping the minus sign, and
divide the short part by $1-x$. This proves the comparisons and
minima in \texttt{round72\_pricing/audit.py} for the prescribed
within-run law.

\subsubsection{From mass to a charge}
Put $s_k=a_k/r$ for the exit schedule. With no internal group
discount at offsets through 48 use
\[
 L_0\ge s_0/(1-s_0),\quad p_j=\max(0,\sum_{t=0}^{61}(-rL_{j-1})^t/t!),
 \quad L_j\ge s_j(1-p_j)/(1-s_j(1-p_j)).
\]
Taylor's remainder gives $p_j\le\exp(-rL_{j-1})$.
A positive local product gives the first floor. A product of
$r$ child returns then gives the next one by the affine exit
and $-\log(1-v)\le v/(1-v)$. For the final bucket take the
maximum of $L_{48}$ and $s_\infty/(1-s_\infty)$ as child floor.
A block size exceeding the number of probes of this class in
any subtree of height 48 prevents an internal group discount
there, when blocks are aligned at enclosing calls as in \cite{hm}.
This is a constant lower bound on block size.

For each probe the executed parent dominates the transported
executed child. Apply this to $\log R_{\rm child}+L_{k-1}\ge0$
on each deep component and discard the nonnegative transported
floor on the right. The cost on the left is at most the parent
component mass times $L_{k-1}$. The affine exit costs at most
$\log(1/s_k)$ pointwise. This is the argument of Accounting of a
call in \cite{hm}, applied directly to executed measures.
Writing $Z_{ik}$ for the proved offset bounds, the resulting charge
including the posting normalization and a modification allowance is
\[
 P_i=M_i\left(\log(1/s_0)+r\eta\,10^{-8}\right)+.002+
 \sum_{k=1}^{49}Z_{ik}\left(\log(1/s_k)+r L_{k-1}\right).
\]
Use upper rounding as in \texttt{floors.py}. When the local mass
is smaller than $M_i$, the saving on its log exit cost is available
as in Section~\ref{part:markloss}. The $.002$ allowance must still cover the
claimed perturbations in the assembled implementation. This
calculation does not charge the additional reserves transported
from other runs.
\subsection{The seven remaining rows}\label{sec:suffixexpenses}
Use the same construction with $q=6,5,4$ actual draws and
$q+1$ before a future birth. The ordinary updates here have
multipliers $b$ and $(1-ba)/(1-a)$, with high mass $a\le w$.
Set $\lambda=x/b^q$, use $q$ in the exponents defining $o,o'$,
and put all $D_k=1$ in the first-pullback comparison. No streak
discount is used. The preceding support proof uses only the number
of independent factors and hence applies with these substitutions.
In the last bucket the two geometric series are summed directly.
The nominal entry bound is
$M_0+ox(1+U/(1-\rho))/(1-x)$ for $g_0=1$.

There is a second bound on each of the first two offsets.
For weighted heights $(h_j,m_j)$ put
\[
 E=\min_{v\ge0}\{v+r\sum_j m_j(h_j-v)_+\}.
\]
This bounds the mean of a maximum over probes whenever each probe's
expected positive part is bounded by the sum. The piecewise linear
objective attains its minimum at zero or at the first height in
decreasing order where cumulative mass reaches $1/r$.
This is \texttt{envelope} in \texttt{frontier/check.py}.

\paragraph{First offset.}
Couple high counts at all probabilities by $q$ independent uniforms,
writing $K(a)$ for the count at $a$. For rank $w$ in a band $(u,H]$
the provisional height of the first pullback divided by $x$ is
\[
 h_{K(a)}(a)=\frac{M_j}{T_{K(a)}}
       \left(\frac{1/b-a}{1-a}\right)^{q-K(a)}.
\]
Each $h_k$ is nonincreasing and $K(a)\le K(w)$. Condition the
integration on $K(w)=l$. If $K(a)<l$, use
$\max_{k<l}h_k(0)$, taking an empty maximum as zero. Otherwise
$a$ is at least the $l$th smallest uniform $U_l$, with $U_0=0$.
For any grid value $z$, the integrated mass on which $K(w)=l$
and $U_l\le z$ is at most
\[
 \min\left\{\int_u^H\Pr(K(w)=l)\,dw,\
        \int_u^H\Pr(K(\min(w,z))\ge l)\,dw\right\}.
\]
This follows from event inclusion and covers $a<u$ as well.
Use the increments of this cumulative upper bound at
$z=jH/6$, $1\le j\le6$, starting from zero mass before the first
bin. Assign each increment the larger of the constant bound for
$k<l$ and $h_l$ at the preceding grid value. This nonincreasing
sequence bounds the positive-part integral by summation by parts,
since the last cumulative value is the full mass.
The binomial integrals use
$\int_0^z\Pr(K(w)=l)\,dw=\Pr(\mathrm{Bin}(q+1,z)>l)/(q+1)$,
obtained by differentiation. Multiply masses by $f_{ij}$ for
inheritance and heights by $f_{ij}$ for birth. These give
$E_4,E_5$ and the upper bound $x(E_4+E_5)$ in
\texttt{rebuild\_suffix.py}.

\paragraph{Second offset.}
Let $O_j,D_j$ denote the maxima defining $o,o'$ with parent state
fixed at $j$. For a band out of state $i$ into $j$ take
$t=(1/b-u)/(1-u)$ and for $a'=q,q+1$ use the binomial atoms
of mass $p_k=\int_u^H\Pr(\mathrm{Bin}(a',w)=k)\,dw$.
First bound the child density by its state cap. At fixed $w$,
each multiplier divided by $b$ has mean $1/b$ and lies in
$[t_w,1]$, $t_w=(1/b-w)/(1-w)$. Split each independently to
these endpoints preserving its conditional mean. The upper
endpoint then has probability $w$. Conditional Jensen for a
positive part of the product permits the split, since the product
of the conditional means is the original product. With $k=K(w)$
the split product is $t_w^{a'-k}\le t^{a'-k}$. This is a bound
after averaging. A pointwise substitution on the original draws
can fail when $a<u$. For $q$ draws
use the two lists of heights and masses
$(t^{q-k}O_j,f_{ij}p_k)$ and $(f_{ij}t^{q-k}O_j,p_k)$ for
inheritance and birth. For $q+1$ use
$(t^{q+1-k}D_j,f_{ij}p_k)$ for the still future pivot.
The three envelopes give $x^2(E_0+E_1)+xU\rho E_2/g_i$.
Take the smaller estimate separately at each of the two offsets.
The estimates are for the same unprojected sums, so no subtraction
of different upper bounds occurs.

For the variants of \texttt{c7} and \texttt{t10} with fewer probes,
retain the original exit fractions $s_k$ and use the original
probe count as an upper bound. Zero transports and unit returns
pad missing probes in the estimates only. This preserves the
bounds on maxima, the floors, and the normalization charge.
The child target test uses the actual branch count.
\subsection{An indexed implementation of the history blocks}\label{app:blocks}
The following variant uses the indexed model throughout. Keep all
raw cuts of the current epoch. Only at the end of an epoch do we
need fewer cuts for carrying weights to a new encoding. This
separates the work of answering old cut queries from the work of
mapping centers. We give the exact event assumptions.

\begin{theorem}\label{th:blocks}
Use the Cartesian descriptors in Section~\ref{app:carry} and the tree in
Section~\ref{app:joins}. Suppose a probe at actual arity $q$ produces
polylogarithmically many updates. For a fixed transcript suppose
each event is determined on each descriptor by polylogarithmically
many integer cuts per axis and direction, including all mark keys.
Assume there are $\soft(N^2)$ shared directions per class,
with $\soft(1)$ cuts per event per direction. Assume a factor lies
in $[\Lambda^{-1},\Lambda]$ for a common $\Lambda$ with
$\log\Lambda=\operatorname{polylog}(N)$, and that each update
has mean at most one on the current virtual weights. Suppose all
cuts, including the residues used in Section~\ref{cost:reg}, can be generated
within the stage budget, with a factor on a specified cell
evaluated in polylogarithmic work once the event data are registered.
Then the additional history work fits the quartic budget,
the class and gap hypotheses of Lemma~\ref{lem:carry} hold,
and the history deficits in Section~\ref{app:joins} and at the subsequent
trial merges can be made arbitrarily small. This assertion concerns
the number of operations. It does not include the generation of
the event data themselves.
\end{theorem}

\begin{proof}
\textbf{Blocks.}
Use Blocks and Short-block restarts of \cite{hm},
\texttt{experts.tex}. For each class partition by the deepest
ancestor depth having at least $L_b$ potential probes of the class
per call. Use the full scheduled count, treating unused probes as
identities for accounting. If even one trial has fewer, form groups
of $L_b$ trials within the epoch. At most $r_{\max}L_b$ probes
occur in a call block and at most $L_b^2$ in a trial group,
where $r_{\max}$ includes the fixed frame sizes. A block's old cuts
are the static prior cuts and all its class cuts completed before
the block. The old weight is constant on every product of old gaps.
Give each old axis gap one unit as in Section~\ref{cost:clip}, and take products.
On a nonempty box of cardinality $b$ this gives each point at
least $1/b$. Thus the virtual entry measure dominates actual
weight divided by the class total. Repeated cuts can add mass.
Its total over all descriptors is at most a fixed polynomial
$\Gamma$ since each of the at most 21 axes has polynomially many
cuts and there are $\soft(N^{q+1})$ descriptors. Choose a public
upper bound independent of the realized cuts.

Start the virtual process on this product measure. The stated
mean inequality is needed separately after every correction.
Induct over the nested calls in the block. If the total before a
subcall is $W$ and after its internal factors it is $W'\le W$,
the exit gives total $(1-s)W+sW'\le W$ for this class.
Products over siblings telescope in time order. Hence the block
product $P$ has integral at most $\Gamma$ over the virtual entry
measure, also for a stopped prefix. At a call block's outermost
exit use $1-s+sP/\Gamma$ with $P$ the product before this exit,
as in Section~\ref{hist:block}. This preserves the floor $1-s$. For a trial
group divide its product by $\Gamma$ outside the trials.
This proves the class bound even when a probe ends in multiple
corrections. No stored cut is changed inside a block.

\textbf{Discounts and omissions.}
Let $\rho_{\max}<1$ bound all ordinary retention parameters.
A call block starts at least $\log_{r_{\max}} L_b-O(1)$ ordinary
edges above activation since only constantly many frame edges
can intervene. By the relative bound the sum of its integrated
discounts at any one call is at most
\[
 C(1+\mathcal D)^{a+1}
     \rho_{\max}^{\log_{r_{\max}}L_b-O(1)}\log\Gamma .
\]
This tends to zero for a sufficiently large fixed power of
$\log(2N)$ as $L_b$. Increase its prefactor to exclude all close
offsets of Section~\ref{app:expenses}. Trial group discounts instead use Section~\ref{app:carry}.

Write $l$ for the logarithm to base $N$ of the number of potential
probes of a given class per trial. The ordinary edge count gives
the same exponent up to $O(1/\log N)$ by fixed branching and
fixed frame multiplicities. Write
\[
 U=\soft(N^{q+1-J(l)})
\]
for the public absolute cap of that class at the root, where
$J(l)$ sums the actual preceding widths times their downward
history slopes. Discard the class at the root when $l>12.264$,
restarting it with a uniform product prior in each trial.
By Section~\ref{cost:agg} the solutions of $J(l)=q+5$ are bounded strictly
below $12.264$ for all three arities. The slopes are bounded
away from zero. Thus $U=\soft(N^{-4-\epsilon_0})$ on discarded
classes for some fixed $\epsilon_0>0$. These classes have call
blocks. Before discarding, the trial log return of any expert is
bounded above by $O(\log R+\log N)$, since its initial weight
is $(8R+1)^{-\binom{q+1}2}$ and its exit weight is polynomial.
Replacing the return by one therefore costs $o(1)$ in aggregate
over the logarithmically many classes at a trial root.
All surviving classes belong to the first eighteen stages and
have $q=6$, by the widths in Appendix~\ref{data}.

\textbf{Only one widening per epoch.}
In a surviving class all preceding slopes are at least $.897$.
For $n$ completed trials of the epoch the raw list per direction
has length $\soft(n N^l)$. If $n=0$ there is no record to widen.
Otherwise allow an integrated loss $\epsilon n/(1+\mathcal D)$
per class. Apply Section~\ref{hist:cover} to the endpoint occurrences at
epoch end with
\[
 k=\left\lfloor \frac{\epsilon n}
 {4 C_w(1+\mathcal D)U}\right\rfloor,\qquad
 C_w=21\log(\Lambda^2).
\]
Apply the covering separately per direction. For $k>0$ keep
every $k$th sorted cut, counting multiplicity. For a test
$z\le c$ use the preceding and following retained cuts as lower
and upper bounds on $c$, with the gap walls as sentinels. At
a fixed $z$ only the run straddling the cut below $z$ can
be indeterminate, of length less than $k$. Retain the event
identifier as a pointer. Repeat the charge on each of a descriptor's
axes even if two axes use the same direction. If one event has
several changed tests, their count upper bounds the one factor
loss of at most $\log(\Lambda^2)$. Use a constant lower factor on ambiguous
tests, as in Section~\ref{app:carry}. The widening never raises the weight
and Section~\ref{hist:loss} gives the claimed loss. Keep everything for
$k=0$ and skip constant factors. When every list is shorter than
$k$ one may widen to the two walls. The number of surviving
endpoints per direction is
\[
 \soft(1+N^l U)\le\soft(1+N^{7+(1-.897)12.264})
 \le\soft(N^{8.265}).
\]
For $k=0$ or one the same bound follows from $n=O(C_w(1+\mathcal
D)U/\epsilon)$. The conservative event value is still determined
by the resulting cuts, so the product-gap argument in Section~\ref{app:carry}
applies to the final exit weight. Widening at the very end changes
no earlier pricing query. There are no intermediate widening
debits in this implementation.

\textbf{Mapping and storage.}
After $O(D_*)$ epochs each direction has at most
$\soft(N^{10.265})$ centers, since the update of Section~\ref{app:carry} takes
one image per prior center or retained cut. With $\soft(N^2)$
directions, $\soft(N^2)$ changes and $\soft(D_*^5)$ operations
per map evaluation as in \cite{hm}, the total is
$\soft(N^{24.265})$. To see the latter per-map charge, use the
precomputed bases at $\soft(D_*^2)$ scales, with $O(D_*)$ rounded
coefficients per scale of $\soft(D_*^2)$ bits on a successful
bounded target path, or stop a scale as soon as its partial
orthogonal error exceeds the allowed radius. The detailed
bound is given below. Building all static cuts and sorting them
costs $\soft(N^{18.265})$, using a ladder of dyadic distances.
Centers need not be recomputed for every trial.

Maintain immutable sorted batches by direction in a binary merge
structure. Appending a block pays a logarithmic number of scans
per cut over the epoch. If a trial can be interrupted, postpone
merging its batches into the committed lists until completion.
At any query, use the union of the two lists of batches. On
interruption drop the temporary lists and restore any changed
state as in Section~\ref{s14}. One unsuccessful trial cannot force a
scan of all previously committed cuts. Each epoch's final covering
and sorting is charged to the cuts generated in it. Total raw cut
work is at most $\soft(N^{4+19.7025737+2})$. These exponents
use the quartic trial count.

\textbf{Producing the current distribution.}
Use $-4R-1,4R$ as the two gap walls, excluding extra copies of
the left wall. For each descriptor partition each axis by all fresh cuts from
the current block. The block has only polylogarithmically many
events, so the Cartesian product has polylogarithmically many
cells at fixed arity. On a fresh cell the virtual weight is the
old entry measure times a constant found by replaying those
events and exits alone, since no old actual weight is used in
virtual pricing. Its mass is the product of the old gap measures
of the axis intervals times that constant. Prefix mass in the
old measure uses a rank count, the lengths of the adjacent gaps
and at most one fractional gap. Empty gaps contribute their
whole atoms. Conditioning on a nonempty cell still gives a
product of the restricted axis measures.

More precisely, project the chronological transcript to the
activation class being queried. At a block start put one on
the stack as the scalar multiplier on each fresh cell. On
entering a call push one. At an event multiply the top by its
factor. On returning pop $u$ and multiply the parent by
$1-s+su$, including the repetition frame with $s=1/2$.
Read the product of all open stack entries before an event.
Induction on this projected word proves exact agreement with
the forward virtual weights. The entry and event cases follow
by multiplication. The exit replaces precisely the factor of
the completed subcall. Descending below activation creates no
event of that class, so the posting after the child reads the
same law as the accepted attempt. An exhausted probe has only
its corrections. A skipped subtree has multiplier one at every
undiscounted exit. Scheduled empty blocks can be processed as
identities with no discount. The outer block discount occurs
after its last read. Open calls above a block do not enter its
new virtual prior. In a trial group keep the preceding completed
trial factors on the bottom entry. Discarding an interrupted
suffix restores this product and all cut lists to the same
prefix. No operation in replay calls the auxiliary search.
Only ancestors of relevant events and exits need be retained,
of logarithmic depth per event. This proves the replay identity
even for a partition further refined after an earlier read.

For a fixed position pair, pool the conditional axis samples of
Section~\ref{cost:clip} with their exact cell masses, shifting by the relevant
pivot price before pooling for a ground comparison. The shift
is fixed per descriptor and preserves the uniform CDF error.
Any weighted mixture preserves the same error, including at
left limits. Isolate heavy sample atoms and partition at the
successive multiples of the allowed pooled mass using their
sample quantiles as singleton endpoints. Every open bin has the
required mass, and the number of endpoints is polylogarithmic.
Pool all occurrences of the same oriented slot pair with their
multiplicities, using the same partition also for all auxiliary
tuples. Use reflected endpoints for the opposite orientation.
Where needed include the union of the two endpoint lists, which
only refines the bins. A pair with zero virtual mass requires
no marginal approximation. The bins may be frozen for an attempt
because virtual weights change only after its exit.

Pull the endpoints back through each pivot and subdivide each
fresh cell again, using both integer cuts at equality. Exact
masses are computed as before. Since a sample is an integer plus
a grid offset, its integral and fractional parts for these cuts
are available from the sample and the registered offset. The
number of descriptors, cells and samples processed at one probe
is $\soft(N^{q+1})$. Each count and selection uses the sorted
batches of Section~\ref{cost:agg}. This proves the asserted additional work
and the pooled CDF hypothesis for the stated cuts.
\end{proof}

\textbf{Size of the rounding arguments in the comparison map.}
A lattice basis in the map is reduced after common scaling, with
ambient dimension $O(D_*)$ and input bits $\soft(D_*^2)$.
In the unscaled graph metric every nonzero vector has length
at least the reciprocal of the largest coefficient bound of
Moving an integer comparison, hence at least
$2^{-\soft(D_*^2)}$. Consecutive reduced orthogonal lengths
then have this same lower bound up to $2^{O(D_*)}$. The maximum
length is $2^{\soft(D_*^2)}$ by the independent input vectors
and the LLL inequalities. In backward substitution the target
coordinate in each orthogonal direction is thus at most
$2^{\soft(D_*^2)}$ in magnitude, and the size coefficients are
at most $1/2$. By induction, subtracting the later rounded terms
increases the maximum by at most a factor $2^{O(D_*)}$.
This bounds all rounding arguments even at scales that fail.
Exact projection coefficients are precomputed, so each direction
takes $O(D_*)$ scalar operations plus the indicated bounded floor.
\subsection{From Cartesian cells to pricing events}\label{app:events}

\begin{lemma}\label{lem:events}
On the virtual cells of Theorem~\ref{th:blocks} one can construct
the fixed true table, the pooled bins and a menu supporting a
common comparison distribution for each attempt. Use full bins
for $k\ge6$ and compact deterministic tests only at S5.
Provided the signed
and winner routines give the trajectory and exit tests in Section~\ref{s9},
the resulting updates have the cut counts, evaluation costs,
positivity and mean required by Theorem~\ref{th:blocks}.
\end{lemma}
\begin{proof}
\textbf{Descriptors and marks.}
Allow all ordered tuples of either single sign, including
repetitions. A pivot, if present, has that sign too. This restriction
removes no supported descriptor by Theorem~\ref{th:labels}. It
does not restrict the integer guesses on any retained descriptor.
For a zero threshold put $h=0$. Otherwise let $h$ be the price
of the pivot at its birth. Compare the ground axis $z_{i0}+h$
with the test price of slot $s_i$ and the other axes $z_{ij}$
with the corresponding price differences. On true guesses this
compares utilities with threshold and with one another. To mark
a draw compare $z_{i0}+h$ strictly against the price of $s_i$
at the preceding ordinary probe on the path. Indeed the
\emph{current} threshold is precisely the one defining the
preceding strict high set, even when no new pivot was born.
Reset marks at each run entry. These same tests define the marks
of all other experts. Subdivide at the mark cuts before pooling.
This uses only one unary direction per slot and pivot, including
its level, or per slot with no pivot.

\textbf{One distribution.}
Take $G=2k_0$ for the menu of Section~\ref{part:witness}. After translating the
ground axes as in Section~\ref{app:blocks} all samples, true differences and
bin endpoints belong to $G^{-1}\mathbb Z$. Include repeated-name
comparisons with their actual zero differences on true tuples.
For each ordered auxiliary tuple of a single sign identify
identical names. Normalize ground to zero.
A tuple has only a fixed number of pairs and polylogarithmically
many requests per pair. Neither a pivot index nor a mark is
needed in the auxiliary menu. The translated bins are shared
across pivots. Take all rows and fix a global priority with ground first.
Use that ordering throughout, breaking repeated copies by position.

Fix one nominal history, threshold and slot law. Give each auxiliary
tuple its product probability \emph{before} the mark divisor.
Its true bids are the slot demands minus the same threshold.
For $k\ge6$ enumerate every feasible bin pattern. Multiply by
$G$, enforce strict bounds by one integer unit, encode equalities
in both directions and omit missing bounds. Discard a pattern
exactly when it has a negative cycle. Otherwise take shortest
paths from a new zero source and subtract the ground potential.
There are constantly many vertices and edges per pattern.
The true vector proves feasibility of its pattern. Assign its
mass to the chosen representative. This map is fixed even before
the first round. It preserves every bin and every singleton.
At S5 enumerate the menu of Section~\ref{part:witness} instead.
Apply the insertion proof of Section~\ref{part:witness} and Section~\ref{part:compact} once to the
union of all its deterministic uncharged tests during the attempt.
There are finitely many, and the proof uses only the strongest request of each
orientation. Identical copies have the same direction and bid.
Assign the tuple probability to this one menu row, summing at
collisions. This defines a probability independent of the round.
For every one- or two-name charge the marginal is the corresponding
marginal on the actual draws before sorting. Thus the penalties
used in Section~\ref{part:feedback} and Section~\ref{part:exchange} apply to this same distribution on
the signed rows. At S5 only Section~\ref{part:compact}'s deterministic ordinary
witness is used. In particular the signed searches here never
use an estimate for bad compressed perturbation keys.
The current virtual distribution need not have any product
structure. Neither it nor the menu is changed during the attempt.

\textbf{Evaluation.}
Freeze a bin index for each occurrence. On a tentative key use
the upper score on ambiguity, otherwise compare the bins to the
key, resolve singleton equalities by priority and use zero for
a cycle. The upper rule includes ambiguous cycles. All comparisons
are fixed for a fixed query. Hence the score and a selected
supergradient are functions only of the ordered names, mark bits
and bin indices. Apply Section~\ref{cost:defer} with $q$ in place of four.
There are $\soft(N^q)$ keys. Each ascent costs $\soft(N^{q+1})$
including the initial grouping. Register only the retained test.
On a signed ordinary witness use $G_e-C\theta_eD_e$ with $D_e$
counting open bins whose closures contain the key, as in
Section~\ref{part:feedback}. Use the upper gain on the union of those ambiguities.
At S5 evaluate exact comparisons on the original
cells refined at its keys, using zero for a cycle. Penalize each
rounded inner interval as in Section~\ref{part:compact}. Off ambiguity the
scores agree, and on ambiguity the exact score never exceeds
the upper score. On posting use the upper rule, which dominates
the true numerator gain on supported experts. The tests then
depend only on the frozen bins and the selected index. The
feedback coordinates are antisymmetric because the two oriented
lists are negatives and no label ties zero.

For a signed filled exit precompute the total fee of each open bin,
summing the endpoint probabilities before rounding the charge.
Charge this fee on the entire bin, including the last-bin
fee where applicable. There is no cut at a switch time.
After registering the anchors the tests use only original endpoints,
rounded endpoints and deterministic keys, each with both equality
flags. There are $\soft(N^2)$ directions and $\soft(1)$ tests
per direction per update. In particular a nonground test never
introduces a pivot index. Each cut can be pulled back by an
integer subtraction and a bounded carry using Section~\ref{cost:reg}.
The mantissa of Section~\ref{part:compact} may have more than six bits. With
$O(\log N)$ bits use binary shifts and reduction modulo the
short power of two in Section~\ref{cost:reg}, retaining the fractional
part for the final carry. For a rounded offset in units of $1/G$
choose $k_0$ a power of two and absorb its denominator into the
exponent. A negative exponent larger in magnitude than the mantissa
length gives integer part zero in absolute value. Samples used
as endpoints need no residues until a derived cut is retained.
For a frozen bin with a sample endpoint used as a stored cut,
compute its residue once by the long ladder per direction at
$k\ge6$. This costs $\soft(N^2 N^4)=\soft(N^6)$, including
S7. The next paragraph gives the cheaper alternative at S5.

At S5 use exact comparisons also on posting, retaining only the
selected deterministic key. It is bounded above by the ascent
score, so the same mean proof works. The ordinary witness retains
only its anchor and rounded intervals. No sample endpoint is then
stored as a cut. In Section~\ref{part:compact} the signed integer $G(E_0-X_0)$
is available exactly from the sample and anchor, and Section~\ref{part:smallpricing}
obtains the mantissa in polylogarithmic work. For an infinite
endpoint no cut is needed. This avoids $\soft(N^6)$ work.
When comparing a temporary sample with a fresh cell boundary,
or computing the mass of a bin subdivision, only order, integer
lengths and fractional carries are needed. Sampling was done
before this subdivision.

\textbf{Ranges.}
The endpoints have $O(\mathfrak b)$ integer bits by the posting
bound. The menu uses a fixed number of additions, minima and
grid offsets per tuple, so the bids have this bound too. For
signed pricing $h_0=1+\max|b_s|$. Initialization starts at zero,
takes a bounded number of normalized steps by Section~\ref{part:descent},
and each step has maximum norm at most one in those units.
Subsequent displacements sum to at most $4PLh_0\cdot64/63$
by Section~\ref{part:trajectory}. Perturbing a center adds at most $h_0+\vartheta$.
This verifies the polynomial log width range and gives
$\soft(N^4)$ integer bits. For S5 pad the dimension by a
polylogarithmic factor if needed for the number of rows in
Theorem~\ref{thm:winner}, giving dummy names no occurrences.
Its $\soft(N^3)$ insertions increase the integer length by at
most $O(\log N)$ each. Hence all retained coordinates can be
registered in $\soft(N^5)$ operations. A scan of the original
refined cells costs $\soft(N^{q+1})$, within every service budget.

With the tests in the statement, the mean conclusion now follows
from Section~\ref{part:feedback} at each correction and posting. The numerator
test in Section~\ref{part:calibration} gives a fixed positive lower bound for
posted factors on every ordering, including spurious ones.
A correction lies between $1/2$ and three by Section~\ref{part:witness}.
One common constant $\Lambda>1$ therefore suffices.
\end{proof}

\subsubsection{Preventing growth of the learner denominators}
Here is a finite precision choice that leaves all original witness
inequalities unchanged. In the auxiliary update only, round
$\ell$ down to a multiple $a$ of $\beta_{\rm a}/4$. Let $L'$
be an integer at least $L+1$, of polylogarithmic size, and put
$\lambda=\beta_{\rm a}/(2L')$. Multiply by $1+\lambda a/L'$.
The exact score test gives current mean of $a$ at most
$\beta_{\rm a}$ for either exit. After $R$ rounds the total
weight is at most $K_{\rm rows}\exp(R\lambda\beta_{\rm a}/L')$.
Taking the lower log bound of Section~\ref{part:witness} on each row gives
\[
 \frac1R\sum_t\ell_{bt}
 \le \frac{\beta_{\rm a}}4+\beta_{\rm a}+\lambda L'
       +\frac{L'\log K_{\rm rows}}{\lambda R}
 \le \frac94\beta_{\rm a}
 \quad\text{for }R\ge\max(1,\log K_{\rm rows}/\lambda^2).
\]
Use the ceiling of the base-two bound to schedule these rounds.
This suffices for the original $3\beta_{\rm a}$ comparison.
The current witness $V$ is never rounded by this operation.

The auxiliary products now have a common denominator of
polylogarithmic bit length. Normalization sums polynomially
many such numerators. The recorded ordinary scores use the
dyadic ascent mesh and the filled fees use the fixed upward
mesh. A posting uses feedback of denominator dividing the
fixed list size. Averaging witnesses, forming $R_X$ with the
public denominator $1-\alpha\tau$ and applying an affine exit
therefore do not store denominators from the current mass
normalization. Section~\ref{app:carry} bounds the resulting products.
Each new virtual mass is a product of at most 21 interval masses
and a replay of polylogarithmically many factors. Summing over
polynomially many cells adds at most the sum of their bit
lengths plus a logarithmic term by using a product denominator.
These sums are temporary. Projected ascent rounds to its fixed
mesh before using the next iterate. This proves a polynomial
height bound across attempts and restarts for the learner state,
separately from the arithmetic inside a single search.

\subsubsection{Internal heights and scheduling}
Fix one auxiliary round. The selected game probabilities are
normalized integer counts with polynomial length by Section~\ref{part:selection}.
The winners and switch tests use comparisons only. For fixed
$B,W$ in a signed search all computed gradients have denominators
dividing a common product of the count denominator, $B^k$ and
the fixed coefficient denominator. Include the numerators of
all nonzero diagonal entries of $W$ in a common multiple to allow
division by them. The ordinary iteration now adds only the
bit length of this multiple and the dyadic step denominator
per iteration. Directions start at zero at each ordinary step.
Widths are $h_0$ times powers of two, with polynomial exponents
by the log width bound. The step and label budgets can be tested
by squaring rational inequalities and doubling integers.

Radius weights multiply by rationals of polynomial height
depending on integer indices. In the alignment subroutine the
length multipliers are ratios of fixed observation weights plus
one. Their products over polynomially many iterations, and
path lengths and volumes computed from them, have polynomial
height. For the returned shift choose a rational point of the
common interval, for instance its left endpoint, or the midpoint
in Section~\ref{part:smallpricing}. All path potentials and interval endpoints are
sums of input walls, center coordinates and multiples of the
width. Thus a common denominator for the centers gains at most
a polynomial number of bits per jump. It is never necessary to
multiply two successive center denominators. The energy tests use
quadratics without feeding their values into the centers.
The packed products and the equal-copy computation are covered
by Section~\ref{part:fill} and Section~\ref{cost:winner}. These estimates bound temporary
heights uniformly for each call with the specified arithmetic.

For the history procedure choose rational upper bounds for
$C_w$ and the class caps, enlarging the fixed constants. Products
of the rational edge factors give the caps before converting to
exponents. The discard test is a comparison of integer powers
after clearing the denominator of $12.264$. Clip the covering
stride to one more than the largest list length and find it by
binary search. The total number of stored scalars is at most
the number of writes. Indices thus use $O(\log(2N))$ bits.
Logging writes as in Section~\ref{s14} covers interrupted prefixes too.
Combining these bounds with Section~\ref{app:labels}, Section~\ref{app:carry} and the integer
gap computations gives polynomial rational heights under the
stated event implementation.

\paragraph{Order of calls.}
Start a trial with threshold zero in the analysis. Physically,
start a probe with the current virtual law, prior to the choice
of any rank. Form a fresh menu after each correction. On a post
recurse once and compute feedback from the oriented child list
before selecting the index of the post. The correction events
precede the child and the posting event follows it. Only the
quoted vector, its depth and the ancestor path are needed by the
child. On exhaustion use a constant list of zero prices oriented
by a label query, with no child, and use the exhaustion credit.
At leaves query the price in Section~\ref{price} and repeat it. Apply
the list operations of Section~\ref{app:joins} and query the labels of the
resulting vectors anew. A vector assembled from several children
need not inherit their labels. The number of extra queries per
call is bounded by a fixed constant. Vote positive at coordinate
$i$ precisely when the scalar price of the root middle member
is positive there. A wrong vote has $x_s\le0$ on the true slot,
so $A_s-x_s\ge1$ proves failure at threshold zero.
Labels orient the comparisons inside the tree. A wrong label at
a nonmaximizing slot by itself would imply no such failure.
All decisions use only physical
data and fixed tie breaking. Rank selection and the choice of
consistent demands can therefore be deferred until after the
transcript is fixed.
\subsection{Simultaneous tests for the executed round}\label{app:rounds}

\begin{lemma}\label{lem:round}
Use the cells, menus and order of Section~\ref{app:events}, with full bins on
all signed rows. In every attempt the ordinary and filled witness
tests in Theorem~\ref{thm:attempt} hold with one comparison
distribution for each fixed nominal history. The work per round
on row $k$ is $\soft(N^k)$.
\end{lemma}
\begin{proof}
Fix the entrance law $p$ of the attempt. Its cell construction
in Section~\ref{app:blocks} uses only data already recorded. In particular the
new comparison endpoints do not depend on the subsequent auxiliary
laws. Choose the bin precision of Section~\ref{part:compact} with $J_q=q(q+1)/2$,
using the maximum requirements of the twenty rows and rounding
$k_0$ up to a power of two. Use the sum of absolute coefficients
plus the fee for the unmarked bound $S$. For every signed round
fix the complete current law $P_t$ before selection. Put
$\ell_b(v)=-g_b(y+\vartheta v)^\top v$ for its ordinary test,
using the rank gradient and tie rule on the \emph{full} menu.
Ground contributes zero. The following choices give a deterministic
implementation, with a fixed first index whenever choices tie.

\textbf{Signed trajectory.}
Use Section~\ref{part:fill} to choose the protection points and search law
$\widehat P$ from $P_t$. Both remain fixed for this trajectory.
The shortest-path representatives have identical bids for repeated
names. They have one sign per tuple and all their comparisons
respect their original bins. Their count, grid width and bit
bounds are those of Section~\ref{app:events}. The prefix and derivative
conditions are checked in Section~\ref{part:smallpricing} and Section~\ref{s15}. Use the grid
large enough for both descent and filling. The termination,
movement and jump estimates of Section~\ref{part:trajectory} through Section~\ref{part:amortized} therefore
apply with observation weights from $\widehat P$. In particular
a deleted comparison of a selected row stays strict, and a
selected row cannot be exceptional. Selection is used only for
the trajectory. The comparison law from Section~\ref{app:events} is a
distribution on the full menu even when all its rows are absent
from $\widehat P$.

\textbf{Energy crossing.}
Use only completed ordinary segments, including when a jump
caused the crossing. The upper bound on the selected mean of
$H$ is $-\theta/2$. Section~\ref{part:fill} controls the truncated switch
sum on the full law, charges exceptions and rounds upwards.
In units of $\theta$ the resulting upper bound is
\[
 -1/2+2/64+2/128+1/64+2/128=-27/64<-1/4 .
\]
This proves the first inequality of \eqref{eq:fill} for
$b_0=\theta/8$. On a true tuple and its representative, a
difference in a last bin pays $2C$ from that bin. Outside all
last bins no inactive comparison can reverse. An active inversion
between the two orders costs at most the corresponding endpoint
fee by Section~\ref{part:exchange}. This comparison is pointwise in the tuple
after averaging labels. Integrate over the fixed product of true
draws. The expected retained exchange sum is nonnegative by
Section~\ref{part:exchange}, since the active sets and perturbation laws have
already been fixed. Each of the $J_k$ expected pair payments
is bounded by the expected sum on the $J_q$ true pairs.
Thus with $Q_e$ equal to $J_k$ times the true sum, rounded
up per scaled pair, the third inequality of \eqref{eq:fill}
holds. For the second inequality, the actual current cell law
gives
\[
 \chi\mathbb E_p Q_e\le
 \chi(B_{\rm fee} A_{\rm bins}+J_q h_{\rm fee})\le b_0/4
\]
by the pooled occurrence bound. All three estimates use the
same trajectory, although the expectations use different laws.

\textbf{Terminal width.}
If there was no crossing, the smoothed gradient on the full
menu has one-norm at most
$(1/\sqrt{32}+1/16)\beta_{\rm a}<\beta_{\rm a}/4$ by the
single-winner estimate. Run projected ascent on the actual
binned law $p$ at this center. If it finds no witness, post
the common grid price. Otherwise, for its returned $v$, scan
the full menu once. Accept the ordinary witness exactly when
$\mathbb E_{P_t}\ell(v)\le\beta_{\rm a}$. On rejection take
the terminal segment of Section~\ref{part:exchange}. Compute the smoothed
gradient in each row by the label count of Section~\ref{part:amortized} and
the other endpoint directly. Adding $2Uh/\vartheta$ and rounding
up by at most $\beta_{\rm a}/16$ gives full mean at most
\[
 (-1+1/4+1/32+1/16)\beta_{\rm a}<-\beta_{\rm a}/2
 \le -2b_0 .
\]
All axes are active, $|\Delta v|\le2$ and there is no last-bin
charge. The two other estimates above apply with the same bins
and the same representative. In particular rejection of an
ordinary witness does not require another ascent.

\textbf{Ordinary exit and S5.}
For an accepted signed witness the comparison uses the very
same full-menu score that was tested. At S5 use the winner
oracle on $P_t$ before ascent, with tolerance
$\beta_{\rm a}/1.00238$. Its conclusion is uniform in the
direction, so the returned witness passes after scaling.
No filled exit can occur at S5. For every ordinary exit the
true gain on independent draws is bounded in mean by the
auxiliary gain on the true bids by Section~\ref{part:arities}. On signed rows
the representative can disagree only on a charged open bin.
At S5 use the one choice for all deterministic keys in the
attempt from Section~\ref{app:events}. Each discrepancy loses at most $2U$,
with the S5 multiplier incorporated in $U$. Counting true pairs
as above, the penalty of Section~\ref{part:feedback} pays this loss and the
possible ambiguity increase. The current mean test follows
from the same $A_{\rm bins}$. This proves both ordinary tests.

\textbf{Work and iteration.}
For $k\ge7$ apply Theorem~\ref{thm:fast}. For S7 the two-center
split is $2+2$ and the one-center split $2+3$, leaving at least
two positions on each side. The proof of Lemma~\ref{lem:switch}
uses only this restriction on $k$. The batch exponents are
$2+\max(3,3,4)=6$ and $1+\max(3,4,5)=6$. Section~\ref{part:smallpricing}
bounds alignment, and the $\soft(N^4)$ selected rows cost
$\soft(N^6)$ for all field evaluations. At S5 apply
Theorem~\ref{thm:winner}. In each case grouping, registration
and the final scan fit by Section~\ref{app:events}. Auxiliary normalization
is a linear scan of the full menu.

All estimates hold for arbitrary $P_t$ at a fixed entrance law.
Thus the rounded updates of Section~\ref{app:events} may generate $P_{t+1}$
adaptively. They preserve positive weights. Their regret estimate
holds for every row and therefore also for the S5 distribution
chosen at the end. At a correction restart with the new law
$p$ and recompute the bins. The same nominal product before
division by the mark multiplier is used throughout the probe.
The published index is selected after feedback, which is
antisymmetric by orientation. Its current law is unchanged by
the deeper calls by the replay identity in Section~\ref{app:blocks}. Hence
each correction and each posting has current mean at most one,
closing the induction on the chronological event sequence.
\end{proof}

%% file: paper/transfer.tex
\label{sec:history}
This section works in the indexed model of Section~\ref{s2}. We give
an alternative deterministic selection procedure for shared records.
It uses short indices into incidence lists. The cost analysis does
not extend automatically to sequential tapes.

\subsection{A block of adaptive updates}\label{hist:block}
Let $w_e$ be the nonnegative entering weights of a finite family
of experts, $W=\sum_e w_e>0$. Suppose $w_e\le W\psi_e$ and
$\sum_e\psi_e\le\Gamma$ for $\Gamma\ge1$. In step $j$ use a
positive return $r_{ej}$ satisfying
\[
 \sum_e \psi_e\Big(\prod_{i<j}r_{ei}\Big)(r_{ej}-1)\le0 .
\]
The inequality is relative to the current virtual weights, so the
choice may depend on the entire preceding transcript. Subtraction
of consecutive sums gives $\sum_e w_e P_e\le W\Gamma$ for every
prefix product $P_e$. In particular each intermediate weight is
at most $W\Gamma$. An exit factor $1-s+sP_e/\Gamma$ with common
$s\in[0,1]$ keeps total weight at most $W$. The factor is at least
$(1-s+sP_e)/\Gamma$, so the log loss is at most $\log\Gamma$.
This includes $s=1$. The proof also holds for a nonnegative mixture
of expert families with the same bounds, by summation after performing
the adaptive updates within each family.

\subsection{Shared records by deterministic covering}\label{hist:cover}
A record identifier can have one endpoint in each of many directions.
Split repeated occurrences in a direction into distinct copies of
the identifier. For each original identifier use the maximum required
multiplicity over directions. Let $L$ denote the total number of
copies. Keep the multiplicities when computing losses.

\begin{lemma}\label{lem:cover}
For integer $k\ge1$ there is a deterministic selection of
$O((L/k)(1+\log(1+G)))$ copies hitting every full group of $k$
consecutive entries in the disjoint, sorted partition of each direction.
Here $G$ counts all full groups. If there are $I$ endpoint incidences,
selection and sorting cost $\soft(I+L)$ for polynomial-size lists.
\end{lemma}
\begin{proof}
If $G=0$ select nothing. Otherwise each group has $k$ distinct copies.
With $g$ groups still uncovered the sum of remaining degrees is $kg$.
Choose a copy of largest degree with fixed tie breaking. At most
$g(1-k/L)$ groups remain. Iteration gives the bound, using
$(1-k/L)^j\le\exp(-jk/L)$. Maintain a heap of degrees and both
incidence directions. On covering a group for the first time scan
its list and decrement the remaining degrees. Every incidence is
scanned a bounded number of times and each heap update costs
$O(\log(2+L))$ operations on short indices. Sorting the original
endpoints costs $O(I\log(2+I))$ comparisons.
\end{proof}

Between successive selected entries there are fewer than $2k$
unselected entries, since any longer run contains a full group.
The same holds at the ends. Move each lower endpoint down to the
preceding selected value and each upper endpoint up to the next
selected value, using infinities if necessary. A selected entry
stays fixed. Changed endpoints become open, and unchanged endpoints
retain their flags. For a fixed query $z$, a newly included point
at a lower endpoint requires $a'<z\le a$, so the changed old entries
are confined to the unselected run at the strict cut below $z$.
The upper side uses the cut above $z$. If the two types are sorted
separately the total is less than $4k$ per direction. This reasoning
uses strict cuts even at repeated values.

\subsection{Loss in the logarithmic score}\label{hist:loss}
Suppose widening can only decrease a positive elementary return,
and whenever it changes, its ratio to the old return is at least
$\Lambda^{-1}$, $\Lambda\ge1$. A product loses at most the sum
of the log losses of its factors. A nonnegative affine exit preserves
a lower multiplicative bound since $a+b e^{-v}x\ge e^{-v}(a+bx)$
for $a,b,x,v\ge0$. Thus if an expert uses at most $d$ directions
and each changed occurrence affects at most $h$ factors, its loss
is at most $4k C_w$, $C_w=dh\log\Lambda$. Count reused occurrences
with multiplicity before applying the lemma.

For reference mass at most $U>0$, depth $\mathcal D$ and target
$\delta>0$, use
\[
 k=\left\lfloor\frac{\delta}{4 C_w(1+\mathcal D)U}\right\rfloor .
\]
If $k=0$ keep all records, and if $C_w=0$ any widening is free.
Otherwise the integrated loss per level is at most
$\delta/(1+\mathcal D)$. For a batch of $b$ completed trials in
a binary merge tree, multiply the expression inside the floor by
$b/(1+\lceil\log_2 T\rceil)$. Charging each trial its equal share
and summing along its merge path gives the same budget. No unfinished
trial need change a committed batch.

\subsection{Retention length}\label{hist:retention}
Suppose a class born in a stage of arity $q$ has ancestor mass cap
$U\le\soft(N^{q+1-J(l)})$ at a distance of $N^l$ probes, where
$J(l)$ integrates the piecewise constant decay slopes backwards
over length $l$. Assume the slopes lie strictly between zero and one,
bounded away from both, and extend the first slope to the left.
If a discarded class can lose at most $UV_0$, $V_0=\soft(N^4)$,
discard it when $UV_0<\delta/(1+\mathcal D)$. For retained classes
$J(l)\le q+5+O(\log\log N/\log N)$ at fixed $\delta$ and logarithmic
depth. Write $J(L_*)=q+5$. The lower slope bound yields
$l\le L_*+O(\log\log N/\log N)$. Since $l-J(l)$ increases,
\[
 N^l U\le\soft(N^{q+1+L_*-J(L_*)})=\soft(N^{L_*-4}).
\]
If a batch contains $\soft(N^l)$ copies, the covering lemma therefore
retains $\soft(1+N^{L_*-4})$ distinct identifiers. For $k=0$ or
$1$ the same conclusion follows from the lower bound on $U$
implied by the floor. This is a bound on retained identifiers, not
on the work of initially generating all endpoints.

%% file: paper/operators.tex
\section{Complementary transfer operators}\label{s11}
\subsection{A certificate for complementary records}
Fix a memory length $L$ and let $q=79$. The supplied nonnegative
arrays $D,M',H$ have size $q\times q$. They encode low-transition
weights, mass caps and high-transition discounts, respectively.
For $v\ge0$ define
\[
 (T_0v)_i=\sum_j D_{ij}v_j,\qquad
 (T_1v)_i=\max_{\substack{0\le p_j\le M'_{ij}\\\sum_j p_j\le1}}
                 \sum_j p_j H_{ij}v_j .
\]
Both maps preserve order and are positively homogeneous. To compute a
row of $T_1$, sort $H_{ij}v_j$ in decreasing order and allocate mass up
to each cap until the budget is exhausted. Indeed, moving mass from a
smaller coefficient to a larger unsaturated one cannot decrease the
objective. This also explains why the discount enters the sorting key.

Let $L_a$ apply $T_a$ to every column and $R_a$ apply it to every
row, viewing the row as a column for the operation. Define
\[
 F_a(Y)=\min\{L_a R_{1-a}Y,\ R_{1-a}L_aY\}
\]
entrywise. For a word $w=w_1\cdots w_k$ set
$v(w)=T_{w_1}\cdots T_{w_k}{\bf1}$ and $S(w)=\|v(w)\|_\infty$.
Write $\bar w$ for its bitwise complement.

\begin{theorem}\label{th:product} Suppose $X_0=X>0$ entrywise, $X_1=X^\top$
and $F_0(X_b)\le C X_0$ for $b=0,1$ with $C>0$. Then every word satisfies
\[
 S(w)S(\bar w)\le \frac{\max_{ij}X_{ij}}{\min_{ij}X_{ij}} C^{|w|}.
\]
\end{theorem}
\begin{proof} Transposition gives $F_1(X_b)\le C X_1$ for both
values of $b$. For nonnegative $x,y$, positive homogeneity shows that
both orders on $xy^\top$ give $(T_ax)(T_{1-a}y)^\top$.
Thus $Y(w)=v(w)v(\bar w)^\top$ satisfies $Y(aw)=F_a(Y(w))$.
For the empty word, the all-ones matrix is bounded by either
$X_b/\min_{ij}X_{ij}$. Prepending one bit at a time and using
monotonicity gives $Y(w)\le C^{|w|} X_{w_1}/\min_{ij}X_{ij}$ for
nonempty words. Taking the largest entry proves the claim. \end{proof}

The numerical test uses two positive $79\times79$ integer matrices.
For each memory length it evaluates both transfer orders on the matrix
and its transpose, takes the entrywise smaller result in each orientation,
then bounds the largest normalized ratio. Rounding upward to twelve
decimal places gives the following inputs to the rate calculation.
\begin{center}
\begin{tabular}{lrr}
\toprule
Memory length & 20 & 21\\ \midrule
Transfer bound & 0.050738052515 & 0.050762163655\\
\bottomrule
\end{tabular}
\end{center}
\subsection{From transfer bounds to a schedule}\label{rates}
The checker computes the two maxima in Theorem~\ref{th:product} using integer
arithmetic with a common denominator $10^{42}$ before dividing by
the witness entries. It also checks $\max X/\min X<10$. Each stage
selects a memory length and uses its bound $C_L$ in a rate calculation.

For clarity, let $r$ be the scale ratio, $\rho$ the retained fraction,
$u$ the minimum payment factor and $B,Z,\beta$ the positive normalization
parameters in the supplied stage data. With $z=8000$, the early-stage
rate is a downward approximation to
\[
 \frac{\tfrac12\log(uB/Z^2)+
  \big(\tfrac12\log(1/C_L)-\log(r\rho/\beta^7)\big)/z}{\log r}.
\]
The calculation uses lower bounds for positive log contributions
and upper bounds for the subtracted term and positive denominator.
Appendix~\ref{data} lists all twenty rates. We take these rates as
inputs to the following budget problem. Theorem~\ref{th:composition} applies them to the search tree.

\begin{proposition}\label{prop:growth} For the supplied rates and prices the schedule
with exponent $28.70257390$ passes the strict growth test, and the
preceding multiple of $10^{-8}$ fails it.

\end{proposition}
\begin{proof} The fallback schedule allocates $\soft(N^4)$ root trials. Index its stages
by $i=1,\ldots,s$, with pricing exponents $P_i$ and certified growth rates
$V_i$. Put $\nu=10^{-7}$, $X_0=0$ and $X_i=t-4-P_i-2\nu$.
For increasing widths, the required growth test is
\[
 G(t)=\sum_{i=1}^{s}(X_i-X_{i-1})V_i
 =(t-4-P_1-2\nu)V_1+\sum_{i=2}^{s}(P_{i-1}-P_i)V_i>1.
\]
Solving $G(t)=1$ gives $t_*\simeq28.702573892557626$. Rounding
$t_*+10^{-18}$ upward to eight decimals gives $t=28.70257390$.
The resulting margin $G(t)-1$ is about $3.88\cdot10^{-10}$.
The checker uses rational comparisons for the sign of this margin.

Since $V_1>0$, every $t\le t_*$ fails the strict test. In particular
$28.70257389<t_*$. The schedule checker also verifies $X_i>X_{i-1}$
for every stage. \end{proof}

This conclusion concerns the specified rates, reserve and decimal
grid. It gives no lower bound for other LP algorithms.
\subsection{A single price for all stages}\label{price}
We derive the early-stage rate from explicit hypotheses on the
history calculation. The same price must serve both signs and all
stages, so choosing a median separately at each stage would require
an additional argument.

For a finite nonempty list of quoted real prices, partition its indices
into stages of lengths $d_i$. For a threshold $y$ write $w_i(y)$
for the indicators of quotes at most $y$ in stage $i$.
For each early stage put
\[
 P_i(w)=A_i(w)^z/S_i(w),\qquad
 A_i(w)A_i(\bar w)\ge(u_iB_i)^{d_i}.
\]
Here $P_i(w)$ is a score, distinct from the scalar price exponent
in Section~\ref{rates}. Assume $A_i>0$, $S_i>0$ and that changing one zero
to one multiplies $A_i$ by at least $\gamma_i^{1/z}$.
Appendix~\ref{moment} implies $P_i$ is nondecreasing in every bit.
Theorem~\ref{th:product} gives
\[
 P_i(w)P_i(\bar w)\ge
 b_i:=(u_i B_i)^{zd_i}/(\kappa_i C_i^{d_i}).
\]
Allow other stages with any positive monotone scores satisfying a
uniform complementary product bound $b_i>0$.

\begin{lemma}\label{lem:price} Write $P(w)=\prod_i P_i(w_i)$. Select the
smallest quoted price $y_*$ for which $P(w(y_*))\ge P(\bar w(y_*))$.
Both the record of quotes at most $y_*$ and the record of quotes
at least $y_*$ have score at least $\prod_i\sqrt{b_i}$.

\end{lemma}
\begin{proof} The maximum quote passes by monotonicity. At the
selected quote the larger score is at least the geometric mean.
Immediately below it the record $v$ contains exactly the strictly
smaller quotes. If there is a preceding distinct quote, minimality
implies $P(v)<P(\bar v)$. Otherwise $v$ is all zeros and monotonicity
gives the weak inequality. In both cases $\bar v$ is precisely the
record for the opposite sign, including all ties. Apply the same
geometric mean bound. \end{proof}

\textbf{Rate calculation.} Suppose the integrated bound for either
sign is a common prefactor times
$\prod_i[Z_i^{zd_i}(r_i\rho_i/\beta_i^7)^{d_i}]/P(w)$,
with the corresponding numerators for later stages.
Substituting the lemma, each early factor is bounded by
\[
 \sqrt{\kappa_i}
 \left[\frac{Z_i^z(r_i\rho_i/\beta_i^7)\sqrt{C_i}}
 {(u_iB_i)^{z/2}}\right]^{d_i}
 =\sqrt{\kappa_i}\,r_i^{-zd_i V_i^*},
\]
where $V_i^*$ is the unrounded rate in Section~\ref{rates}. For $r_i>1$,
rounding the rate down preserves the upper bound. The fixed number
of stages makes the product of the $\sqrt{\kappa_i}$ constant.
Theorem~\ref{th:composition} derives the integrated bound for each
sign on the prescribed tree.
\subsection{A direct moment test for the last seven stages}\label{app:last}
We can remove the dependence on previously recorded lower-order
moment rates in the schedule. Use the same $z=8000$ as at the
first thirteen stages. On each remaining row the high multiplier
is $b$ and the low multiplier is $(1-ba)/(1-a)$ for high mass
$a\le w$. On a band $(l,h]$ put $s=1-h$ and
$C=(1-l)/((B-1)s)$. The low multiplier is at least
\[
 \frac bB\left(1+\frac{(B-1)(h-w)}{1-w}\right)
\]
by the band equation $b(1+(B-1)h)=B$. Change variables to
$t=(B-1)(h-w)/(1-w)$. The absolute Jacobian is
\[
 \frac{s}{B-1}\left(1+\frac{h-w}{s}\right)^2
 \le \frac{s}{B-1}(1+Ct)^2 .
\]
With density cap $f$, the integral of the inverse $z$th power of
the parenthesized gain is therefore bounded by $D_{ij}/(z-1)$
where
\[
 D_{ij}=\frac{fs}{B-1}
 \left(1+\frac{2C}{z-2}+\frac{2C^2}{(z-2)(z-3)}\right).
\]
Indeed extend the integral to infinity and integrate each monomial
against $(1+t)^{-z}$ by parts. A public low may be an actual high.
In that case the gain relative to $b/B$ is $B$, at least the
displayed parenthesized gain since $0\le w\le h<1$. Thus the same
bound holds without identifying the two records.

Let $P$ be the greedy high operator of Section~\ref{s11} with all discounts
one and caps $f(h-l)$, and $F$ multiplication by $D$. Round both
tables up to multiples of $10^{-20}$. The file
\texttt{check\_suffix\_rates.py} constructs four positive vectors
$v_{jk}$ for $j,k\in\{0,1\}$ and verifies all inequalities
\[
 P v_{jk}\le v_{0j},\qquad Fv_{jk}\le L v_{1j},
 \qquad 0<L<z-1.
\]
Here the vector index zero denotes the high operator. To reproduce
the witnesses the program makes a fixed number of rational updates
and rounds proposed coordinates upward. Only the final inequalities
are used. Starting with a constant multiple of any witness dominating
$\mathbf1$, induction on the bits bounds the weighted conditional
moment for a word with $n_0$ public lows by
$K_0(L/(z-1))^{n_0}$. The constant $K_0$ can be taken as the largest
witness entry divided by the smallest. This estimate is uniform in
the entering state and the previous history.

For length $d$ use score
$P_i(w)=B^{z(d-n_0)}((z-1)/L)^{n_0}$. It is nondecreasing in
the high bits provided $B^z L\ge z-1$, and the complementary
product is $[B^z(z-1)/L]^d$. These are rational scores.
The telescoping factor for a $q$-draw row contributes
$(r\rho/\beta^{q+1})^d$ in the error sum. Substitution in Section~\ref{price}
therefore gives the rate
\[
 \frac{\frac12\log(B/Z^2)+
  [\frac12\log((z-1)/L)-\log(r\rho/\beta^{q+1})]/z}
      {\log r}.
\]
The checker bounds it below using the positive series for
$2\operatorname{arctanh}((x-1)/(x+1))$ after reducing to
$1\le x\le2$, with the omitted terms bounded by a geometric tail.
The lower bound exceeds each corresponding entry of Appendix~\ref{data}.
We retain the original rates in Proposition~\ref{prop:growth}.

\begin{theorem}\label{th:composition}
For the rank selection of Section~\ref{app:joins}, the updates of
Section~\ref{sec:transition} and this subsection, and the common
price of Section~\ref{price}, the sum of transported scalar leaf violations
with any bounded terminal cost is $O(N^{-8000(G(t)-1)})$ at
$t=28.70257390$. This holds for every fixed physical tree with
the indicated branching, the fixed boundary repetitions and
ordinary path lengths of Section~\ref{sec:majority}, with quotes
and physical children independent of the analysis ranks.
\end{theorem}
\begin{proof}
Fix an output circuit and consistent demands from Section~\ref{app:labels}.
At every leaf orient the common price by its labels. Oriented lists
of \cite{hm} makes failure equivalent to a strict scalar violation.
Fix its first maximum-surplus slot as in Section~\ref{sec:majority}.
The root mass is $1/|S|\ge1/(2N)$. Child thresholds are
nondecreasing by construction, and the strict high sets include
the slot on every public high of a violating path. At boundary
frames the threshold and slot law pass through unchanged.

At the early stages the conditional rank density proved in
Section~\ref{app:joins} gives Appendix~\ref{moment} with
$c=(B-1)/(1-l)$ and $a=m_e$ there. The high payment is $u_e/u$
before taking the inverse power. The edge tests in
\texttt{priced.py} bound it with the stated discount and check
$M'_{ij}\le\gamma D_{ij}$ with $\gamma\le1.001^z$.
Section~\ref{sec:transition} then gives the early scores of
Section~\ref{price}. At later stages use the scores above. For either
sign the public words are fixed before integration and the score
product is bounded below by Lemma~\ref{lem:price}. Apply the single-slot
inverse power argument of Section~\ref{sec:majority} backwards.
The state scale ratios telescope within each stage, and the
initial factor $(2N)^z$ occurs once. Each ordinary row contributes
at most $r^d$ physical branches and return coefficients bounded
by a fixed factor times $(\rho/\beta^{q+1})^d$. Errors at the
boundary frames cost only fixed multipliers by
Lemma~\ref{lem:join}. Summing and using the downward rates gives
the asserted bound by Section~\ref{sec:majority}. All constants
are independent of the physical transcript.
\end{proof}

Computing the scores needs only rational comparisons. Per coordinate
there are $O(\log N)$ candidates and the operator dimensions are
fixed. Each application uses the same fixed table denominators,
so common denominators along a word have bit length $O(1+\log N)$
with schedule-dependent constants. A price selected coordinatewise
from the posted quotes inherits their range and height.

%% file: paper/labels_and_recovery.tex
\section{Efficient label computation}\label{s12}
\label{app:labels}
We give the label algorithm separately because the per-query bound
of the Labels lemma in \cite{hm} would exceed the final budget.
All logarithms in the construction of labels are to base two.
We cite the named lemmas in the version of \cite{hm} in the
bibliography. The files for Calibration for every compatible scaling
and Leading data are \texttt{main.tex} and \texttt{lp\_search.tex},
respectively. We use the former for arbitrary list answers satisfying
its compatibility inequalities.

\begin{theorem}\label{th:labels}
Use the skew spaces of Section~\ref{sec:recover} and the paired basis
of \cite{hm}. For a sequence of adaptive rational prices $Y$ with
$|Y_i|\le 2^{O(\mathfrak b)}$ and polynomial encoding lengths,
where $\mathfrak b$ is defined below, a deterministic
indexed algorithm answers a label query or interrupts its trial in
$\soft(N^5)$ operations. There are fewer than $D_*=\soft(N^2)$
interruptions, and total setup costs $\soft(N^{26})$.
For each output coordinate there is a fixed nonnegative circuit
support $S$ containing its true slot, entirely of one sign. In each
epoch there is a nonempty polytope $\mathcal Q_j\subset[1,R]^S$.
For every $a\in\mathcal Q_j$, every maximizer of
$\lfloor a_s\rfloor-Y_s$ on $S$ is labeled correctly at every query of
every completed trial of the epoch, with $Y_{(i,\sigma)}=\sigma Y_i$.
The integer comparison map of \cite{hm} applies to these polytopes.
All label operations preserve polynomial heights for rational inputs.
\end{theorem}

Use $E=40\lceil\log_2(4N+4)\rceil$, $e=2^{-E}$ and
$\eta=e/2^{\lceil\log_2(1024N)\rceil}$. Let $D$ be a sufficiently
large integer of order $N^2\log(2N)$ and $D_*$ a sufficiently large
fixed multiple of $D$. Take a power of two $h\ge 1024D/\eta$
with $\log h=O(\log N)$, $G=2^{100D}$, $H=hG$.
For an ordered cofactor list, let $k_s,\zeta_s$ be the order and
leading coefficient of a nonzero entry. For two entries of the same
list put
\[
 d=k_u-k_s,\quad y=\log|\zeta_s/\zeta_u|,\quad
 \Theta=-\log t,\qquad
 \ell_s-\ell_u=d\Theta+y+o(1).
\]
Here $\ell_s$ is the log magnitude of the actual cofactor.
All lists have one sign among their nonzero entries, by the column
counts of the two diagonal blocks. There are finitely many possible
minors, so every leading sign is valid and the last error is below
$\eta/4$ simultaneously for sufficiently small positive $t$.

\paragraph{Learning only on rejection.}
The seeds $v$ are proxies of rejected finite log ratios $y$.
Choose a cutoff $T=2^{C D_*^2\lceil\log_2(2D_*)\rceil^3}$ with
a sufficiently large fixed $C$. Store $y$ exactly as its ratio
when $|y|\ge T$, otherwise use a multiple of $1/h$ within $1/h$.
The computation by bounded doubling and a local series is detailed
below. A rejection will exclude
\begin{equation}\label{eq:seed}
 y=v^\top x+\epsilon_0,\qquad x\in\mathbb Z^s,\quad
 \|x\|_\infty\le4,\quad |\epsilon_0|\le12 ,
\end{equation}
where $s$ is the current seed count. Thus distinct subset sums of
the first $s\le D$ proxies differ by more than two, by considering
the newest differing seed. Their true sums differ by more than one.

For clarity, the dissociation count in \cite{hm} extends to ratios.
Multiply all $2^s$ subset products of absolute ratios by the same
product of all absolute denominators. Each resulting number is an
absolute polynomial value with degree at most $sN$ and coefficient
one-norm at most $[N!(2N+2)^N]^s$ in at most $N^2$ common variables
by Leading data. Sorted by magnitude each exceeds the sum of all
its predecessors, by the strict factor two. All $2^{2^s}$ subset
sums are different. Fixing the signs at the input, these are values
of integer polynomials with at most $(1+sN)^{N^2}$ possible monomials,
and coefficients bounded by $2^s[N!(2N+2)^N]^s$. Taking two
logarithms gives $s\le N^2\log(1+sN)+O(\log(2sN))$ for $s>0$.
This precludes reaching $D$.

\paragraph{One common encoding.}
Use Compressed logarithms of \cite{hm} on the original seeds with
parameter $D_*$ and Appendix~\ref{center} for the central point. Write
$V(a)=v^\top a$, $F(a)=\phi^\top a$ for the two evaluations,
$\mathfrak b=D_*^2\lceil\log_2(2D_*)\rceil^3$,
$V_*=2^{10\mathfrak b+1}$ and $R=V_*^2$. Interpret $\Theta$
as $V_*$ at the encoded evaluation. The finite forms below have
denominator $H$, seed coefficients of magnitude $2^{O(D)}$ and
constant term of magnitude $2^{O(D^2)}$ after clearing it.
Thus the comparison box of that lemma includes their signed sums
of polynomial length, the endpoint differences below and the extra
factor $2^{6D_*}$ used by Moving an integer comparison. A nonzero
coefficient of $\Theta$ has magnitude at least $1/2$ and dominates
at both evaluations, by taking $t$ sufficiently small in the proof.
At zero coefficient the comparison box preserves even equality.
Earlier forms are extended by zero coefficients on later seeds.
The choice of $t$ is for a finite transcript and never made by the
algorithm.

\paragraph{The finite comparison service.}
Section~\ref{app:lattice} treats finite prices
rounded individually to the nearest $1/h$. For a difference $P$
of two such finite prices the service either rejects as above or
certifies a common form with true and encoded values $g,f$.
For $A=E+12$ its alternatives are
\[
 y\le g,\ f-P\le-A;\qquad
 y\ge g,\ f-P\ge A;\qquad |y-g|\le 1/h .
\]
In the third case it supplies $f-P$ to within $4/h$ after clipping
to $[-A,A]$. Forms are for the analysis. A price has at most $n'\le4N$
finite coordinates, including both signs and copies. Write each
signed price as $k'_s V_*+r_s$ with $0\le r_s<V_*$. If
$|k'_s-k'_u-d|\le1$, the difference after subtracting $dV_*$
uses copies $r_i,r_i+V_*$. Add $d\Theta$ to the returned form.
Otherwise use $(d+1/2)\Theta$ for an upper bound when
$k'_s-k'_u\ge d+2$, and $(d-1/2)\Theta$ for the opposite case.
The encoded separation is at least $V_*/2$.
The $O(N)$ quotients and rounded prices cost $\soft(N\mathfrak b)$
by comparison with successive powers of two, since each quotient
has $O(\mathfrak b)$ integer bits. Only the remainders and their
shifted copies enter the finite service.

\paragraph{Compatibility without transitivity.}
Now use the original signed price difference $P_0=Y_s-Y_u$.
For a negative saturation insert the constraint
$g-(z_s-z_u)\le-E-1$ with $\ell_s-\ell_u\le g+\eta$.
Reverse the pair for a positive saturation. In the local case round
the reported value to the $\eta$ grid to obtain $a$ and impose
$|g-(z_s-z_u)-a|\le2\eta$. Use saturation also when the absolute
rounded value reaches $E+4$, in the corresponding direction.
The errors $2/h$ in prices, $4/h$ in the report and $\eta/2$ in
rounding ensure feasibility at $f,Y$ in all cases. In the local case
$|\ell_s-\ell_u-g|\le\eta$. In these formulas $g,f$ include the
leading term. Use the same unknowns $z_{(i,\sigma)}=\sigma z_i$
for the entire query. Since each comparison has one sign, this is
a system of difference constraints. Every simple cycle has at most
$N$ edges and retains its nonnegative length at the true evaluation.
Consequently a common solution exists, by shortest paths from a new
source. The argument applies to every prefix of the query.

Select a winner $u$ by a tournament, using the sign of $a$ locally
and deterministic tie breaking. Each defeated entry exceeds its
winner in scaled log magnitude by at most $3\eta$ at any solution.
Compare each other entry again with $u$ and include those constraints.
No positive saturation against $u$ is possible since the excess is at
most $3N\eta$. Return list data $\omega_u=0$, $\omega_s=-E-1$ on
negative saturation and $\omega_s=\min(a,-\eta)$ otherwise.
If the minimum changes $a$, the true scaled difference lies between
$-4\eta$ and $3N\eta$. Otherwise its local error is at most $3\eta$.
Hence with $\delta_s=(\ell_s-z_s)-(\ell_u-z_u)$,
\[
 |\delta_s-\omega_s|\le3e\quad(\omega_s\ge-E),\qquad
 \delta_s\le-E+2e\quad(\omega_s<-E).
\]
This is exactly the hypothesis of Calibration for every compatible
scaling. Apply its basis construction and the projector tests of
Labels in \cite{hm}. In particular a visible circuit slot, of
magnitude at least one third of the maximum, has the correct label.

\paragraph{From labels to demands.}
Use subspace duality as in Witnesses from one signature in \cite{hm}
to choose a nonnegative circuit through the true side of the coordinate.
Minimal support places it in one factor. Eventual minor signs fix its
support $S$. Write $g_i^S$ for its log magnitudes. At a wrong label
$i\in S$ add all constraints
$z_i^\sigma-z_l^\sigma\le g_i^S-g_l^S+3/2$ for $l\in S$, where
$z_i^\sigma=\sigma z_i$. They would imply visibility since
$2^{-3/2}>1/3$. In the variables $\sigma z$ a negative simple cycle
uses exactly one new edge into $i$. The negative of the remaining
path length is a form $\Pi_{il}$ satisfying
\[
 \Pi_{il}(v,\Theta)>g_i^S-g_l^S+3/2,\qquad
 \Pi_{il}(\phi_j,V_*)\le Y_i^\sigma-Y_l^\sigma .
\]
Retain witnesses from completed trials through epoch $j$, evaluated
at its current encoding. Intersect $[1,R]^S$ with all inequalities
$a_i-a_l\le\Pi_{il}(\phi_j,V_*)-5/4$ to define $\mathcal Q_j$.
Each simple cycle before the box is strictly positive at the true
evaluation, hence at the encoded one, as it uses at most $N^2$
comparison edges. Shortest distances have range $O(N^{O(1)}V_*)<R-1$
and can be translated into the box. Flooring a difference of two
coordinates introduces error strictly below one. Thus a wrong label
has strictly smaller surplus than slot $l$ for every such floor.

The endpoint proof in Demand polytopes of \cite{hm} now applies.
Add the box edges to a zero vertex. The endpoints of a coordinate
or difference come from simple paths with at most two box edges,
$O(N^2)$ comparisons and half-integral leading coefficients of
magnitude $O(N^3)$. Use $V_*/2$ as the middle unit in Moving an
integer comparison. The top scale $R$ still dominates every allowed
multiple of the middle unit. Old paths persist with new evaluations.
These are precisely the sign, path and distortion requirements of
that lemma. Its conclusion is used in Section~\ref{app:carry}.

\paragraph{Cost outside the finite comparisons.}
The paired minors have degree at most $2N$ by Leading data.
At each of $2N+1$ integer sample points compute a whole cofactor
list at once. If the fixed $j-1$ columns on the first $j$ rows
have deficient rank all answers vanish there. Otherwise normalize
a left null vector by one nonzero signed cofactor and multiply it
by every candidate column. This also handles $j=1$ with the empty
minor one. Elimination and multiplication cost $O(N^3)$ per point.
Rational interpolation of all entries costs at most $O(N^4)$ per
list. The $\soft(N)$ lists, $\soft(N)$ dyadic solves of cost
$O(N^4)$ each and the common projector fit $\soft(N^5)$.
For each of $N$ label tests, scan the $O(N)$ inequalities at each
of $O(N^3)$ iterations and read the selected projector column
by index in $O(N)$ scalar accesses. This preserves the original
trajectory and common denominator. Sampled elimination uses ratios
of minors, interpolation has polynomial-height coefficients, and
the bounds include interrupted prefixes. Together with the next
subsection this proves Theorem~\ref{th:labels}.
\subsection{Shared computations for all cofactor lists at a price}
\label{app:lattice}
We prove the finite comparison guarantee in Section~\ref{app:labels}.
All preprocessing below is fixed during an epoch. The computation
for a price is shared by its lists, including lists chosen after
earlier answers. Set
\[
 B=2^D,\quad H_0=2^{4D},\quad \delta=2^{-20D},\quad
 C_*=2^{64D^2},\quad T_0=2^{66D^2}.
\]
Take a power of two $16n'\le b\le32n'$ and write $\tau=1/b$.
Use the LLL inequalities and nearest-plane rounding as in Decoder
and Moving an integer comparison of \cite{hm}. A reduced basis
has size coefficients bounded by $1/2$ and consecutive orthogonal
lengths decrease by at most a factor $\sqrt2$. The first vector
is within $2^{(r-1)/2}$ of the shortest length in rank $r$, by
projecting a shortest vector onto its last nonzero orthogonal
direction. All length tests below can use squares.

\subsubsection{A chain of primitive sublattices}
Start with $L=\mathbb Z^s$. At a step write $S=\operatorname{span} L$,
let $b_1,\dots,b_l$ be the current reduced basis, and put
$X=\max_i|V(b_i)|$, zero at rank zero. We keep a prefix ending at
the last orthogonal length at most $4D$, or the empty prefix if
there is none. Thus the retained orthogonal lengths lie between
$2^{-D/2}$ and $4D2^{D/2}$, and $\|b_i\|\le H_0$. Back substitution
gives $|V(b_i^*)|\le(3/2)^{i-1}X$ on the orthogonal vectors, whence
$\|P_Sv\|\le H_0X$. Stop when $X\le128C_*$. Otherwise approximate
$u=P_Sv/X$ in $S$ by a rational $\tilde u$ to Euclidean error
$\delta/(2C_*)$. Bisect the coordinates of the projection using
linear sign tests and project back onto $S$. Here
$1/H_0\le\|u\|\le H_0$.

For powers of two $1\le C\le C_*$ reduce the lattice
\[
 \mathcal A_C=\{(q\tilde u-z,q/C): q\in\mathbb Z,\ z\in L^*\},
\]
where the dual is relative to $S$. Call a scale successful if the
first length is at most $\delta$. At one this fails since nonzero
dual vectors have norm at least $1/H_0$. At $C_*$ it succeeds by
the determinant $1/(C_*\det L)$ and the LLL determinant bound
$2^{D/2}C_*^{-1/(D+1)}<\delta$. Bisect exponents retaining opposite
outcomes at the ends until $C/2$ fails and $C$ succeeds. Monotonicity
of the implementation is unnecessary. Orient the first vector to get
\[
 1\le q\le C\delta,\quad\|qu-z\|\le2\delta,\quad
 g_0=\gcd_i |z^\top b_i|\in[1,q],\qquad \mu=g_0X/q>128/\delta .
\]
Indeed $q=0$ is excluded by the dual bound, and at a maximizing
basis vector $z^\top b_i$ equals $\pm q$ by integrality.
Reduce a full basis of $L\cap z^\perp$, writing the result as
$t_1,\ldots,t_{l-1}$. Its retained prefix of length $p$ defines
$L^+$ for the next step. Kernels and basis prefixes are primitive
in the preceding lattice. Each step drops rank.

\begin{lemma}\label{lem:digits}
Over the chain $\sum\log_2 q\le34D^2$.
\end{lemma}
\begin{proof}
Write $\lambda$ for the successful first length. Failure at half
scale and stretching by at most two imply that the shortest length
at success exceeds $\delta 2^{-D/2-1}$. Set $d=l-p$ and
$\theta=\det L^+/\det L$. The sublattice of $L^*$ perpendicular to
$L^+$ has determinant $\theta$, by extending a basis of $L^+$ and
dualizing its orthogonal quotient. Adjoin $(\tilde u,1/C)$ to this
sublattice at last coordinate zero. Its height is at most
$\lambda/q$ since $z$ belongs to that sublattice. Applying the
shortest-vector volume bound in rank $d+1$ (or Minkowski on a cube)
and the full LLL approximation gives
\[
 \lambda\le 2^{D/2}\sqrt{d+1}(\theta\lambda/q)^{1/(d+1)} .
\]
Using the lower bound yields $\log_2 q\le\log_2\theta+30Dd$.
The determinants telescope from one to at most $H_0^D$ and the
rank drops sum to at most $D$.
\end{proof}

\subsubsection{Encoding a scale by the original seeds}
At each step let $K=\lceil q/g_0\rceil 2^{18D}$ and let $L_0$
be the largest $r$ with $B^r\le2n'K+2$. For
$d=G/b$ and $d=GB^r$ for $0\le r\le L_0$, round
$(0,Cdg_0/q)$ by nearest plane in
\[
 \mathcal A_C^*=\{(\xi,C(n-\tilde u^\top\xi)):
                    \xi\in L,\ n\in\mathbb Z\}.
\]
This identity follows by pairing with the defining generators.
Use the reversed dual of the reduced basis. Its orthogonal lengths
are reciprocal to the original ones in reverse order, by triangular
factorization. The original lengths exceed $\delta 2^{-D-2}$
by the lower bound in Lemma~\ref{lem:digits} and the consecutive
length inequality. Hence the rounding error is at most
$M_0=2^{23D}$. With $V(b_\star)=\pm X$ let
$c_d=n\operatorname{sgn}(V(b_\star)) b_\star-\xi$. We obtain
\[
 \|\xi\|\le M_0,\qquad
 |V(c_d)-d\mu|\le XM_0(1/C+\delta/(2C_*))\le2M_0\delta\mu .
\]
Since $|d|g_0/q\le G2^{22D}$, we have $|n|<2^{125D}$
and $\|c_d\|_\infty<2^{130D}$.

For $W=V,F$ put $t_r(W)=W(c_{GB^r})/G$ and
$s(W)=W(c_{G/b})/G$. At $V$ each approximation error after
division by $G$ is at most $2^{-96D}\mu$. Consequently with
$\epsilon=2^{-70D}$ the inequalities
\[
 |t_{r+1}-Bt_r|\le\epsilon t_0,\qquad
 |bs-t_0|\le\epsilon t_0,\qquad t_0>64\,2^{20D}
\]
hold at $V$, hence also at $F$ by clearing denominators in the
comparison box. Define $\mu'=t_{L_0}(F)/B^{L_0}$.
Working down from the highest block gives
$|t_r(F)-B^r\mu'|\le\epsilon t_0(F)/(B-1)$ and
$|s(F)-\mu'/b|\le2\epsilon t_0(F)/b$. This direction of recursion
avoids an error increasing as $B^{L_0}$.

Represent an integer by signed base-$B$ digits, using one sign for
all its digits. For $c$ equal to the difference of two such integers
of magnitude at most $2n'K+2$, or $\pm K$, plus a correction in
$[-1,1]\cap b^{-1}\mathbb Z$, define $T_W(c)$ by combining the
corresponding $t_r(W),s(W)$. Keep the actual two digit strings
when taking a difference. There are $O(D)$ blocks in total by
Lemma~\ref{lem:digits}. Summing the preceding errors times the
digit bounds gives
\begin{equation}\label{eq:bothscales}
 |T_V(c)-c\mu|<\tau\mu/100,\qquad
 |T_F(c)-c\mu'|<\tau\mu'/100 .
\end{equation}
The combined numerator vector over $G$ has norm in each coordinate
below $2^{135D}$. No new independent scale enters a demand edge.

\subsubsection{Coordinate computations before requests}
For each price coordinate $p_i$ maintain an integer prefix $a_i$,
initially zero. For each normal block precompute a lift $h_r\in L$
with $z^\top h_r=g_0 B^r$ using Bezout coefficients, and reduce
modulo the full kernel basis by nearest plane. For each deleted
direction $j=l-1,\dots,p+1$ precompute $B^r t_j$ reduced modulo
$t_1,\dots,t_{j-1}$ for $0\le r<24$.
Each lift has projection at most $DH_0$ on the next retained space
and on every later one, since its retained orthogonal coefficients
are at most $1/2$. There are fewer than $200D$ blocks by the digit
bound. At every step entry, including the terminal one,
\begin{equation}\label{eq:project}
 \|P_S a_i\|\le200D^2 B H_0<2^{7D}.
\end{equation}

At each entry sort the $a_i$ in each seed coordinate separately.
Split at consecutive gaps greater than $J=2^{10D}$. Give equal
group numbers to identical tuples of component identifiers.
Within a group $\|a_i-a_j\|_\infty\le(n'-1)J$.
Also sort the residual prices $r_i=p_i-F(a_i)$ and split at gaps
greater than $2K\mu'$. In each residual group subtract its minimum
and divide by $\mu'$. Cut the circle of fractional parts at the
midpoint of a largest empty arc. Subtract integers $k_i$ to put
the remainders in this common length-one interval, using a cut in
$[0,1)$. Then $|k_i|\le2n'K+2$ and within the group
\[
 R_{ij}=r_i-r_j,\quad k=k_i-k_j,\quad
 d=R_{ij}/\mu'-k,\qquad |d|\le1-1/n'.
\]
Update each prefix by the normal lifts for its $k_i$. Next process
the deleted directions in descending order. Apply the same circle
cut to the numbers $-\langle a_i,t_j^*\rangle/\|t_j^*\|^2$ for all
coordinates, and add the deleted-direction lifts for those integers.
Their magnitudes are below $B^{24}$ by \eqref{eq:project}, the
deleted length $>4D$ and the bound $1/2$ on each already added
lift's coefficient in this direction. Store the pre-update records
for use below. Do this for every coordinate regardless of future
requests.

\subsubsection{Tests and protection against false rejection}
Test coordinate group equality at each visited entry, rejecting
on inequality. For the queried pair let $a=a_i-a_j$ and $Y=y-V(a)$.
In the following table an upper test at $c$ means $Y\le T_V(c)$,
a lower test means $Y\ge T_V(c)$. A passing upper test returns
$W(a)+T_W(c+\tau)$ at the two evaluations, a lower test returns
$W(a)+T_W(c-\tau)$. In the bounded-power implementation below
the upper threshold including $V(a)$ is rounded down and the lower
one up. Use reflection (exchange the two coordinates and negate
the comparison) for the negative separated cases.
\begin{center}\small
\begin{tabular}{llll}
\toprule
Case & Upper & Lower & Neither passes\\\midrule
Different residual groups, $R_{ij}>0$ & $K$ & --- & reject\\
Same group, $d\ge4\tau$ & $k+\tau$ & $k+1-\tau$ & reject\\
Same group, $|d|<4\tau$ & $k-1/2$ & $k+1/2$ & continue\\
\bottomrule
\end{tabular}
\end{center}
By \eqref{eq:bothscales} the true bound moves outward by at least
$.98\tau\mu$. On the encoded side the first case has $R_{ij}>2K\mu'$.
In the second the two separations in units of $\tau\mu'$ are
at least $2-.01$ and $b/n'-2-.01$. In the last they are at least
$b/2-5-.01$. All exceed the required cutoff after rescaling.
These statements apply even without a witness.

Suppose now that \eqref{eq:seed} holds. Maintain $w=x-a\in L$.
Initially this is automatic. By \eqref{eq:project},
$\|w\|\le4\sqrt D+2^{7D+1}<2^{9D}$, so no component group test
can fail. With the integer $m=z^\top w/g_0$ we have
\[
 |m|\le(qH_0+2\delta)2^{9D}/g_0<K/4,\qquad
 |Y-m\mu|\le2\delta\|w\|\mu+12<\tau\mu/100 .
\]
Thus in the first case the upper test passes, and in the second
$m\le k$ or $m\ge k+1$ guarantees a pass. Continuing in the third
requires $m=k$. The margins for the compulsory passes exceed one,
so integer tightening is harmless. The normal lifts therefore put
$w$ in the full kernel whenever a witness continues. At a deleted
direction $j$ the coefficient of $w$ on the last orthogonal vector
is an integer. It differs from the difference of the two numbers
being rounded by at most $4\sqrt D/(4D)<1/n'$. The common cut
gives an integer difference within $1-1/n'$ of the same number,
so the integers coincide. The lift difference removes exactly this
coefficient, leaving $w$ in the preceding prefix. This proves the
invariant at the next entry.

At termination repeat the component test and accept only if
$|Y|\le T_0$, with the same optional inward integer rounding.
For a witness $|Y|\le128C_*H_0\,2^{9D}+12<T_0-2$, so this cannot
reject it. For any acceptance use $W(a)+e'$ where $e'$ is $Y$
rounded to the $1/h$ grid. The actual algorithm needs only a
clipped approximation of $e'-R_{ij}$ at the terminal residuals.
All forms now have the coefficient bounds of Section~\ref{app:labels}
by the component test and \eqref{eq:bothscales}.

\subsubsection{Arithmetic, heights and work}\label{sec:labelcost}
A rejected ratio can be classified by repeated squaring from two,
stopping when the power exceeds the ratio and its reciprocal or
reaches $2^T$. The largest exponent generated is at most
$2(1+|y|)$. For a small seed recover the integer part by the same
ladder and use a local logarithm to error $1/(4h)$ before rounding.
For $1\le t'\le2$ this uses
$2\sum_{j<J}w^{2j+1}/(2j+1)$, $w=(t'-1)/(t'+1)$, divided by
the corresponding approximation at two. The tail is bounded by
$3(1/3)^{2J+1}$, so $J=O(\log h)$ suffices. Registration occurs
only on interruption.

\paragraph{Before a large seed.}
All true seed values are explicit rationals. Choose $Z$ as the
next power of two above $16D(\max_i|v_i|+10)+4A+40$, using zero
for an empty maximum. Reject $2^y$ outside $(2^{-Z},2^Z)$, which
excludes \eqref{eq:seed}. Form $2^Z$ by squaring. Its bit length
is polynomial on rational input since the seed ratios have polynomial
height. Represent a threshold by
\[
 u=qZ+r+\alpha,\quad q,r\in\mathbb Z,\quad 0\le r<Z,\quad
 0\le\alpha<1,\qquad (q,r,\alpha,2^r).
\]
Addition and subtraction use one carry or borrow per field and
multiplication or division for the power field. Intermediate
exponents have magnitude at most $2Z+1$. For $q=0,-1$ compare
$2^y$ with $2^r$ or $2^r/2^Z$ to test against the floor. For other
$q$ the range decides the test. Add one for a nonintegral ceiling.
Prepare static terms in this format, and multiply by digits by
doubling. Only additions of previously prepared fields are needed
per visited step of a pair.

At the terminal entry prepare $U_i=V(a_i)+p_i-F(a_i)$ in the same
format from scratch in $\soft(D^2)$ operations per coordinate.
For $u=U_i-U_j$ the desired quantity differs from $y-u$ by at
most $1/h$. When $|u|\ge2Z$ clip directly. Otherwise form
$2^y/2^{\lfloor u\rfloor}$ with a bounded number of field operations.
Compare to $2^{\pm(A+4)}$ and, in the local range, normalize by
powers of two and use the series above, subtracting $\alpha$.

\paragraph{After a large seed.}
For rational input a registered ratio has log magnitude at least
$T$, so $T$ itself is bounded by a polynomial in the input length.
All required seed exponents, including those of the sign queries
of Compressed logarithms, are bounded by $T$ on increasing $C$
in its definition. Small seed contributions after clearing $h$
are ordinary integer powers of two with exponents bounded by
a polynomial in $T$. Precompute the monomials for $H V$ on each
lift and for $H T_V$ on each scale block. Apply digit powers to
these static terms, adding logs by multiplication. Compare with
$(2^y)^H$, computed once per ratio in $O(D)$ operations.
For the terminal local value round each $r_i=p_i-F(a_i)$ to
$1/h$ in $\soft(D^2)$ steps per coordinate and store
$2^{H(V(a_i)+\operatorname{round}_h r_i)}$.
Here $\operatorname{round}_h$ denotes nearest-grid rounding.
Division of the powered ratio by the corresponding quotient gives
the exponential of $H$ times the shifted residual. Compare against
powers for $\pm A$ and bisect the clipped residual on the $1/h$
grid, using the ladder of powers of $2^{H/h}$. The shift error,
report error and choice of $e'$ total at most $4/h$. The encoded
coordinates have magnitude at most $2^{O(\mathfrak b)}$ with
$\mathfrak b=D_*^2\lceil\log_2(2D_*)\rceil^3$.
Thus the cutoff exponent $C\mathfrak b$ chosen at the outset
also covers these last powers.
No power of a long prefix is repeatedly raised to a digit.

\paragraph{Setup accounting.}
We detail the integer size bound used when reducing the kernels.
For the row of integers $z^\top b_i$ choose a nonzero first entry
of absolute value $a$. Successively compute prefix gcds and vectors
realizing them. After each Bezout update reduce every coefficient
except the first modulo $a$, compensating in the first, so all
coefficients have $O(\log(2Dq))$ bits. For a new entry $c$ and
previous gcd $g$, the vector with last coefficient $g/\gcd(g,c)$
and earlier part $-c/\gcd(g,c)$ times the previous gcd vector is a
kernel generator. It extends the previous kernel basis since every
admissible last coefficient is a multiple of $g/\gcd(g,c)$.
This gives a full kernel basis with $O(D^2)$-bit entries.
Projection, dual basis and bisection of $\tilde u$ use determinants
of the retained basis with $O(D)$-bit entries, hence common
denominators of $\soft(D^2)$ bits. For the kernel's reduced basis,
the product of orthogonal lengths is $\det L\,\|z\|/g_0$
by the primitive normal formula. Each length is at least $2^{-D/2}$,
so all reduced vectors have $\soft(D^2)$-bit entries. Nearest-plane
lifts have this bound as well by the residual half-coefficients and
their prescribed normal or last component. Gram determinants of
prefixes divide the computations into rational operations with
polynomial heights. More explicitly, their bit lengths are
$\soft(D^3)$ by the minor bound, and back substitution for rounding
grows the bit bound by at most this much per direction.

Use the LLL cost in the Setup paragraph of \cite{hm},
\texttt{lp\_search.tex}. Rank and ambient dimension are $O(D)$,
and cleared input bit lengths $\soft(D^2)$ give $\soft(D^8)$
per reduction. There are $O(D)$ drops per epoch and $O(D)$ epochs,
with $O(\log D)$ scale trials per drop. At a drop, $O(D^3)$
linear sign queries suffice for the projection by bisection, each
using at most $\soft(D^3)$ operations by direct powering of $D$
terms. The remaining gcd, orthogonalization, lift and table
computations take at most $\soft(D^7)$ scalar instructions per drop
before charging integer divisions. Indeed Euclid uses $O(D^2)$
divisions per pair, updating $O(D)$ coefficients, and $O(D)$
targets use triangular solves and nearest plane on order $D$
matrices. Even $\soft(D^4)$ comparisons per floor give a total
$\soft(D^{13})$ over all drops. Appendix~\ref{center} covers the comparison
center and the other inherited preparations. Its sign queries can
also use direct powering term by term with one additional factor
$D$, still within $\soft(D^{13})$ overall. The total is
$\soft(N^{26})$.

\paragraph{Online accounting.}
Sorting component identifiers and recomputing encoded dot products
cost $\soft(n'D)$ per step. All normal quotients together have
$O(D^2)$ bits per coordinate by Lemma~\ref{lem:digits}, and each
deleted direction needs $O(D)$ bits. Extract these bounded digits
by comparisons. Each of $O(D)$ blocks updates a vector of length
$O(D)$ and its stored monomial or bounded-power representation in
$O(D)$ operations. For a deleted direction, compute the projection
coefficient by a dot product. Thus shared work costs $\soft(ND^2)$.
The $\soft(N^2)$ requests each use $O(D)$ steps and a constant
number of field accesses per step, including the retrieval of the
two precomputed digit sums. The total is $\soft(ND^2+N^2D)$.
The rational short values are linear combinations of stored data
with polynomial common denominator length. All exponentiations
have polynomial height in the respective branches. This completes
the finite comparison proof.
\section{Signature searches and exact LP recovery}\label{s13}\label{sec:recover}
\subsection{Reduction without basis selection}\label{reduce}
Write $B=[A;c^\top]$, with $M=m+1$ rows. Form $G=BB^\top$,
and denote its first $m$ rows by $F$ and its last row by $h^\top$.
Use the reduced problem
\[
                 \max_{z\in\mathbb R^M} h^\top z
                 \quad\text{subject to } Fz\le b.
\]
\begin{lemma}\label{lem:reduce} The two problems have the same attainable pairs
of left-hand sides and objective values. The reduction and lifting
cost $\soft(nM^{1.373}+M^{2.373})$ exact operations under the
matrix multiplication bound of \cite{hm}, with polynomial heights
for rational input.

\end{lemma}
\begin{proof} Since $u^\top Gu=\|B^\top u\|^2$,
$\ker G=\ker B^\top$. Taking orthogonal complements gives
$\operatorname{im}G=\operatorname{im}B$, without a rank assumption.
In particular $x=B^\top z$ realizes precisely the pair $Gz$.
This lifts primal feasible points and improving rays, preserving
each slack and the objective increment. If $F^\top y=h$, then
$G(y,-1)^\top=0$ in stacked-vector notation, hence $A^\top y=c$.
Likewise $F^\top y=0$ implies $A^\top y=0$. Thus dual feasibility,
objective equality, strict complementarity and Farkas negativity
are preserved. Projection onto the first $m$ coordinates of the two
images gives $\operatorname{rank}F=\operatorname{rank}A$, so the
support bound on a Farkas witness carries over unchanged.

Partition $B$ into $\lceil n/M\rceil$ blocks of $M$ columns, padding
the last with zeros. Sum the square Gram products of the blocks.
Use the fixed rational bilinear multiplication scheme in
\cite{hm}, file \texttt{pricing.tex}, lines 185 ff. If its block
size is $a$ and its rank is $r<a^{2.373}$, recursive padding to the
next power of $a$ and the recurrence
$W(k)\le rW(k/a)+O(k^2)$ give $O(M^{2.373})$ per product.
Moving data by scans at each recursion level introduces at most
polylogarithmic overhead. Summation costs $O(M^2)$ per block,
and applying $B^\top$ costs $O(nM)$ per lifted vector.

For rational data, a common input denominator can be taken as the
product of the input denominators. Its bit length is at most their
total bit length. Before the bilinear products, linear combinations
introduce at most one fixed common coefficient denominator per
recursion level. The products square the resulting denominator.
Recombination adds only logarithmically many further levels. At each
linear level the maximum absolute value grows by at most a fixed
factor, and block summation adds at most $\lceil\log_2 n\rceil$
bits. The same denominator argument applies to the final matrix-vector
products with polynomial-height witnesses. \end{proof}
We now isolate what the search must return. For a subspace
$E\subseteq\mathbb R^k$ put
\[
 \Sigma(E)=\{j:\exists x\in E,\ x\ge0,\ x_j>0\}.
\]
A signature records the membership of every coordinate. For a space
depending on a parameter $t>0$, the requested output is the common
signature for all sufficiently small positive $t$. No numerical value
of $t$ is supplied to the search. The following reduction follows
the skew lift of Hajiaghayi and Mittal \cite{hm}. We include its proof
to specify the exact guarantee needed of a modified search.

\subsection{The skew lift}
Given $C\subseteq\mathbb R^k$ and $i\in[k]$, let $e_i$ be the $i$th
unit vector and set
\[
 g=(t,t^2,\ldots,t^k)^\top,\quad K=g e_i^\top-e_i g^\top,\quad
 E_t(C)=\{(x,w+Kx):x\in C,\ w\in C^\perp\}.
\]
Swapping the blocks of $E_t(C)$ yields its orthogonal complement.
Indeed, skew symmetry annihilates the cross terms in the pairing
and the two spaces both have dimension $k$.

\begin{theorem}\label{thm:lift}
For all sufficiently small $t>0$, coordinate $i$ of the first block
belongs to $\Sigma(E_t(C))$ exactly when
$P=\{x\in C:x\ge0,\ x_i=1\}$ is nonempty. In that event the entire
first-block signature is the support of a unique minimizer of
$g^\top x$ on $P$. That support determines a one-dimensional
subspace of $C$.
\end{theorem}
\begin{proof}
For each $t>0$ positivity of $g$ makes nonempty sublevel sets on $P$
compact. There are finitely many vertices. For two distinct vertices
their objective difference is a nonzero polynomial, so a single
sufficiently small interval gives a strict ordering of all vertices.
A bounded optimal face is the convex hull of its vertices. Thus
there is one minimizer $x^*$ throughout this interval.

By linear programming duality for the equalities defining $C$ and
$x_i=1$, some $w\in C^\perp$ satisfies
$g+w-e_i g^\top x^*\ge0$. This is $w+Kx^*$.
Conversely any nonnegative lifted vector whose first block is positive
at $i$ can be normalized to $x_i=1$. Writing $y=w+Kx$, for every
$z\in P$ we get
\[
 0\le z^\top y=g^\top(z-x).
\]
Hence $x=x^*$. A nonnegative lifted vector with $x_i=0$ can be
added to the lifted optimum without changing the normalization.
Uniqueness forces its entire first block to vanish.

Finally, if the subspace of $C$ supported on the support of $x^*$
had dimension at least two, it would contain a nonzero $v$ with
$v_i=0$. Both $x^*+\epsilon v$ and $x^*-\epsilon v$ would belong to
$P$ for sufficiently small positive $\epsilon$, contradicting
extremality. If $P$ is empty the normalization itself rules out
membership at $i$.
\end{proof}

\subsection{A decision procedure for weak inequalities}
For $Hx\le h$ with $s$ rows let
\[
 C=\{(\alpha h-Hx,\alpha):x\in\mathbb R^d,\ \alpha\in\mathbb R\},
 \qquad i=s+1 .
\]
Search $E_t(C)$ first. If the distinguished coordinate occurs,
solve on the returned support with last entry one. The theorem
ensures a unique normalized vector, whose preimage gives a feasible
point. Otherwise search $E_t(C^\perp)$. Farkas' lemma gives a
nonnegative vector in $C^\perp$ with positive last coordinate, since
\[
 C^\perp=\{(y,-h^\top y):H^\top y=0\}.
\]
Normalization returns $h^\top y=-1$. If $J$ is the support of $y$,
then $\ker H_{J,:}^\top$ has dimension one. Each vector in that kernel
extends by its last coordinate to the restricted orthogonal space
in Theorem~\ref{thm:lift}. Consequently $|J|\le1+\operatorname{rank}H$.
All recovery solves use the original coefficients of the spaces,
independently of $t$.

\subsection{The three decisions}
Apply Section~\ref{reduce} first. In the following list $(A,b,c)$ denote the
compressed data. A search needs no information about feasibility,
rank, or strict complementarity in advance.
\begin{enumerate}
\item Decide $Ax\le b$. On failure return the Farkas vector.
Otherwise retain the recovered point.
\item Decide $Ad\le0$ and $c^\top d\ge1$. Success gives an improving
ray and the point from the first step. Any strictly improving
recession direction permits this normalization.
\item In the remaining case feasibility and boundedness imply the
existence of a strictly complementary optimal pair by the
Goldman--Tucker theorem~\cite{gt}. Solve the linear equalities
$A^\top y=c$ and $b^\top y=c^\top x$ by affine parametrization.
Write $s=b-Ax$. The inequalities are $s,y\ge0$ and $s+y>0$.
For an affine expression $f(v)=Lv+q$ put
$f^h(u,\alpha)=Lu+\alpha q$. Replace weak inequalities by their
homogeneous versions, require $(s+y)^h\ge\mathbf1$ and
$\alpha\ge1$. Scaling by the larger of one and the inverse of the
smallest strict slack gives feasibility in one direction. Dividing
by $\alpha$ gives the converse. Nonnegativity and objective equality
imply $s^\top y=0$, hence complementary slackness coordinatewise.
\end{enumerate}
There are at most six signature searches. The largest weak system
has $3m+1$ rows, giving lifted dimension at most $6m+4$ before
constant padding. The constant number of linear solves can use
ordinary elimination with deterministic nonzero pivot selection.
For rational inputs, clearing denominators and expressing the
elimination entries as ratios of minors gives polynomial bit height.
A constant number of such transformations preserves this property.

\subsection{Checking the result}
In original coordinates, accept an infeasibility witness only if
$y\ge0$, $A^\top y=0$ and $b^\top y<0$. Accept a ray only together
with a feasible point, $Ad\le0$ and $c^\top d>0$. For an optimal pair
check both feasibility systems and objective equality, and test
$b-Ax+y>0$ if strict complementarity is requested. The inequalities
$0\le y^\top(b-Ax)$ and weak duality prove soundness. These checks
cost $O(mn+m+n)$ exact operations. They detect an erroneous answer
but cannot guarantee that an answer will be found.

%% file: paper/main_proof.tex
\section{Proof of the main theorem}\label{s14}
\label{sec:majority}
There are three different indices in the correctness analysis.
The schedule index describes a depth range within a trial. An epoch
is a period during which the encoding of the input remains fixed.
A trial contributes one vote only upon completion. Keeping these
indices separate avoids multiplying the trial count by the number
of encodings.

\subsection{Summing a terminal error}
Write $x_i=X_i-X_{i-1}$ for the width increments and set
$k_i=\lceil x_i\log_{r_i}(4N)\rceil$ for fixed branching numbers
$r_i>1$. The number of descendants through stage $j$ lies between
$(4N)^{X_j}$ and $(4N)^{X_j}\prod_{i\le j}r_i$ if each level
branches fully. Thus integer depths affect only a constant factor.
One may find $k_i$ by comparing integer powers after clearing
the fixed denominator of $x_i$.

Let $z=8000$. Consider a finite tree whose terminal errors are
nonnegative measurable functions of a reference variable. Let
$\mathcal L_i$ denote the positive operator that sums integrated
contributions through stage $i$, including its branching factors.
We make the following sufficient condition precise. If the terminal
cost is bounded by $K(2N)^z$ and the successive stage bounds are
\[
 \|\mathcal L_i f\|_\infty
 \le K_i r_i^{-z k_i V_i}\|f\|_\infty,\qquad f\ge0,
 \tag{1}\label{eq:stage}
\]
then the root contribution is at most
\[
 K(2N)^z\prod_i K_i r_i^{-z k_i V_i}
 \le K 2^z4^{-zG(t)}\left(\prod_iK_i\right) N^{-z(G(t)-1)}.
\]
This follows by applying (1) from the last stage to the first.
The same conclusion holds if only the composed bound is available.
This distinction matters because the price in Section~\ref{price} compares
a product across stages and need not pass the comparison on each
individual stage. The constants may depend on the fixed schedule.
For any fixed power of $\log N$ multiplying this expression, the
result still tends to zero since $z(G(t)-1)>0$.

\paragraph{A direct sufficient condition for the composed bound.}
Fix an execution and a physical leaf before integrating. For a given
violating coordinate suppose its root mass is at least $1/(2N)$,
and that on the violation event its leaf mass is bounded below by
the product in Section~\ref{sec:transition} with the public word.
Because its leaf mass is at most one, for a single early stage of
length $k$ starting with mass $\mu_0$ we have
\[
 {\bf1}_{\rm violation}
 \le \mu_0^{-z}(g_{\rm start}/g_{\rm end})^z
 \frac{Z^{zk}}{A(w)^z}
 \prod_{w_e=0}q_e^{-z}\prod_{w_e=1}(u/u_e)^z .
\]
This follows by taking the inverse power of the lower bound on the
event. Outside the event the right side is nonnegative. For multiple
stages use the initial mass only once and multiply the remaining
factors. If the public words are fixed under integration and
the conditional measures satisfy Appendix~\ref{moment}, backwards integration
replaces the products of edge weights by $S_i(w_i)$, uniformly in
the incoming state. The same argument works with a fixed continuation
bound at the end of each stage. With the branch factors in Section~\ref{price}
this gives the early-stage contribution there.

\subsection{Fixing the violating coordinate before integration}
A physical leaf is specified by the successive child numbers in
the executed tree. Fix a consistent hypothesis with nonempty support
$S$, a completed execution, its labels, and one such leaf. The rank
variables used to analyze the tree do not enter the executed quotes
or the choice of child numbers. In particular the price rule in
Section~\ref{price} uses the public quotes and the fixed transfer operators,
never the realized rank path.

Write $a_s$ for a demand of the fixed hypothesis and $x_s$ for the
signed leaf price. Define $s_*$ to be the first maximizer on $S$ of
$a_s-x_s$. It is fixed before any rank integration. The threshold
$\tau$ can still depend on the entire rank path. For every such path,
\[
 \{\max_{s\in S}(a_s-x_s)>\tau\}
 =\{a_{s_*}-x_{s_*}>\tau\}.
\]
If $S$ is empty there is no violation. Suppose child thresholds are
nondecreasing and an ordinary step boosts precisely the coordinates
whose quoted surplus strictly exceeds its child threshold. On the
displayed event, whenever $Y_{e,s_*}\le x_{s_*}$ we have
\[
 a_{s_*}-Y_{e,s_*}\ge a_{s_*}-x_{s_*}>\tau\ge\tau_e .
\]
Thus the public record is bounded bitwise by the actual high record.
For a negative sign the comparison reverses in unsigned prices and
is exactly the second record of Section~\ref{price}. This argument permits
ties and uses no distributional independence. The hypothesis and
the demand must remain fixed on the path. A choice of demand after
observing ranks would require a different proof.

\subsection{Propagation of a deficit through a fixed tree}
Let a local bound use targets $T_j(w)$
through a term $\sum_j\int\lambda_j(w)T_j(w)\,d\pi_j(w)$, with
$\lambda_j\ge0$. Suppose the same inequality with actual child
scores holds before inserting their lower bounds. A child shortfall
bounded by $E_j(w)\ge0$ then costs at most
\[
 E_{\rm parent}=\sum_j\int\lambda_j(w) E_j(w)\,d\pi_j(w).
\]
This follows by subtraction and positivity. If a supporting line
multiplies a target by a further factor in $[0,1]$, the same error
bound remains valid. Fix the choice of supporting line using the
ideal targets before subtracting any errors.

At a boundary the map $v\mapsto\log((1+\exp v)/2)$ is increasing
with derivative in $[0,1]$. A decrease of $E$ in the log score
therefore costs at most $E$. A sum of such scores with individual
coefficients in $[0,1]$ incurs at most the sum of the deficits.
Induction on the finite tree now expands the root deficit as a sum
over physical leaves of iterated integrals. All summands are
nonnegative. The preceding choice of $s_*$ applies separately to
each summand. Branch counts must still be paid.

For six slots and
$\lambda\le\rho\beta^{-1}b^{-6}$, multiplying along $k$ edges
gives $(\rho/\beta^7)^k(g_{\rm start}/g_{\rm end})^6$ as an upper
bound. The ratio is bounded uniformly since $1\le g_i\le Z$.
Summing over at most $r^k$ leaves produces precisely the factor
$(r\rho/\beta^7)^k$ of Section~\ref{price}. Fixed repetition counts at a
fixed number of boundaries contribute only a constant. These
estimates explain the dependence on arity. Applying them to other
arities requires their own return coefficients.

If the resulting root error is $o(1)$ uniformly in the execution,
a baseline error score $c_0>a$ may be reduced to $c=(c_0+a)/2$
for all sufficiently large dimensions. A uniform floor $-a$ then
leaves the fixed positive gap required below. Establishing the
local score inequalities before substitution and the uniform floor
for the implemented rows remains essential.

\subsection{A deterministic majority lemma}
Fix one output position. The evidence for this position must be
measured against a single reference throughout the completed trials.
The next lemma isolates the exact quantitative statement required
from the history argument. It allows different references for
different positions.

\begin{lemma}\label{lem:majority}
Let $T$ be odd and let $F$ be the number of erroneous votes among
$T$ completed trials. Suppose there are $J$ epochs and a real score
$Q$ satisfying
\begin{align}
 Q&\ge cF-a(T-F)-\delta T-
       H\left(J+T/L_b\right),\label{eq:lower}\\
 Q&\le U+J V,\label{eq:upper}
\end{align}
where $c>a\ge0$ and all loss terms are nonnegative. Write
$\Delta=c-a$. If $\delta+H/L_b\le\Delta/4$ and
$T>4[U+J(V+H)]/\Delta$, the majority is correct.
\end{lemma}
\begin{proof}
An erroneous majority implies $F\ge T/2$. Then
$cF-a(T-F)\ge\Delta T/2$. Combining the inequalities gives
$\Delta T/4\le U+J(V+H)$, contrary to the strict choice of $T$.
\end{proof}

\paragraph{One way to obtain the upper bound.}
For a common finite measure $\mu$ let $l_j$ and $h_j$ be the
integrals of log weights at the beginning and end of epoch $j$.
If $Q=\sum_j(h_j-l_j)$, $h_J-l_1\le U$, and
$h_j-l_{j+1}\le V$ at every change of encoding, then
\[
 Q=h_J-l_1+\sum_{j<J}(h_j-l_{j+1})\le U+(J-1)V .
\]
The initial entropy cost is incurred once. A new measure chosen
separately in each epoch would invalidate this cancellation unless
the change of measure were also controlled.

\paragraph{One way to obtain the lower bound.}
Suppose each completed trial earns at least $c$ on an error and at
least $-a$ otherwise, before debiting the approximation and boundary
losses. Partition completed trials within each epoch into consecutive
blocks of length $L_b$ and at most one incomplete block. If the loss
per block is bounded by $H$, their aggregate loss is bounded by
$H(J+T/L_b)$. A further loss of at most $\delta$ per completed trial
gives \eqref{eq:lower}. This argument requires a floor for every
completed trial, including those casting a correct vote.

\subsection{Trial count and interruptions}
For the ratio proxies of Section~\ref{app:labels} use
$D_*=C_D(N+1)^2\lceil\log_2(N+2)\rceil$ with a sufficiently
large fixed integer $C_D$.
Suppose $J\le D_*+1$, $V=O(D_*)$, $U=O(\mathfrak b+\log(2N))$,
$\mathfrak b=\soft(D_*^2)$ and $H=O(\log^2(2N))$.
With a fixed positive gap $\Delta$, take $\delta\le\Delta/8$ and
$L_b\ge8H/\Delta$. The least odd integer above
\[
 C_T(N^4+\mathfrak b+D_*^2)\lceil\log_2(2N)\rceil^2
\]
then suffices for a large fixed $C_T$, by Lemma~\ref{lem:majority}.
The same uniform choice works for all coordinates. This reasoning
does not multiply the cost by the number of positions.

If each interruption consumes one new proxy, at most $D_*$ attempts
are interrupted. They supply no votes. Restoring the last committed
state by undoing a log of writes costs at most a constant times
the number of writes, provided each old value is saved before
overwriting and the log is read in reverse. Newly learned proxies
must be kept outside the reverted state. Counting each interrupted
attempt at full price still gives $\soft(N^4)$ attempts.
\subsection{Assembly of the algorithm}\label{sec:application}
\textbf{Dimension reduction.} Stack $c^\top$ below $A$ to form $B_0$.
Compute the Gram matrix $B_0B_0^\top$ and optimize over its image
as in Section~\ref{reduce}. This preserves all three certificate types with
at most $m+1$ reduced variables, even at deficient rank.
Appendix~\ref{center} replaces the repeated slack optimizations in \cite{hm}
by a single rounded ellipsoid run per stage. This bounds the original
preparation work independently of the new pricing operations.

\textbf{Algorithm.} Use Theorem~\ref{th:labels} and the
grid posting rule of Section~\ref{sec:calibration}. Implement
the ordinary and boundary calls in Section~\ref{app:joins}
with the updates in Section~\ref{s7} and Section~\ref{app:last}.
Use the order in Section~\ref{app:events}, full bins for $k\ge6$
and deterministic compact witnesses for S5. Restart interrupted
trials and take the coordinatewise majority of the scalar sign
votes from completed trials.

\subsection{Proof of Theorem~\ref{th:main}}
\begin{proof} Theorem~\ref{th:labels} supplies consistent integer
demands. Start each block from its product of old gap measures.
Lemma~\ref{lem:events} constructs the tables from past cuts.
Lemma~\ref{lem:round} gives the tests for Theorem~\ref{thm:attempt}
on those tables. Thus each new event has the asserted mean and
registered cuts, inductively by the replay rule of Section~\ref{app:blocks}.
Theorem~\ref{thm:calibrated}
then supplies the ordinary local integral on the nominal draws.
Theorem~\ref{th:blocks} bounds the record losses and
Lemma~\ref{lem:carry} permits changing demands between epochs.
Section~\ref{app:joins} supplies the ideal root gap.
Theorem~\ref{th:composition} and Proposition~\ref{prop:growth} make the integrated
error vanish. Apply Lemma~\ref{lem:majority} with the remaining
fixed gap and the trial count of Section~\ref{s14}. For the finitely many
smaller reduced dimensions one may enumerate independent column
supports in the standard-form feasibility tests of Section~\ref{s13}.
Theorem~\ref{thm:lift} and the three decisions in Section~\ref{sec:recover}
recover an exact certificate. Including retries, each row costs
$\soft(N^{4+X_i+k})$ by Section~\ref{app:rounds}. The setup and history
costs of Section~\ref{app:labels}, Section~\ref{app:carry}, Section~\ref{app:blocks} are smaller. Section~\ref{app:events} bounds
heights across calls. Lift the output and add the front-end
cost. No success estimate for shorter runs enters. \end{proof}
\subsection{One execution on a fixed number of tapes}\label{sec:execution}

We specify the implementation for the sequential model. The
indexed constructions above serve as intermediate algorithms.
The tape version uses the same numerical parameters but can make
different pricing decisions. In particular, none of the arguments
below require the two algorithms to produce the same votes.

\paragraph{State of a search.}
Use the scalar tapes of \cite{hm}, including their simulation of
polylogarithmically many logical streams and sequential sorting.
A record of fixed arity contains a bounded number of scalar fields
and short discrete indices. Sort an occurrence list by the index
of the scalar it needs and merge with its source stream. Repeat
a source item for all matching requests and sort back by occurrence.
This costs the sum of the two lengths up to logarithms. We use
this operation on current tables only. Old histories instead use
Appendix~\ref{tapes}.

Keep one permanent seed stream, the current encoding and its
static centers, completed trial streams, and a separate stream for
each open call. Within a call keep the entrance data of a pending
post separate from its child's work. There are $O(\log N)$ open
calls. Each class has logarithmically many merge levels per open
call and only a fixed number of disclosure levels. Sort workspaces
are reused. Thus all stream counts, including simultaneous
recursion stacks of Lemma~\ref{tape:auction}, are polylogarithmic.
Position a suspended input at its current head until resumption.
A pass that needs the beginning again pays for rewinding.

\begin{lemma}\label{lem:runprice}
At an executed probe the sequential algorithm produces the
alternatives of Theorem~\ref{thm:attempt} within $\soft(N^{P_i})$
local work, apart from the separately amortized archive work of
Proposition~\ref{tape:budget}. The assertion includes a prefix
terminated by a label rejection, for which no completed update
is required.
\end{lemma}
\begin{proof}
At block entry choose the full old partition for the unmodified
rows, the widened partition for Lemma~\ref{tape:trim}, or the
visible partition of Section~\ref{tape:delay}. In every case the
entry law used for pricing is the product-gap law summed over
descriptors. Induct on the chronological list of reads, events and
returns for this class. At a read the only changes since entry
are the factors of its short block and the affine exits on its
stack. After subdivision, these are scalar functions of the
fresh cell, by Section~\ref{app:events}. At a return, combine the
top factor with its parent by the prescribed affine map. The
extra disclosure discounts are above the short block and never
alter a read inside it. A group of short trials retains the
bottom product until the group ends. Thus the replay in
Section~\ref{app:blocks} computes the current virtual distribution
even if earlier prices depended on all preceding reads.

List the signed slot tuples and pivot possibilities in nested
order. The number of indices, counting the birth level, is
$\soft(N^{q+1})$. Generate products of index ranges by repeated
sequential enumeration. Each tuple has a fixed number of axes,
so the Cartesian refinement over polylogarithmically many new
tests per axis also has this cost up to logarithms. Use the
pullback order in Appendix~\ref{tapes}, first for the fresh cells
and then for their bin subdivisions. Sum sample weights by sorting
on oriented pair and value. The second round of queries is
determined after this sort. Apply the menu construction of
Lemma~\ref{lem:events} by joining endpoints to ordered auxiliary
tuples. There are $\soft(N^{P_i})$ rows including all patterns.
Each pattern uses a constant-size system. Keep each row with
its bid vector and its original identifier throughout the attempt.

Here are the operations within one auxiliary round.
\begin{enumerate}
\item At a signed row select by Lemma~\ref{tape:select}. Form the
protection points of Section~\ref{part:fill} by sorting the full
law once per pair type. Apply the radius calculation only to this
protection list, the original endpoints and the selected walls.
Keep protection walls of zero observation weight in the radius
calculation. Omit them from the weighted medians and conflict
tests of Lemma~\ref{lem:align}. Their deletion still constrains
inactivity. If the positive list is empty return zero shift.
An identically zero self-comparison is resolved by priority and
requires no edge. This leaves exactly the positive observations
used to charge a failed jump.
\item Aggregate the diagonal weights and each field by sorting
the selected occurrences by coordinate. Compute the radius
scores for all dyadic candidates by scans. The comparison with
the capped integer $z$ in Section~\ref{part:trajectory} uses a
binary search on a polynomial range. Keep the earliest and latest
deletion information per axis by a merge after each step. The
alignment passes in Appendix~\ref{tapes} apply to the current
test only. The reverse graph in the large-movement proof is
an analysis device. The algorithm tests the previous direction
on the present axes by a scan.
\item At a crossing, write endpoint and activity streams in time
order. For each center group form the two factors of
Section~\ref{part:fill} by joining that stream to each side
label. Each time and label entry uses constantly many comparisons
and polylogarithmic work for the grid probabilities. Replicating
the stream costs the sizes of the two rectangular factors.
Sort the packed product entries back to the full rows. Compute
hulls and bin fees by ordered axis scans and join the sums once
to the full table. At a terminal rejection use the single
full-table pass of Lemma~\ref{lem:round}.
\item At S5 use the simultaneous selection in
Section~\ref{cost:winner} followed by Lemma~\ref{tape:auction}
on $\soft(N^3)$ copies. No signed fill is used. For either kind
of row group by the key of Section~\ref{cost:defer} only after
attaching the pivot-specific masses. Each of $O(N)$ ascent
iterates uses $\soft(N^q)$ work. Keep the iterates and their
scores for the pending feedback. Register the retained keys
by Section~\ref{cost:reg}. For the posting graph, $O(N)$
Bellman--Ford passes over $\soft(N^2)$ arcs suffice, with distance
joins by vertex on each pass.
\end{enumerate}
All these costs fit $P_i$ since $q+1\le P_i$ and the selected
table and alignment bounds are those of Sections~\ref{part:fill}
and~\ref{part:smallpricing}. In particular, the full law is never
scanned once per field evaluation. Multiplicative updates and
normalization need only full-table scans per auxiliary round.
The numbers of rounds and corrections are polylogarithmic.

The full-menu test, true charge and comparison in
Lemma~\ref{lem:round} therefore use the same trajectory. An
auxiliary round changes only the auxiliary weights. A correction
changes the virtual law and starts a new menu. A post suspends
the ascent records until the child returns. At that return this
activation has undergone no update in the child. Use the same
grouped table and iterate list to minimize over the actual
feedback and append the retained event. This proves the mean
bound at the next step of the induction. At exhaustion there
is no suspended post. Price labels are handled below. All scans
on a stopped execution are prefixes of the charged operations.
\end{proof}

\begin{lemma}\label{lem:runlabel}
The bounds and conclusions of Theorem~\ref{th:labels} hold for
the sequential label implementation on this execution.
\end{lemma}
\begin{proof}
At a rejection append exactly the ratio that failed. Before a
large seed, stop the doubling ladder at the first power beyond
both orientations of the ratio or at the cutoff. After a large
seed, that seed witnesses the polynomial height allowance for
the cleared powers, as in Section~\ref{sec:labelcost}. Recompute
the chain for the enlarged seed list only after closing the old
epoch. The LLL reductions use the sequential bound of \cite{hm}.
The workspace and floor accounting in Appendix~\ref{tapes} costs
at most $\soft(D^2D^7(D^3+D^4))=\soft(D^{13})$ over the search.
Here the two outer factors of $D$ count encodings and rank
drops, respectively. All sign bisections are included.

More explicitly, produce each lift first as a coefficient vector.
In the small-seed branch evaluate its rational linear form and
convert the integer part by a descending power ladder, keeping
the fractional remainder as a scalar. In the large-seed branch
evaluate the cleared monomial once by signed powering of the seed
ratios and multiplication. The coefficient bit bound is
$\soft(D^2)$ per seed. Thus even a separate traversal of the
$D$ seeds per lift takes $\soft(D^3)$ arithmetic steps, before
the workspace charge, and there are $O(D)$ lifts per chain.
Tag the resulting scalar fields by their consuming block. No
lookup by the value of a digit is used.

At a price, read the blocks in order. For a base-$B$ digit, use
$O(D)$ doublings or squarings and additions or multiplications
on the stored scalar fields. Updating a vector by this digit is
one pass of $O(D)$ scalar operations, using the digit itself as
a scalar. The total cost for all coordinates is $\soft(ND^2)$
including extraction by Lemma~\ref{lem:digits}. In particular
maintain the running powered evaluation of the prefix by the
same lift updates. Recomputing its full monomial from all seed
exponents at every entry is unnecessary. Generate the terminal
powers of the rounded residuals once per coordinate.
The summary scans of Appendix~\ref{tapes} now answer the
$\soft(N^2)$ adaptive comparisons in $\soft(N^3D)$ operations.
The ordering and rejection decisions agree with the finite
comparison proof for these same prices.

The sampled cofactor elimination, interpolation and synchronized
projector iterations in Appendix~\ref{tapes} use $\soft(N^5)$
operations. They leave the independent stopping times and the
comparison witnesses unchanged. Consequently the dissociation
and demand arguments of Section~\ref{app:labels} apply to this
sequence of requests. The setup and online exponents follow
from $D=\soft(N^2)$.
\end{proof}
\subsection{Proof of Theorem~\ref{th:sequential}}\label{sec:runproof}

\begin{proof}
Use the reduction of Lemma~\ref{lem:reduce}. For each reduced
signature problem run the tree of Section~\ref{sec:application}
with Lemmas~\ref{lem:runprice} and~\ref{lem:runlabel}. Use full
comparison bins at every signed stage, including \texttt{c7} and
S7, and the deterministic compact witness at S5. We give the order
of the inductions because the visible cuts can change the prices.

\paragraph{Forward evolution.}
At the start of an epoch the permanent state consists of the
accepted votes, the learned ratios and the transported centers.
An initial trial uses the product prior of
Section~\ref{app:carry} on surviving classes and the uniform
initialization at each reset. Within a trial, decide block and
packet boundaries from the scheduled tree. Pad skipped probes by
identity operations for these counts. At each read form the
virtual law of Lemma~\ref{lem:runprice}. Apply Lemma~\ref{lem:round}
to the menu for that attempt. The current-mean inequality holds
before looking at any future demand. Inductively it holds through
all corrections, including those preceding a post. For the post
use the minimizing index only after the actual child feedback
has been computed. There is no extension of a tentative history
past its rejection.

For a full block the mass proof of Theorem~\ref{th:blocks}
now applies. On widened histories it applies on the new partition
by Lemma~\ref{tape:trim}. In a disclosure call apply the virtual
mean argument within the block but apply the actual mass bound
only at the outer exit, by Lemma~\ref{tape:compare}. In particular
we never use pointwise domination of a hidden entry law by its
visible prior. The corresponding unfinished prefix has the extra
log bound in that lemma. Its outer call ends before a completed
trial can vote. A reset replaces the return by one at that exit
and its class is absent from subsequent carried weight. The
surviving classes use neither reset nor disclosure. Their final
covering only decreases the exit weights. This proves the
polynomial class bound needed for every change of encoding.

\paragraph{Commit and interruption.}
On completion append the vote and commit the trial's batches.
If a comparison rejects, retain the new seed, discard all
tentative streams, and close any short trial group at its last
committed prefix. Only the old encoding is used for this closure.
Use its final covering and then map the centers to the new
encoding. No unfinished call contributes a factor to the next
epoch. The group discount is charged once, including at the
last epoch. This also covers an epoch with no completed trial.
All decisions up to this point depend only on the input and
the executed computations.

\paragraph{Backward estimate on this transcript.}
Fix a position. Lemma~\ref{lem:runlabel} supplies its fixed
support and the consistent demand polytopes. Apply
Lemma~\ref{lem:carry} to the committed histories just obtained.
Choose the demands for each epoch before integrating any rank.
At a probe the marked true draws use the incoming slot law and
the marks determined by the parent test. They do not use the
virtual sampling probabilities. The bin menu was fixed for the
whole attempt, so the representation of these draws in
Lemma~\ref{lem:events} is common to all its rounds. At S5 this
is the simultaneous choice after the sequence of deterministic
keys is known. The rowwise regret bound is valid for this choice.
Thus Theorem~\ref{thm:attempt} gives the correction credit for
these demands. Exhaustion uses that credit alone. On a post
Theorem~\ref{thm:calibrated} applies to the actual feedback and
the same independent nominal draws. The protected-prefix
argument requires only the retained comparisons at the posted
price. Lemma~\ref{lem:runprice} supplies these even when the
visible gaps have changed.

Apply the ordinary score implication of Section~\ref{s7} with
the capped transports of Section~\ref{s10}. Use the same
conditional rank selection for the success and failure terms.
The rank kernels may depend on the fixed prices. The bounds
on their densities and on the transported relative and absolute
masses hold for every such past. In particular they apply at
the ordinary ancestors selected by scheduled size in
Appendix~\ref{tapes}. Charge the short-block discount inside
its affine exit. Charge each additional disclosure discount
only at its own exit, on the product already containing the
modified child returns. Widen only after the last read of the
affected subtree and compare with its immediately preceding
return. This orders the debits without charging an earlier
discount twice. All changed affine exits retain their floors.

For precision, first fix the finite boundary repetitions and
the positive slack of Lemma~\ref{lem:join}. Allocate less than
one quarter of the permitted local deficit to widening, dividing
by the public class and level counts as in
Section~\ref{hist:loss}. Increase the short-block logarithmic
power and then its constant to put the block debit below a
second quarter. The strict decay margins of
Section~\ref{tape:delay} and the strict reset margins make
the remaining two debits smaller than a quarter each for all
sufficiently large $N$. These choices do not alter a stage
width. Trial-group costs and epoch-end covering are instead
charged to the aggregate allowance of Lemma~\ref{lem:majority}.
Use the fixed nominal measure of Lemma~\ref{lem:join} at the
root, omitting exactly the publicly reset classes.

The physical leaf and its maximizing slot are now fixed
independently of the analysis ranks. The complementary estimate
of Theorem~\ref{th:composition} applies to these quotes, regardless
of whether the indexed algorithm would have made the same ones.
By Proposition~\ref{prop:growth} the resulting uniform shortfall
is $o(1)$. Reduce the ideal failure credit by at most half its
gap above the unconditional floor cost. The upper score from
Lemma~\ref{lem:carry} and lower score from Lemma~\ref{lem:join}
now satisfy Lemma~\ref{lem:majority}, with the quartic trial
count chosen for this reduced gap. Apply the same argument
separately at every position of the same completed trials.
The decisions of Section~\ref{sec:recover} therefore recover
one of the asserted certificates.

\paragraph{Costs and heights.}
The $\soft(N^4)$ attempts include every interrupted prefix
by Lemma~\ref{lem:runlabel}. Each stage contributes at most
$\soft(N^{4+X_i+P_i+2\nu})$ by Lemma~\ref{lem:runprice} and
Proposition~\ref{tape:budget}. The $O(1)$ extra label calls per
probe fit since $P_i\ge5$. Merging committed data is charged
to completed records per level. A rejection pays only for the
tentative streams it has written and one epoch change. Across
the entire search, the setup, center mapping and static packing
costs have exponents at most $26$, $24.265$ and $22.265$,
respectively. These are aggregate charges. The fixed number
of stages and signature problems adds a constant factor.

The extra streams copy or reorder existing scalars. Packed
access has polynomial height by \cite{hm}, and each new
discount has polynomial bit length because its defining
exponent is polynomial. The stored learner factors use the
rounding of Section~\ref{app:events}. In particular no temporary
cell normalization is recursively substituted into the next
stored factor. The product argument of Section~\ref{app:carry}
applies to the altered exits as well. The lattice height bounds
apply separately in each encoding since the permanent seeds
come from original minors. This gives polynomial heights on
rational inputs. For bounded reduced dimensions use the same
finite support enumeration as in the indexed proof. Add the
streamed Gram computation and lifting of Section~\ref{reduce}
to obtain the stated bound.
\end{proof}

%% file: paper/appendices.tex
\section{Constructing the comparison center in one run}\label{center}
We use the polytope in the compressed-logarithms lemma of \cite{hm}
after equality elimination. Write $D=D_*$, $b_0=\mathfrak b=
\soft(D^2)$ and $q=\soft(D^4)$. In $d\le D$ free coordinates let
$K=\{x:\sigma_i(x)\ge0,\ 1\le i\le q\}$, with affine slacks of
coefficient height at most $8b_0$ bits. From that lemma, $K$ lies
inside the origin-centered ball of radius $R=2^{5b_0}$ and contains
a ball $U$ of radius $r=2^{-20b_0}$ on which every slack is at least
$2^{-b_0-2}$. We can enlarge $b_0$ to exceed
$10\log_2(2Dq)$ without changing its order.

\begin{lemma}\label{lem:center} A point $x_0\in K$ on the $2^{-50b_0}$ grid
can be found in $\soft(D^9)$ exact operations such that every
affine $f\ge0$ on $K$ satisfies $f(y)\le(4q+1)f(x_0)$ for $y\in K$.

\end{lemma}
\begin{proof} For $d=0$ take the unique point. For $d=1$ intersect
the intervals and take the midpoint, whose slacks are at least half
their maxima, followed by the final rounding below. Assume $d\ge2$.
Set $P(x)=\prod_i\sigma_i(x)$ and $P_*=\max_K P>0$.
Suppose $P(x)\ge7P_*/8$ at a feasible point. For each $j$ and $y\in K$,
affinity gives
\[
 P_*\ge P((1-1/q)x+y/q)
 \ge (1-1/q)^{q-1}P(x)\frac{\sigma_j(y)}{q\sigma_j(x)} .
\]
For $q>1$ the power is at least $1/e$, and for $q=1$ use the
definition directly. Hence $\sigma_j(y)\le(8e/7)q\sigma_j(x)$.
Taking $y\in U$ bounds $\sigma_j(x)$ below by $2^{-b_0-2}/(4q)$.
Rounding $x$ to the stated grid changes each slack by at most
$d2^{-42b_0}\le\sigma_j(x)/8$. Since $64e/49<4$, the rounded point
satisfies $\sigma_j(y)\le4q\sigma_j(x_0)$. Consequently
$x_0+(x_0-y)/(4q)\in K$. Applying $f$ proves the desired inequality.

\textbf{Search.} Start with $E(c,H)=c+H^{1/2}\mathbb B$,
$c=0$, $H=R^2I$. At each of $T=2000d^2 b_0$ iterations, if any
$\sigma_i(c)\le0$, take $g=\nabla\sigma_i$ for the first such index.
This vector is nonzero by strict feasibility on $U$. Otherwise record
the center with largest product so far and set
$g=\sum_i\nabla\sigma_i/\sigma_i(c)$. A zero gradient here certifies
a maximum by concavity of $\log P$, so we may stop.
For nonzero $g$ keep $g^\top(y-c)\ge0$. Return the best recorded
center, rounded as above. Neither logarithms nor $P_*$ are evaluated.

\paragraph{Rounding and cost.}
The ideal update, writing $v=Hg$ and $s=g^\top v$, is
\[
 c'=c+\frac{v}{(d+1)\sqrt s},\qquad
 H'=\frac{d^2}{d^2-1}\left(H-\frac{2vv^\top}{(d+1)s}\right).
\]
In unit-ball coordinates aligned with the cut, a retained point with
first coordinate $t\in[0,1]$ has new squared norm at most
$1+2(d+1)t(t-1)/d^2\le1$. The axial and transverse radius factors
are $d/(d+1)$ and $d/\sqrt{d^2-1}$. The log volume ratio is
$\tfrac d2\log(1+1/(d^2-1))+\tfrac12\log((d-1)/(d+1))
\le d/(2(d^2-1))-1/d\le-1/(3d)$.

Take $\delta=2^{-100b_0}$ and $\lambda=1/(100d^2)$.
Round $c'$ and $(1+\lambda)H'$ entrywise to this mesh, preserving
symmetry, and add $d\delta I$ to the latter. The entrywise error has
operator norm at most $d\delta$, so the new shape satisfies
$(1+\lambda)H'\preceq H_+\preceq(1+\lambda)H'+2d\delta I$.

Suppose no recorded point reaches the target. For a maximizer $x_*$
and $\eta=1/(16q)$, the ball $(1-\eta)x_*+\eta U$ has radius
$a=\eta r$ and product at least $(1-\eta)^qP_*\ge15P_*/16$.
Every cut retains this ball by feasibility or the tangent inequality
for $\log P$. Inductively the ideal ellipsoid contains it, so
$H'\succeq a^2 I$ by directional widths. Now
$\sqrt d\delta/a\le\lambda/4$ and $2d\delta\le\lambda a^2$.
Since $(1+\lambda/4)^2\le1+\lambda$, the rounded ellipsoid covers
the ideal one. Its extra volume factor is at most $(1+2\lambda)^{d/2}$.
Thus $T$ steps shrink volume by at least the factor
$\exp(T/(4d))>(R/a)^d$, a contradiction.

Even after success, $\|H_+\|\le e^{2/d^2}\|H\|+2d\delta$ and the
center moves by at most $\sqrt{\|H\|}/(d+1)+\sqrt d\delta$ per step.
All grid values therefore have $O(b_0)$ bits. Binary comparisons
using signs and squaring round the radical without a square-root
oracle. The gradient and product are recomputed from grid data, so
their rational heights stay polynomial. Each step costs
$O(qd+d^2 b_0)$, giving the claimed bound. \end{proof}

Back-substitution uses the original common denominator. The signs
and later-stage restrictions are inherited from $K$. With the other
preparation costs of \cite{hm}, \texttt{lp\_search.tex}, lines
1490--1518, the maximum per stage is now $\soft(D^{11})$.
At most $D$ stages cost $\soft(D^{12})=\soft(N^{24})$ for $D=\soft(N^2)$.
\section{A sufficient local bound for the transfer arrays}\label{moment}
This appendix specifies precisely what a transition argument must
supply before Theorem~\ref{th:product} can be applied. Fix the past and a parent
state $i$. On an edge to $j$, suppose a rank $w$ has subprobability
density at most $f$ on $(l,h]$ with $l<h<1$. Assume that a low step
has weight at most $Q(w)^{-z}$ where
\[
 Q(w)\ge 1+\min\{a,c(h-w)\},\quad
 a>0,\quad c>0,\quad z=8000 .
\]
Put $s=\min\{a,c(h-l)\}$. The weighted mass on this edge is bounded by
\[
 f\left(\frac{1-(1+s)^{1-z}}{c(z-1)}
         +(h-l-s/c)(1+a)^{-z}\right).
\]
Indeed, substitute $v=h-w$ and integrate $(1+cv)^{-z}$ on
$[0,s/c]$. The remaining interval is either empty or has constant
bound $(1+a)^{-z}$. In particular, suppose the rank law before the choice of mechanism
is dominated by $f\,dw$. If the second mechanism pays at least
$1.001$ before taking the inverse power, then for $a\le0.001$ its
weight is at most $(1+a)^{-z}$. This is bounded by the same
integrand at every rank. Hence even a rank-dependent choice between
the mechanisms obeys the displayed integral estimate. This reasoning
requires domination of the common rank law.

A separate inequality is useful when changing a record. With mass
cap $M'_{ij}$, $\gamma>0$ and
$D_{ij}\ge M'_{ij}/\gamma$, the definition of $T_1$ gives
$T_1v\le\gamma T_0v$ for $v\ge0$ since $H_{ij}\le1$.
By order preservation and homogeneity, changing a single zero to
one increases $S$ by at most this factor.

For a high transition suppose raw masses $p_j$ sum to at most one
and obey the stated caps. Suppose also the weight on edge $ij$ is
at most $H_{ij}$. For any nonnegative continuation bound $v$ the
conditional contribution is at most $\sum_j p_jH_{ij}v_j\le(T_1v)_i$.
The low counterpart is immediate by summation when $D_{ij}$ bounds
the full weighted edge mass. Iterated conditioning from the last bit
to the first then bounds a fixed record by $S(w)$: the terminal
vector is $\mathbf1$, and at each step the bounds hold uniformly
for every history reaching its parent state. Theorem~\ref{th:product} now applies
to the pair of records without an independence requirement.

Section~\ref{app:joins} gives the conditional density for the
specified rank selection. Theorem~\ref{th:composition} applies the
payment estimate on the resulting paths.
\section{Activation fees and gain increments}\label{fees}
\begin{table}[H]
\centering
\caption{Actual activation fees and additive credits in the failure
profile. The two right columns are exact scaled integers.
The original fee is retained in the success chord.}
\small
\begin{tabular}{lrrrr}
\toprule
Stage & $q$ & $k$ & $10^{11}\psi'$ & $10^{14}\Delta$\\
\midrule
\csname @@input\endcsname paper/calibrated_rows.tex
\bottomrule
\end{tabular}
\end{table}
\section{Stage data and alternative trial counts}\label{data}
The labels in the first column are the parameter identifiers used by
the checker. Each decimal in the table is exact. The last column
gives cumulative widths at $t=28.70257390$.
\begin{center}
\small
\begin{tabular}{lrrr}\toprule
Stage & $P_i$ & $V_i$ & $X_i$\\\midrule
\csname @@input\endcsname paper/rows.tex
\bottomrule\end{tabular}
\end{center}
Define $G$ by the sum in Section~\ref{rates}. At the two consecutive grid
points the sign is determined by rational arithmetic. The script
\texttt{schedule.py} obtains the price and rate rows from the supplied
witnesses and recomputes both sums directly. This tests the grid
claim independently of the formula used to solve for $t_*$, while
sharing the same rate-generation code.

\[
 G(28.70257390)-1=\frac{776144037}{2\cdot10^{18}},\qquad
 G(28.70257389)-1=-\frac{2667275531}{2\cdot10^{19}}.
\]
\subsection{What changes with fewer trials?}\label{short}
Fix the same schedule and write $C=t-4=24.70257390$. If the number of
root trials is $\widetilde\Theta(N^p)$, the tree costs $\soft(N^{C+p})$.
To see which other terms compete, put $X=C-5-2\nu$, $d=12.264$ and
$\mu=8.265$. The table gives upper exponents in the short-address model.
\begin{center}
\begin{tabular}{lrr}
\toprule
Operation & Exponent & At $p=2$\\ \midrule
Tree execution & $C+p$ & 26.70257390\\
Setup & $26$ & 26\\
Archive remapping & $X+p+5$ & 26.70257370\\
Archive merging & $X+p+4$ & 25.70257370\\
Initial transfer & $p+\mu+12$ & 22.265\\
Source reevaluation & $p+\mu+8$ & 18.265\\
Static dyadic trees & $2p+\mu+6$ & 18.265\\
Prediction and quantiles & $p+d+12$ & 26.264\\
Batch completion & $p+d+6$ & 20.264\\
LP overhead & $9$ & 9\\ \bottomrule
\end{tabular}
\end{center}
Each difference from the tree exponent is affine in $p$. Checking $p=2$
and $p=4$ therefore suffices on $[2,4]$. The remapping term is closest,
with slack $2\nu$. A cost below degree 27 requires $p<2.29742610$.

\paragraph{Why the fallback still matters.}
For a short run, check an optimal primal--dual pair, a Farkas certificate,
or a feasible point and improving ray against the original data. Restart
the fallback from scratch if verification fails. With $p=2$ the combined
estimate, writing $I$ for the restart indicator, is
\[
 \soft\!\left(nM^{1.373}+N^{26.70257390}+I N^{28.70257390}\right).
\]
A separate short-tree design costs $\soft(N^{24}+N^2T(N^{10}T+N^6))
=\soft(N^{26})$ for $T=N^7$. Neither design guarantees acceptance on
every input. For the reduced trial schedule the unresolved step is to
bound the cumulative prediction loss on uncovered bits tightly enough
to preserve a correct majority for every output position.

%% file: paper/tapes.tex
\section{A fixed number of sequential tapes}\label{tapes}

We compare with the LP conventions of \cite{hm}, Section 10 and
Appendix D. A move between adjacent records is charged. Their
tape simulation lemma interleaves $h$ logical sequential tapes at
cost $\soft(hT)$ for $T$ logical steps. It applies below with
$h=\operatorname{polylog}(N)$. It does not provide a simulation of
$T$ arbitrary addresses in that time. We give separate bounds for
the two uses of storage that require different treatments.

\subsection{Selection with inverse polylogarithmic error}

\begin{lemma}\label{tape:select}
The conclusion of Lemma~\ref{lem:switch} holds with the same
asymptotic table size and work on a fixed number of sequential
tapes, including the split for $k=6$.
\end{lemma}
\begin{proof}
The partitions, rounding, cloning and incidence lists are obtained
by sorting on group, name, bin and occurrence indices. Equal
records have distinct position indices. Each conditional bin
partition needs two scans, one for total weight and one for cuts.
Propagate the assigned bin to each occurrence by sorting back.
Rounding a probability times $L_o$ uses binary search over
$[0,L_o]$. Vertex copies are assigned by incidence rank within a
chunk. All these passes have total length $\soft(N^k)$.

Replace the greedy coloring in Section~\ref{sec:selection}.
Keep its $m$ families, degree $D=N^2$, $p$ vertices and $L_o$
occurrences. Fix $\epsilon=\lambda/128$, decreasing $\lambda$
to at most one. Take the smallest power of two $H\ge D$.
The coloring lemma of \cite{hm}, \texttt{pricing.tex},
label \texttt{pc:hash}, applied to the incidence groups gives
\[
        \sum_{v,c} n_{vc}^2
        \le\sum_v(d_v+d_v(d_v-1)/H)\le4m L_o.
\]
Each incidence group contains each occurrence at most once.
Delete an occurrence in all families if any endpoint has
$n_{vc}>D_0=\lceil4m/\epsilon\rceil$ in its color. At most
$\epsilon L_o$ occurrences are deleted by summing $n_{vc}^2/D_0$.
The uniform law on survivors differs by at most $2\epsilon$
in absolute mass sum. Sorting suffices to mark the deletions.

Let $L_s$ be the number of survivors. Normalize each surviving
color adjacency matrix by $D_0$. Its norm is at most one by
the row and column sum bounds. Apply the trace argument of
Section~\ref{sec:selection} to the normalized matrices with
$j=\lceil\log_2(2p)\rceil$. Take
\[
 T=\max\{1,\lceil(8pjHD_0/(\epsilon L_s))^2\rceil\}.
\]
This is polylogarithmic since $pD/L_o$ and $1/\epsilon$ are.
Give each selected occurrence mass $H/(TL_s)$ per selection.
The bilinear error for unit bounded functions is at most
$8pjHD_0/(L_s\sqrt T)\le\epsilon$ against the survivor law.
Testing constant functions bounds the normalization error by
another $\epsilon$. Thus deletion and selection cost at most
$4\epsilon$, within the allowance of Lemma~\ref{lem:switch}.
The support count is at most $TpD_0$. The original probability
rounding and the final comparison sandwiches are unchanged.

For a trace step clear the common denominator $HD_0$. Compute
the matrix powers one block at a time by the packed product of
Section~\ref{cost:winner}. Sorting the two inputs by their shared
index allows a scan of the packed columns and rows. Extract the
output digits in descending order and sort by their two indices.
Join this stream with the incidence list by block and vertex pair,
then sum by color. Include empty colors with score zero before
choosing a minimum. A second pass updates the chosen entries.
There are $\soft(N^{k-4})$ blocks of order $O(N^2)$ and only
polylogarithmically many products and passes. Each scaled entry
has polylogarithmic bit length before packing. Packed lengths are
polynomial. This gives the claimed sequential bound.
\end{proof}

\paragraph{Field, fill and projected ascent.}
For each field evaluation sort the selected table by each position
in turn to attach coordinates and labels. Compute contributions
row by row and sum by coordinate with another sort. The same
operation on the grouped table of Section~\ref{cost:defer} computes
the projected ascent, including its supergradient. There are
$\soft(N^2)$ field evaluations on $\soft(N^{k-2})$ rows and
$O(N)$ ascent steps on $\soft(N^q)$ keys. Each term fits
$\soft(N^k)$. For the batched fill, sort the rectangular factors
by time within each group, perform the same packed product and
join to the original rows by label. The work is the sum of the
three rectangular array sizes up to logarithmic factors, as in
Section~\ref{part:fill}. These counts assume that the centers,
active sets and fresh cell table have already been produced.

\subsection{Quantiles from a sequential archive}

\begin{lemma}\label{tape:raw}
Suppose a class has $\soft(N^2)$ directions, at most $L$ old
cuts per direction and $\soft(1)$ fresh intervals per direction.
Include the static prior cuts in $L$. For cuts with
$b=\soft(N^4)$ integer bits, the old interval masses and the
samples of Section~\ref{cost:clip} can be obtained on sequential
tapes in
\[
                   \soft(N^6+N^3\sqrt L)
\]
operations per probe, with $\soft(N^6)$ amortized packing work
per dynamic update. Static preprocessing costs $\soft(N^6 L)$.
\end{lemma}
\begin{proof}
Maintain sorted immutable batches, one per occupied binary level,
with uncommitted levels separate. Store one field per cut including
multiplicity by repetition, its residue and a tie index. Shift
signed keys to be nonnegative. Delimit directions by a directory
of $\soft(N^2)$ short entries, scanned on each pass.
There are $F=\soft(N^2 L)$ fields in all. At a single search
depth expose all comparison requests in a batch at once.
The number of requests $Q$ is $\soft(N^2)$ since the number
of conditional samples per direction is polylogarithmic.
Choose the public field width at least $Q$ and at least the
required encoding length, still $\soft(N^4)$.

Apply Packed access, part (b), of \cite{hm}, \texttt{histories.tex},
to each occupied batch. Its bound $\soft(\sqrt{Fb}+Qb)$ gives
the displayed cost. A rank in the union follows by parallel binary
search in every batch. For selection use the weighted middle keys
of Section~\ref{cost:agg}, sorting them by direction and value
to compute all pivots in one pass. In each direction a constant
fraction of the active range is eliminated per round. Sorting by
request index restores the association after each lookup. Left
and right ranks distinguish repeated values. Thus prefixes, the
two adjacent gap ends and the inverse queries require only
polylogarithmically many dependent rounds. The clipped formula
uses the stored residues. A binary merge unpacks, sorts and packs
each field in $\soft(b)$ work per level. New dynamic entries
number $\soft(N^2)$ per update, proving the amortized estimate.
\end{proof}

\paragraph{Where the bound fits.}
For the implementation in Section~\ref{app:blocks}, a surviving
class has at most $\soft(N^{4+X_i})$ dynamic cuts per direction.
Its static family has size $\soft(N^{10.265+4})$ per direction.
For a class restarted at the root only the current trial is
needed, giving $\soft(N^{X_i})$ cuts and a uniform prior.
The two cases are bounded by $L=\soft(N^{\ell_i})$ with
\[
 \ell_i=
 \begin{cases}
 \max\{14.265,4+X_i\},&X_i\le12.264,\\
 X_i,&X_i>12.264 .
 \end{cases}
\]
Here the displayed formula tests a class at the far end of its
stage. For a uniform bound on the whole stage maximize the same
piecewise expression over $0\le l\le X_i$ in place of $X_i$.
In particular a class on the near side of the cutoff can have
more old cuts than one on the far side. Its service estimate is
at most $3+(4+12.264)/2=11.132$. This is covered in the first
thirteen rows. Every later stage starts beyond the cutoff.
Fixed repetitions and
rounding the depths multiply the counts by constants. The
$\soft(N^2)$ static builds over all epochs cost at most
$\soft(N^{22.265})$. This accounts for constructing the packed
lists from supplied centers. The final seven rows give
\begin{center}
\begin{tabular}{lrrr}
\toprule
Row & $X_i$ & Service budget $P_i+2\nu$ & Archive estimate\\
\midrule
\csname @@input\endcsname paper/tape_rows.tex
\bottomrule
\end{tabular}
\end{center}
The estimate is $\max(6,3+\ell_i/2)$. It fits all thirteen earlier
rows and the first row of this table. At S5 its contribution to
the total exponent is $4+19.7025737+12.85128685=36.55386055$.
This is an upper estimate for one construction. It gives no
lower bound for a different representation. Even a reduction
of $L$ alone would leave the $Qb$ term at degree six in this
calculation. S5 would need a different access or sampling argument.

\subsection{Shorter archives for classes restarted at the root}

We give a variant for the old-gap queries alone. It may produce
different virtual priors and prices. In particular it does not
simulate a prescribed sequence of indexed answers.

\begin{lemma}\label{tape:trim}
Under the block hypotheses of Theorem~\ref{th:blocks} and the
ancestor caps of Section~\ref{hist:retention}, consider a class
with $X_i>12.264$. At block entry one can use
$\soft(N^{8.265})$ old cuts per direction with arbitrarily small
additional integrated deficit. The archive operations of
Lemma~\ref{tape:raw} then cost $\soft(N^{7.1325})$ amortized per
scheduled probe.
\end{lemma}
\begin{proof}
Ascend from activation to the first ordinary ancestor whose
scheduled distance $l$ reaches $12.264$, taking the trial root
if necessary. The overshoot is $O(1/\log N)$ by bounded branching
and the fixed frames. Start the class uniformly at each such call
and replace its completed return by one. Indeed, at this distance
Section~\ref{cost:agg} gives $U=\soft(N^{-4-\epsilon_0})$ for
some $\epsilon_0>0$. The class bound inside this call, from the
block argument, limits the positive log return to
$O(\log R+\log N)$ by the uniform initial point mass.
The integrated loss is therefore $o(1)$ even after summing over
the classes at this exit. Outside the call the multiplier is one,
so the class bound is preserved. The reset is above a complete
call block for all sufficiently large $N$.

Inside the call leave every active block untouched. At each
completed ordinary subtree strictly above the block level,
before passing its return to the parent, widen its tests as
follows. Let $U_l$ be the public cap at this node, using the
edge products of Section~\ref{hist:birth}. Use the spacing
$k$ of Section~\ref{hist:loss} with $U=U_l$ and
$C_w=21\log(\Lambda^2)$, omitting constant factors. Divide
the desired tolerance by the number of classes before choosing
the spacing. One may use a public integer upper bound on $C_w$
and binary search up to one more than the list size.

Represent each original test by two endpoints, initially equal.
Round the lower endpoints down and the upper endpoints up on
separate sorted lists, retaining every $k$th occurrence and the
walls. Keep all for $k\le1$. Count repeated occurrences even
when their representatives coincide. For a fixed axis value,
fewer than $k$ previously decided lower tests and fewer than $k$
previously decided upper tests can change, since each change
lies in the single run crossing that value. An already ambiguous
test stays ambiguous. Assign the public minimum to an event
as soon as any of its tests becomes ambiguous. No elementary
factor increases. The product and affine inequalities of
Section~\ref{hist:loss} bound the new integrated debit by
$\delta/(1+\mathcal D)$ for the allocated class tolerance
$\delta$. This compares the return with the one immediately
before widening, including all earlier changes. Charge it once
at this exit. The recursive estimate uses the resulting child
return, so summing the per-level bounds along a path suffices.
All exit floors survive. At the next block the actual weight is
constant on the new product gaps, which is the only requirement
on the old partition in the domination argument. The block
discount still occurs before any such widening.

For $l\le12.264$, the function $l-J(l)$ is increasing. At
$12.264$ we have $J(l)>q+5$, so the retained count per direction
is $\soft(1+N^l U_l)\le\soft(N^{8.265})$. The rounding of
distances costs a constant factor. At a read only completed
siblings on the open path and polylogarithmic block data are
needed. A bounded number of frame levels multiplies this count
by a constant. Store distinct representatives for queries,
keeping occurrence lists separately for rebuilding. Sorting
and joining by occurrence index takes a constant number of
passes per level. Each original occurrence is processed at
most once per level and packing costs $\soft(N^4)$ per field.
With $\soft(N^2)$ fields per update the amortized rebuilding
charge is $\soft(N^6)$. Applying Lemma~\ref{tape:raw} gives
$3+8.265/2=7.1325$.
\end{proof}

Keeping the original estimate for surviving classes, the revised
archive estimate fits seventeen rows. The exceptions are
\texttt{c7}, S7 and S5. Both estimates concern the specified
polylogarithmic number of requests per direction.
\subsection{Batching the adaptive operations}

\paragraph{Pullbacks.}
For a ground comparison the physical direction includes the signed
slot, the pivot name (or no pivot) and the birth level. Fixing these
also fixes the historical shift at a particular read on the active
path. Thus a pooled endpoint has one pullback in that direction.
For a nonground comparison neither the shift nor the pivot occurs.
Within a short block take the union over its polylogarithmic
number of events, including equality flags, then sort and remove
duplicate requests. There are $\soft(N^2)$ directions with
$\soft(1)$ requests each. Join the results back to descriptor
occurrences by direction and boundary. This last expansion costs
$\soft(N^{q+1})$, separately from the archive reads. Birth levels
are distinct even if the same name recurs.

\paragraph{Online lattice comparisons.}
For each physical price write one sequential file of summaries
in Section~\ref{app:lattice}. At each chain entry and for each
coordinate keep the group numbers, residual data, both evaluations
of the pre-update prefix and both evaluations of its normal digit
sum. Keep the corresponding deleted-direction entries, the two
terminal fields and the constant scale tests at each entry.
In the bounded-power case keep the power representation with the
evaluations. A difference uses the two actual strings as specified
in that section, so the evaluation of their difference is the
difference of these sums. Corrections use the fixed multiples of
$1/b$. There is no need to retrieve a vector of lifts per query.

Build this summary in chain order. For each digit block copy its
length-$O(D)$ lift past the $O(N)$ coordinate vectors, updating
each vector in order. Sort coordinate identifiers separately
per seed and restore their order by sorting back. An entry
requiring $p$ bits of quotient extraction takes $O(p)$ sequential
ladder steps per coordinate. The sum of these lengths is
$\soft(D^2)$ by Lemma~\ref{lem:digits}. The precomputed lift
and power streams are traversed in block order. These passes,
including the terminal conversions, fit $\soft(ND^2)$.
The resulting summary has $\soft(ND)$ scalar fields. Even
scanning the entire summary separately for every adaptive
comparison costs $\soft(N^3D)=\soft(N^5)$ per price. Rewind
between comparisons and stop on the first rejection. This
preserves the ordering of the cofactor tournament.

\paragraph{Projector columns.}
At one physical price the label tests of Section~\ref{app:labels}
have the same projector. Run iteration $j$ of every unfinished
test before iteration $j+1$ of any test. Scan each vector to select
the first violated inequality in its original order. Sort requests
by column, scan the projector in column order and copy every
requested column as many times as requested. Sort back by test
and coordinate. Reading the matrix and all the vectors, including
copies, costs $\soft(N^2)$ per synchronous step. By induction
each individual trajectory has exactly its original past, including
its stopping iteration. With $O(N^3)$ steps this costs $\soft(N^5)$
and changes no denominator. The batch is internal to one price.

\begin{lemma}\label{tape:auction}
Given $K$ equal copies of constant arity, the balancing step in
Section~\ref{cost:winner} takes $\soft((K+1)N^2)$ operations on
a fixed number of tapes.
\end{lemma}
\begin{proof}
Collapse repeated options at the same node of one choice by
keeping the highest bid, breaking ties by identifier. Treat its
left and right copies as distinct holders. For each ordered pair
sort its residual arcs by bid loss and a permanent tie key.
Changing potentials shifts all those lengths equally. In one
insertion a simple augmenting path can invalidate at most two
old arcs of any pair $u,v$. At most one moving left holder
departs $u$ and at most one moving right holder departs $v$.
Each contributes at most one old arc to this pair. Count both
even if the path never traverses this pair.

At entry to a segment of $t$ insertions retain the first $2t$
arcs per pair, or all if fewer. Each record includes the full
holder options. At a leaf add the inserted pair before taking
minima. Return a chronological log of inserted and moved holders
with final assignments. At an internal node save the entry stream
and solve the first $s=\lfloor t/2\rfloor$ insertions with prefixes
of length $2s$. Delete every logged holder from the saved stream,
regenerate its arcs from its last assignment, and take prefixes
of length $2(t-s)$ for the second half. Concatenate the logs.
An omitted untouched arc had $2t$ predecessors, of which at most
$2s$ were deleted. Every changed or new holder was regenerated.
Thus these are exact prefixes, inductively, even on ties. Sorting
the logs and arcs costs $\soft(N^2t)$ at this node.

For completeness, a leaf needs no indexed shortest path routine.
Keep the cheapest arc per pair and settle the source. In a segment
of $t$ further settlements keep for every tail, settled or otherwise,
the $t$ shortest outgoing arcs to distinct unsettled heads, or all
available. Initially take the number of remaining vertices for $t$.
Recurse first with prefixes of length $s$. Filter the saved lists
by removing the $s$ settled heads and truncate to $t-s$ for the
second half. At most $s$ predecessors of any omitted arc disappear.
At a leaf minimize settled distance plus arc length over the first
remaining arc of each settled tail. This is the minimum crossing
edge rule for nonnegative lengths. Store a predecessor and stop at
the target, using the target distance for all unsettled nodes.
Equal source and target require no search. Sort joins cost
$\soft(Nt)$ per node, hence $\soft(N^2)$ per insertion including
at most $O(N)$ predecessor scans of length $O(N)$. Both recursions
use logarithmically many streams. The potential changes and the
height argument of Section~\ref{cost:winner} are unchanged.
\end{proof}

\paragraph{Alignment.}
For one source store the exact-length dynamic program as triples
(length, vertex, value) with predecessor data. At the next length
join one request per oriented edge to the entire previous table
by sorting. Both lists have size $O(d^2)$. The integer lengths
are positive. A predecessor path has at most $8d$ edges and
can be recovered by repeated scans. Testing repeated vertices
and extracting cycles from that path also fits $\soft(d^3)$
per source. This gives $\soft(d^4)$ for all sources.
For the faster S7 procedure scan the edge list and join the two
endpoint states by sorting at each settlement. Sum the boundary
weights and compute the next distance by scans. Within a ball
process ties before testing the radius. Across all balls there
are at most $d$ settlements per length iteration. Tree potentials
can be propagated by depth in $d$ passes, and all chord tests
use the same joins. Recover only the first conflict. Thus the
$\soft(d^3)$ bound per iteration in Section~\ref{part:smallpricing}
also holds on tapes.
\subsection{Delayed disclosure of old cuts}\label{tape:delay}

We now change the virtual entry law. The bounds below concern
history operations given the events of Section~\ref{app:events}.
We keep full bins at \texttt{c7} and S7. Only S5 uses shared long
coordinates. All three classes restart below the trial root.
An exponent $a$ denotes an ordinary call containing
$\Theta(N^a)$ scheduled probes, and $b$ denotes a packet of
$\soft(N^b)$ probes. Round depths up to the first enclosing call,
absorbing fixed branching and frame factors. Group whole short
blocks until reaching $N^b$, allowing a shorter final packet.
Unused probes need no cuts. The time bound charges scheduled
probes even on a stopped prefix.

\paragraph{A partially visible history.}
Freeze the old cuts $T$ at entry to a call. Its public set $R$
starts with the walls. Count new cuts strictly inside each
consecutive gap of $R$, keeping multiplicities. At packet end
take the $h=\soft(N^2)$ largest positive counters (or all if
fewer). In each selected gap disclose a median by multiplicity
among the strictly interior members of $T$, splitting the gap
with zero counters. If none exists, mark it clean permanently.
Unselected counters persist. Skip the last service. All directions
share one selection. For the single level scheme use as visible
cuts $V$ at short block entry the current $R$ and all raw cuts
earlier in this call. Freeze $V$ throughout the block.

Choose $L=\soft(N^b)$ and $h$ so that no counter increases by
more than $L$ in a packet and all increments sum to at most $hL$.
Pad with zeros to a polynomial length $P=1+kh$ large enough for
all possible counters. Let $A_j$ be the average of the largest
$j$ counts just after service. Then
\[
 A'_j\le A_{j+h}+hL/(j+h),\qquad
 A'_P\le(1-h/P)(A_P+hL/P).
\]
The first inequality drops the largest $h$ terms, the second
drops at least their proportional share. Thus $A_P\le L$ and
iteration from $j=1$ bounds each pre-service count by
$L(2+\sum_{i=1}^k h/(1+ih))$, including a final packet.
On the chain of gaps containing one fixed integer each successful
split at least halves the number of interior old cuts. Hence
only $\soft(N^b)$ new cuts occur while that integer lies in a
gap containing a hidden cut.

\paragraph{Nested calls at S5.}
An outer call runs its disclosure process continuously across
inner calls. At inner entry $\tau$ freeze
\[
 T_i=R_o(\tau)\cup\{\text{earlier raw cuts in the outer call}\}.
\]
Start a fresh inner process. At a block entry use
\[
 V=R_i\cup(R_o\setminus R_o(\tau))\cup
   \{\text{earlier raw cuts in this inner call}\}.
\]
Both processes count every new cut against their respective
public sets. An outer packet may cross an inner boundary.
No widening takes place below the outer exit.

\begin{lemma}\label{tape:compare}
For the event bounds of Theorem~\ref{th:blocks}, virtual pricing
on the visible gaps preserves the outer class bound if each
designated exit replaces $1-s+sP$ by $1-s+sP/\Delta$ with
$\log\Delta=\soft(N^b)$ at its own level, in addition to the
usual short block discount.
\end{lemma}
\begin{proof}
Fix the actual transcript. Use distinct visible cuts and unit
mass per nonempty gap. Call a visible gap dirty if a cut of the
full history at block entry lies strictly inside it. In an
auxiliary calculation replace a factor by $\Lambda^{-1}$ on a
visible box if one of its dirty axes has an interior deciding cut
of that event. Use no new exit discounts in this calculation.
On the box the entering auxiliary weight $w$ depends only on
dirty coordinates, since it is constant on full history boxes.
The modified block product $P^-$ depends only on clean coordinates.
Indeed replacement is constant on the box and every unreplaced
event is constant in the dirty coordinates. Products and affine
exits preserve this property. The next full partition refines
both the visible partition and all event tests, proving the
entry assertion by induction from the actual outer entry law.

Thus the sum of $wP^-$ on a box equals its entering mass times
the uniform box average of $P^-$. For total entering mass $W$,
summing and using the actual virtual product $P$ gives
\[
 \sum wP^-\le W\sum\psi_V P^-\le W\sum\psi_V P\le W\Gamma .
\]
The final inequality uses the actual prices and updates, without
running an auxiliary search. The usual block discount and the
affine exits therefore bound the auxiliary outer mass by its
entering mass.

Assign each replacement to a triggering axis. If an interior cut
belongs to $T_i$, its public inner gap is dirty and counts the
triggering cut. Otherwise the visible gap has no interior cut of
$R_o(\tau)$ or of any later outer disclosure. Its omitted cut
must be in $T_o$ and its outer gap counts the trigger. In the
single level case only the latter argument is needed. The waiting
bound gives a public integer $J=\soft(N^b)$ replacements per
expert per designated call, since the number of axes is bounded.
In particular the outer count is over the whole outer call.
Choose $\Delta=2^{CJ}$ for integral $C$ with $2^C\ge\Lambda^2$.
First replace the inner charges and remove their discounts,
then do the same for the outer charges. Each operation can only
increase the corresponding exit by Section~\ref{hist:loss}.
This proves actual mass domination at the outer exit. For an
unfinished prefix at most one discount per open level and the
current block discount are missing, costing a factor at most
$\Gamma\Delta_o\Delta_i$. This adds $o(N^4)$ to the log bound.
After the outer exit use actual tests for widening.
\end{proof}

\paragraph{Payment at the designated exits.}
Use the following parameters. The decay column is a lower bound
on the exponent of inverse reference mass at the exit.
\begin{center}
\begin{tabular}{lrrrl}
\toprule
Class & $a$ & $b$ & Decay & Old list exponent $\mu$\\
\midrule
\texttt{c7}&7.99&.14&.16703&8.265\\
S7&5.95&.62&.63360&7.22\\
S5 outer&4.74&1.01&1.01644&6.22\\
S5 inner&3.74&.75&.76044&---\\
\bottomrule
\end{tabular}
\end{center}
For \texttt{c7} use the absolute cap $.897a-7$. For the others
use the relative cap in Section~\ref{hist:birth}. On an edge
of arity $v$ its slope for a class of arity $q$ is
$\log_r(\beta^{v-q}/\rho)$, at least $(v-q)/(v+1)$ times the
absolute slope. The six-draw stretches therefore give at least
$.128$ for S7 and $.256$ for S5. The final two stretches have
width at most one each, with relative slopes for S5 at least
$.170$ and $.145$ respectively. This gives $.128(a-1)$ and
$.145+.170+.256(a-2)$, respectively. Each exceeds $b$, so the
integrated loss at that exit is $o(1/\log N)$ even after summing
over classes. The close offsets are unchanged.

The old list bounds follow from Section~\ref{cost:agg} with
$h\ge.897$, $h_7\ge.844$, $h_5\ge.785$, subtracting four and
adding $\nu$ as in Section~\ref{hist:retention}. Retain raw data
through the outer call and widen at its exit. Above it widen
only when the scheduled size has grown by $N^\nu$ since the last
widening and at the final retained call. Between widenings the
number of completed children increases storage by at most
$O(N^\nu)$. There are $O(1/\nu)$ widenings on a path.
At S5 use Simultaneous widening of \cite{hm},
\texttt{histories.tex}, in place of the indexed heap in
Lemma~\ref{lem:cover}. Split each time into copies by endpoint
role and occurrence, including both sides of each widened test.
Reassign copies by the maximum directional multiplicity after
each widening. The lemma increases the copy count by a logarithmic
factor per widening, still polylogarithmic over this fixed number.
Each selected endpoint is a key of a selected time. The loss
uses the $4k$ bound on changed tests, just as in
Section~\ref{hist:loss}. Use the reset proof of
Lemma~\ref{tape:trim} at distances $12.264$, $11.219$ and
$10.219$ respectively. Each strictly exceeds the corresponding
solution of $J(l)=q+5$. At these slightly larger distances use
$l-J(l)<l-q-5$ in the retained size estimate.

\subsection{Sequential cost of delayed disclosure}

\paragraph{Full bins at \texttt{c7} and S7.}
Apply Lemma~\ref{tape:raw} to the old list at packet service.
Its per-probe exponent is $\max(6,3+\mu/2)-b$. For the visible
stream keep separate binary batches of raw and disclosed cuts.
The total number of fields is $\soft(N^{2+a})$, even when many
disclosures occur in the same direction. Only this total enters
the packed access bound. Visible reads cost exponent
$\max(6,3+a/2)$. The same searches identify the public gap of
each fresh cut, using the public batches alone. Use the left
endpoint identifier and its creation time as a gap identifier,
renewing both child identifiers at a split. A left endpoint
can recur, so keep the latest version by a lookup on its value
and timestamp. Resolving the latest version in each immutable
batch uses two binary searches. This includes clean markers.
All additions cost at most $\soft(N^6)$ amortized per probe.

Scanning the entire public set at each packet end would be too
expensive. Instead rebuild the counter directory every
$\Theta(N^3)$ probes, rounding to a packet boundary. Its size
is $\soft(N^{2+a-b})$. Keep a scalar stream of gap records and
a packed index of short identifiers and counts. Build the index
by sorting at the rebuild. Also copy the largest $B+h$ records
by count, where $B=\soft(N^5)$ bounds all distinct identifiers
touched, created or deleted before the next rebuild. Retain a
working list of that prefix and all touched records. For each
probe look up starting counts for touched identifiers by packed
access (a) of \cite{hm} on the frozen short index. Supply the
actual endpoints from the public gap searches. Aggregate changes
by sorting the working list, preserving accumulated counts over
frozen copies and handling split children as new identifiers.
At packet end the largest $h$ live counts are available there:
any untouched record outside the prefix still has at least $h$
untouched predecessors, unless the prefix exhausted the list.
Use the same fixed tie rule in both orders. Merge changed
records with the frozen stream at the rebuild. The first list
is empty apart from walls and a short final interval needs no
extra rebuild. The exponent for this accounting is at most
\[
 \max\{5,2+a-b-3,2+(a-b)/2\}.
\]
This construction packs only short fields in the counter index.
It does not repack the entire long public stream at a rebuild.
Combining the bounds gives $6.995$ at \texttt{c7} and $6$ at S7.

\paragraph{Shared coordinates at S5.}
Use the deterministic events in Section~\ref{app:events}.
At a given time the long data consist of the registered price
and anchor vectors, the relevant earlier price vectors for marks
and the pivot prices by name and birth level. There are
$\soft(N)$ long entries. The $\soft(N^2)$ direction records
contain time and coordinate references, comparison flags, carries,
residues and signed mantissas with short exponents. An endpoint
uses a bounded sum of long entries and a dyadic correction.
Generate a correction by repeated squaring, handling exponents
below the mantissa range by the sign and carry convention of
Section~\ref{cost:reg}. To compare or sort a full list, expand
by sort joins on time and coordinate. No packed long field is
needed for every direction. Packing the long entries costs
$\soft(N^5)$ per original time per level. Keep an unpacked copy
for sequential merges. The short index is packed separately.

At an outer service use packed access (b) on $\soft(N^{1+\mu})$
long entries and (a) on $\soft(N^{2+\mu})$ short ones. A short
lookup followed by the indicated long lookups suffices per key.
There are $\soft(N^2)$ requests per round. Include scans of the
public list and of the accumulated packet cuts. The exponent is
\[
 \max\{6,(5+\mu)/2,2+\mu/2,2+a_o-b_o,2+b_o\}-b_o=4.99 .
\]
At inner entry copy the outer public list once. Retain the
earlier outer raw cuts as immutable binary batches. Buffer new
batches separately until the inner call ends, then merge by
size. For an inner service read the short index by (a) and
scan the unpacked long vectors once per search round, joining
requests by time and coordinate. Include the frozen public copy
and the inner counters. This gives
\[
 \max\{1+a_o,2+a_o/2,2+a_o-b_o,2+b_i,2+a_i-b_i\}-b_i=4.99 .
\]
For visible reads scan the inner public set and only the appended
outer disclosures since inner entry, including at most one extra
packet crossing the boundary. Query the inner raw records by
the same short index and long scan. This costs exponent
\[
 \max\{2+a_i-b_i,2+\max(0,a_i-b_o),1+a_i,2+a_i/2\}=4.99 .
\]
Both counter streams can be scanned at their own packet ends.
The exponent including construction is five.

\paragraph{Preparation and recovery.}
The Gram computation in Section~\ref{reduce} is already organized
by blocks. Write the fixed number of linear combinations at each
recursion node by scanning matching subblocks in order. Recombine
in the same way. For the final systems and the sampled cofactor
lists one pivot uses a scan for a nonzero entry and a scan with
repeated copies of its normalized row. This costs $O(N^3)$ per
elimination. Transposing a stream of evaluation values by sorting
permits interpolation one polynomial at a time. For the center
in Appendix~\ref{center} scan constraints twice, first to test
feasibility and then to sum the gradient, copying the center
per row. Outer products and grid rounding are entrywise passes.
For each scale of the comparison map in Section~\ref{app:blocks},
stream the orthogonal directions in reverse order, updating the
residual vector after each rounded coefficient. A length-$O(D_*)$
vector pass and $\soft(D_*^2)$ floor steps per direction still
give $\soft(D_*^5)$ over the scales. Across epochs the static
archive is built only once per encoding.

\paragraph{Staging the lattice data.}
Finish a chain before starting a trial in its encoding. Process
one rank drop at a time. Keep the current bases, prefix gcd
vectors, orthogonalization data and a single target workspace
on separate streams. Each matrix uses $O(D^2)$ scalar records.
Even keeping $O(D)$ targets with their own matrices uses
$\soft(D^3)$ records. Write finished lifts, scale coefficients
and power fields to an output stream tagged by drop, block,
coordinate and role. Sort once into forward chain order, with
deleted directions in the descending order of
Section~\ref{app:lattice}. A completed drop needs only the new
basis and current seed data for its successor. Precompute
separate copies for a constant number of different scan orders.
With $O(D)$ blocks and length-$O(D)$ lifts, even an extra
$O(D)$ power ladder per lift entry fits $\soft(D^3)$ records.
Keep ladders for forming static terms separate from the online
stream of their results.

For the elementary operations outside the cited sequential LLL
routine, a scan of this workspace per instruction suffices.
Do not multiply this cost by the cost of a floor. After fetching
its arguments, perform the entire comparison ladder on local
registers and a stack of descending powers, then write the result
once. Its cost including access is $\soft(D^3+D^4)$.
The $\soft(D^7)$ instruction bound per drop in
Section~\ref{sec:labelcost} consequently still gives
$\soft(D^{13})$ over $O(D^2)$ drops including rebuilds.
The extra linear sign queries cost at most
$\soft(D^3 D^3 D^3)$ per drop even with a scan per elementary
operation. A rejection appends its proxy to the permanent seed
stream. Retain the previous encoding until its final mapping
pass, then release it. A rejected trial never rebuilds an old
chain to replay a prefix.

\begin{proposition}[Sequential archive budget]\label{tape:budget}
Under the event and ancestor hypotheses of
Theorem~\ref{th:blocks} and Section~\ref{hist:birth}, with the
S5 records above, the old-cut queries, rebuilding and disclosure
discounts fit all twenty service budgets on fixed tapes.
\end{proposition}
\begin{proof}
Use the raw bound for surviving classes, Lemma~\ref{tape:trim}
for other rows through \texttt{c7\_8}, and delayed disclosure
for the last three. For a class activated inside a stage use its
actual distance to the root. If this is below the reset distance,
use the surviving-class estimate there. The last three stages
start beyond all reset distances. Per class there are only
polylogarithmically many active levels and batches. Newly built
lists are read only after completion. Keep uncommitted trials
separate as in Section~\ref{app:blocks}. No stopped packet
requires an unpaid service. Sum over the logarithmically many
classes and apply Lemma~\ref{tape:compare} and the strict decay
inequalities. The per-stage exponent including trials is at most
$4+X_i+P_i+2\nu=28.70257390$.
\end{proof}

\paragraph{Interface with the pricing proof.}
The domination assertion for the full entry measure in
Section~\ref{app:blocks} cannot be used for the visible measure.
Lemma~\ref{tape:compare} replaces precisely that assertion.
At a short block start, each visible gap still gives a product
of uniform integer laws. Replaying the actual within-block stack
therefore multiplies the entry law by a constant on each fresh
cell. Both clipping and pooling use only this product property.
The prior statements about the number of fresh cells concern
new cuts, independently of how many full cuts are hidden.
At an attempt, hold the visible partition fixed through its last
read. The auxiliary menu in Section~\ref{app:events} is computed
from those pooled bins. The comparison distribution there uses
the nominal draws, whereas the first test of each correction uses
the current virtual mass. Neither test uses the auxiliary
replacement factors of Lemma~\ref{tape:compare}. Thus these
factors never feed back into the next menu or price.

\paragraph{Interrupted trials.}
Separate permanent seeds, epoch data, committed batches and
trial streams. Until a trial succeeds its reads of committed
batches leave those batches unchanged. Keep any unfinished
trial group as a committed prefix and read it together with
the tentative suffix. Only a completed trial appends a vote
or participates in a committed merge. A rejected trial releases
only its own streams, costing at most its written length, and
keeps its new proxy. Charge all scheduled probes of this trial,
including unused packet capacity. Each encoding change maps
only completed data. Since at most $D_*$ interruptions occur,
the quartic trial count still covers these charges.

Section~\ref{sec:runproof} applies this accounting to the same
execution as the local pricing, height and progress arguments.
The arithmetic check alone does not establish those claims.